\documentclass[11pt]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[a4paper,top=3cm,bottom=3cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{amssymb,mathtools,microtype,booktabs,array,longtable}
\usepackage[shortlabels]{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Mingfang Ji, Tao Xie, Wei Yang},
  pdftitle={Separation and covering for extremal Riesz configurations on the sphere},
  pdfsubject={Discrete Riesz energy, spherical quadrature and periodic energy asymptotics}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\E}{\mathbb E}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\newcommand{\dashint}{\mathop{\mkern1mu\rlap{\raisebox{.4ex}{\scriptsize$-$}}\int}\nolimits}

\title[Spherical Riesz configurations]{Separation and covering for extremal Riesz configurations on the sphere}

\author{Mingfang Ji}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{26113050055@m.fudan.edu.cn}

\author{Tao Xie}
\address{Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China}
\address{School of Computer Science, Peking University, Beijing, China}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Institute of Systems for Advanced Computing, Fudan University, China}
\address{Shanghai Institute of Systems for Open Computing, China}
\address{School of Computer Science and Engineering, Southeast University, Nanjing, China}
\email{taoxie@pku.edu.cn}

\author{Wei Yang}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{yang{\fontencoding{T1}\selectfont\textunderscore}wei@fudan.edu.cn}

\thanks{The authors are listed in alphabetical order.}
\thanks{Mingfang~Ji is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China. Tao~Xie is affiliated with Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China; School of Computer Science, Peking University, Beijing, China; College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Institute of Systems for Advanced Computing, Fudan University, China; Shanghai Institute of Systems for Open Computing, China; and School of Computer Science and Engineering, Southeast University, China. Wei~Yang is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China.}
\subjclass[2020]{31C20, 52C17, 65D30, 68V20}
\keywords{Riesz energy, logarithmic energy, separation, covering radius, spherical quadrature, formal verification}
\date{December 30, 2026}

\begin{document}
\begingroup\setbox0=\hbox{$\mathbb R \leqslant \mathbb Z$}\endgroup
\begin{abstract}
Let $d\ge2$, $N\ge2$ and $s>-2$. Consider a finite-energy configuration of $N$ points on the unit sphere $S^d$. We prove that if no single-point move improves the energy, then the separation distance and the covering radius are both of order $N^{-1/d}$, with constants depending only on $d$ and $s$. For $s>0$ we minimize the sum of inverse $s$th powers of chord lengths, for $s=0$ we minimize logarithmic energy, and for $s<0$ we maximize the sum of $(-s)$th powers of chord lengths. We obtain transport and quadrature bounds and study their dependence on a fixed tolerance on the sphere of area $N$. For global optima we express the energy coefficients by a periodic variational problem and derive an expansion uniform across the critical exponent $s=d$.
\end{abstract}

\maketitle
{\small\tableofcontents}
\clearpage

\section{Introduction}\label{sec:all}

How close can two points of an energy-minimizing configuration on a sphere be, and how large a cap can the configuration miss? On the unit sphere $S^d$, write
\[
  \delta(X)=\min_{i\ne j}|x_i-x_j|,
  \qquad \rho(X)=\max_{x\in S^d}\min_i |x-x_i|
\]
for the separation distance and covering radius of $X=(x_1,\ldots,x_N)$. Packing disjoint caps of chordal radius $\delta(X)/2$ gives $\delta(X)\le C_d N^{-1/d}$. Covering the sphere with caps of radius $\rho(X)$ gives $\rho(X)\ge c_d N^{-1/d}$. We prove the reverse bounds under a single condition on each point. With all other points fixed, its present position must minimize the potential they generate.

\subsection{The separation problem}
For global minimizers, Kuijlaars, Saff and Sun \cite[p.~2, (1.2)]{KSS} record the expected separation order for $s\ge0$ and prove it for $d-1\le s<d$. Hardin, Saff and Whitehouse \cite{HSS} prove quasi-uniformity for $s>d$. For logarithmic energy on $S^2$, the counting and covering estimates of Lev and Ortega-Cerd\`a \cite[Theorem~1 and Lemma~5]{LO} appear in spherical form in \cite[Theorems~2.1 and~2.2]{Etayo}. Etayo proves separation for local minima and sharpens the bound for global minima \cite[Theorem~2.4 and Corollary~2.5]{Etayo}.

One separation result applies directly to the single-point condition. For $0<s<d$ with $s\ge d-2$, Bilyk, Kryvonos, Matzke and Saff \cite[Theorem~5.2]{BKMS} show that a minimizer of the potential of any $n>2$ sites lies at distance at least $c_{d,s}n^{-1/d}$ from every site. Taking the other $N-1$ points as the sites gives the separation bound in Theorem~\ref{thm:all} for $N\ge4$ in this range. Their Remark~3 notes the analogue for $d=2$, $s=0$.

Brauchart, Dragnev and Saff \cite[p.~8, before Theorem~14]{BDS} single out the logarithmic case and $0<s<d-2$ in dimension $d\ge3$. In the latter range Damelin and Maymeskul \cite[Theorem~3.9]{DM} give a separation bound of order $N^{-1/(s+2)}$. See also the discussion of separation in \cite[\S3]{MM}.

At the critical exponent $s=d$, Dragnev and Saff \cite[\S1.2]{DS} ask whether the logarithm in the separation bound $c(N\log N)^{-1/d}$ can be removed. For $-2<s<0$ on $S^2$, Stolarsky \cite[p.~203]{Stolarsky} raises the possibility that maximizers of the sum of $(-s)$th powers of distances have separation at least $c_sN^{-1/2}$. Theorem~\ref{thm:all} gives the proposed orders in both cases, together with the covering bound, under single-point comparison.

\subsection{Normalization and main results}
Fix integers $d\ge2$ and $N\ge2$. Write $\Omega_j=|S^j|$ and put
\[
 R=(N/\Omega_d)^{1/d},\qquad S_R^d=\{x\in\R^{d+1}:|x|=R\}.
\]
Write $\dd A$ for surface area measure. Then $|S_R^d|=N$ and the mean density is one. Let $B_t(y)$ denote a geodesic ball and $r(x,y)=|x-y|$ chord length. The two distances are uniformly comparable. For $r>0$ set
\[
 \Phi_s(r)=
 \begin{cases}
  r^{-s}/s,&s\ne0,\\
  -\log r,&s=0 .
 \end{cases}
\]
Set $\Phi_s(0)=+\infty$ for $s\ge0$ and $\Phi_s(0)=0$ for $s<0$. With this sign convention, minimizing the ordered sum $\sum_{i\ne j}\Phi_s(r(x_i,x_j))$ for $s<0$ amounts to maximizing the sum of $(-s)$th powers of distances. Write
\[
 P(x)=\sum_{j=1}^N\Phi_s(r(x,x_j)),\quad
 P_i(x)=\sum_{j\ne i}\Phi_s(r(x,x_j))
\]
for the full potential and the potential with one source deleted. Say that a configuration satisfies single-point comparison with tolerance $D\ge0$ if
\begin{equation}\label{eq:one}
                  P_i(x_i)\le P_i(x)+D
                   \qquad(x\in S_R^d,\ 1\le i\le N).
\end{equation}
We require the sites to be distinct for $s\ge0$. In this range the comparison is automatic when the trial position coincides with a retained point. For $s<0$ we allow coincidences at the outset and count sites with multiplicity. Moving one site changes the ordered sum by twice the change in its deleted potential, so every global minimizer satisfies \eqref{eq:one} with $D=0$. Passing to the unit sphere changes the tolerance to $D R^s$. When $s=0$ the additive logarithmic constants cancel in the comparison.

\begin{thm}\label{thm:all}
For fixed $d\ge2$, $s>-2$, if \eqref{eq:one} holds with $D=0$ then
\[
 c\le\min_{i\ne j}r(x_i,x_j),\qquad
 \max_x\min_i r(x,x_i)\le C
\]
for $N\ge2$, where $c,C$ depend only on $d,s$. Thus on the unit sphere both quantities have order $N^{-1/d}$.
\end{thm}

\begin{thm}\label{thm:sub}
Fix $-2<s<d-2$ and $D\ge0$. Suppose that \eqref{eq:one} holds on $S_R^d$ with $\Omega_dR^d=N$. Then the covering bound of Theorem~\ref{thm:all} holds. If $s\ge0$, the separation bound holds as well. For $s<0$ there is $D_*(d,s)>0$ such that separation holds for $D\le D_*$. Constants may depend on $D$. Set
\[
 b=s+2,\quad \alpha=d-b,\quad
 U(x)=\sum_j r(x,x_j)^{-b},\qquad
 m_z=\int_{S_R^d}r(x,y)^{-z}\,\dd A(y)
 \quad(z<d).
\]
We take $0^{-b}=+\infty$ in $U$. For each fixed $D$ we have
\begin{equation}\label{eq:unit}
 \sup_y\int_{B_1(y)} |U-m_b|\,\dd A\le C,\qquad
 U(x)-m_b\ge-C .
\end{equation}
The second bound persists after deleting any bounded number of sources. If we delete all sources in $B_a(x)$ for fixed $a>0$, the remaining potential at $x$ differs from $m_b$ by at most $C_a$. Each fixed-radius ball contains uniformly boundedly many sites.
\end{thm}

\subsection{Outline of the proof}
We first prove Theorem~\ref{thm:sub}. The reason for introducing $U$ is that the leading term of $\Delta P$ is $-\alpha U$, where $\Delta=\operatorname{div}\nabla$. If \eqref{eq:unit} fails, we rescale about a unit ball on which the discrepancy is maximal. The limiting unknowns are a nonnegative function $W$ and a nonnegative measure $\mu$ on $\R^d$ satisfying
\[
 W|_{\supp\mu}=0,\qquad \mu-\dd x=c(-\Delta)^{(d-s)/2}W,\qquad c>0.
\]
The key point in Section~\ref{sec:blow} is to retain nonzero discrepancy in this limit. A weighted quadratic form in Section~\ref{sec:liou} forces $W=0$ and $\mu=\dd x$, a contradiction. This argument also applies when $\alpha>2$. For $s\ge d-2$, Section~\ref{sec:scritical} instead uses monotonicity of the extrema of a regularized potential and a flux estimate.

Sections~\ref{sec:highq}--\ref{sec:sharpD} treat transport, quadrature and the worst errors under a fixed tolerance. We turn to global optima in Section~\ref{sec:period}. Theorems~\ref{thm:sphereper} and~\ref{thm:negper} express the energy coefficients as periodic variational constants with power-saving error bounds. In Section~\ref{sec:reg} we prove regularity of these constants, obtain the two one-sided coefficient limits in \cite[Conjecture~5]{BHS} and describe the transition $s-d=O(1/\log N)$.

\subsection*{Formal verification}
The accompanying \href{https://github.com/intern233/spherical-riesz-separation-and-covering}{Lean~4 development} uses Mathlib. The declaration \path{RieszCheck.sharp} states the four separation and covering inequalities directly in Euclidean coordinates. It allows every point of the unit sphere as a trial position, with the convention at a collision stated above. The declaration \path{RieszCheck.exists_comparable} proves existence for each admissible dimension and point count. Appendix~\ref{app:lean} gives the correspondence for all fourteen theorems, three lemmas and one corollary, including the places where the formal proofs take a different route.

\section{Single-point comparison and local averages}\label{sec:means}
Until the low-exponent proof is complete assume $-2<s<d-2$, so $0<b<d$. Write $m=\int_{S_R^d}\Phi_s(r(x,y))\,\dd A(y)$. Use subscript $-J$ to delete sources indexed by $J$, abbreviated to the site index for one deletion. We allow $J=\varnothing$. Differentiation in chord length gives
\begin{equation}\label{eq:lap}
 (\Delta-\kappa/R^2)F_J=-\alpha(U_{-J}-m_b),\qquad
 F_J=P_{-J}-m,\qquad \kappa=s(2d-2-s)/4,
\end{equation}
with an additional subtraction of $|J|(d-1)/(2R^2)$ on the right when $s=0$. Indeed $\Delta\Phi_s=-\alpha r^{-b}+(2d-2-s)r^{-s}/(4R^2)$ with $r^{-s}=1$ at $s=0$. This holds distributionally since boundary flux on a ball shrinking to a source is $O(t^\alpha)$. Integration for one source gives the constant term. For $s\ne0$, $m=m_s/s$. For $s=0$, $m/N=-\log R+O(1)$.

\subsection{Energy lower bound and equidistribution}
Set $p_i=P_i(x_i)$. Averaging gives
\begin{equation}\label{eq:p-upper}
                         p_i\le m-m/N+D .
\end{equation}
We also use
\begin{equation}\label{eq:en}
 \frac1N\sum_i p_i\ge m-C,\qquad \text{for }s<0\text{ one may take }C=0.
\end{equation}
For $s>0$ write $\Phi_s(r)=\Gamma(s/2)^{-1}s^{-1}\int_0^\infty t^{s/2-1}\exp(-tr^2)\,\dd t$. Discard the nonnegative part $t\ge1$, whose area integral is $O(1)$. Self-interaction for the remaining kernel is also $O(1)$. In the logarithmic case use
\[
           -\log r=\tfrac12\int_0^\infty
                        (e^{-tr^2}-e^{-t})\,\frac{\dd t}t ,
\]
and discard only the $e^{-tr^2}$ contribution at $t\ge1$, with the same two bounds. For the area integral use chord-length density $\Omega_{d-1}r^{d-1}(1-r^2/(4R^2))^{(d-2)/2}$. For $s<0$,
\[
           \Phi_s(r)=\frac1{s\Gamma(s/2)}
                  \int_0^\infty (e^{-tr^2}-1)t^{s/2-1}\,\dd t
\]
with positive prefactor and $\Phi_s(0)=0$. Each retained kernel is positive semidefinite on zero-mass measures since the Euclidean Gaussian has strictly positive Fourier transform. Apply the quadratic form to $\sum_i\delta_{x_i}-\dd A$ and use the two bounds above to obtain \eqref{eq:en}.

The empirical probabilities on the unit sphere also converge weakly to uniform probability. Indeed \eqref{eq:p-upper} gives, for $u_i=x_i/R$ and uniform probability $\sigma$ on $S^d$,
\[
 \limsup_{N\to\infty}\frac{1}{N^2}\sum_{i\ne j}\Phi_s(|u_i-u_j|)
 \le \iint\Phi_s(|u-v|)\,\dd\sigma(u)\,\dd\sigma(v),
\]
since $D R^s/N\to0$ and the additive logarithmic scaling term counts $N(N-1)$ pairs. For the lower limit truncate the kernel from above if $s\ge0$ and use continuity if $s<0$. Every weak limit therefore attains the continuous minimum. For uniqueness subtract uniform probability from the candidate in the integral representations above. If the difference is nonzero, the Gaussian form is strictly positive at every positive time. At finite energy one may first truncate the time interval and pass to the limit by integrability. Thus only uniform probability is possible.

For $s>0$, \eqref{eq:one} and \eqref{eq:en} yield $P\ge m-C$. For $s<0$ applying \eqref{eq:one} at another site gives $|p_i-p_j|\le C(1+r(x_i,x_j)^{-s})$, hence
\begin{equation}\label{eq:p-neg}
                        |p_i-m|\le C(1+R^{-s})\quad(s<0).
\end{equation}

\subsection{Radial averaging}
For center $z$ on the sphere let $\mathcal M_t$ denote the average over the geodesic sphere of radius $t$, excluding its interior. Put $p(t)=(R\sin(t/R))^{d-1}$ and take $h$ solving
\[
 (ph')'=\kappa R^{-2}p h,\qquad h(0)=1,\quad h'(0)=0 .
\]
For $t\le c_0R$ we have $1/2\le h\le2$ and $|h-1|\le Ct^2/R^2$ by integrating twice and taking $c_0$ small. When $F_J(z)$ is finite and $z$ is not a retained positive-exponent or logarithmic source, put
\[
 K_t f=\int_0^t\frac{\dd v}{p(v)h(v)^2}
                         \int_0^v p(u)h(u)\mathcal M_u f\,\dd u .
\]
By polar coordinates and \eqref{eq:lap},
\begin{equation}\label{eq:mean}
 \frac{\mathcal M_t F_J}{h(t)}
   =F_J(z)-\alpha K_t(U_{-J}-m_b)+O(|J|t^2/R^2).
\end{equation}
Indeed divide $\mathcal M_t F_J$ by $h$, differentiate the quotient, multiply by $ph^2$ and use the equation, integrating twice. This includes coincident sites for $s<0$ since there is no atomic flux at a source and for $b<2$ the double integral converges at the center. Singularities at positive radii are locally volume integrable. For positive radii the boundary averages of $F_J$ are continuous, since $s<d-2$ makes each singularity uniformly integrable in local boundary coordinates. Thus the integrated identity extends from almost every radius to every $0<t\le c_0R$. The operator $K_t$ is positive and $K_t1\asymp t^2$. For $t=1$ its area density is bounded below by a positive constant in $B_{1/2}$.

Take $z=x_i$ and $J=\{i\}$. By \eqref{eq:one}, $\mathcal M_1 F_J\ge p_i-m-D$. For $s>0$ we have $\kappa>0$, $h\ge1$, so use \eqref{eq:p-upper} to bound $(1-h^{-1})(p_i-m)$ in \eqref{eq:mean}. For $s<0$ use \eqref{eq:p-neg}, and for $s=0$ use $h=1$. Thus for large $R$,
\begin{equation}\label{eq:node}
                   K_1(U_i-m_b)\le C \quad(z=x_i).
\end{equation}
One may replace one by any fixed $1\le t\le2$. Below we need only uniform compact support, positivity, upper and lower mass bounds and the inner half-ball lower bound.

\section{Spherical inversion and point counts}\label{sec:inv}
For $0<b<d$ and $\alpha=d-b$, on the sphere of any radius $T$ use the operator $\mathcal A_{\alpha,T}$ with multiplier on harmonics of degree $l$ given by
\begin{equation}\label{eq:inv}
 T^{-\alpha}\frac{\Gamma(l+(d+\alpha)/2)}
                    {\Gamma(l+(d-\alpha)/2)}.
\end{equation}
If $I_b f(x)=\int |x-y|^{-b} f(y)\,\dd A(y)$, then
\begin{equation}\label{eq:fund}
 \mathcal A_{\alpha,T} I_b = c_{d,\alpha}\operatorname{Id},\qquad
 c_{d,\alpha}=2^\alpha\pi^{d/2}\Gamma(\alpha/2)/\Gamma((d-\alpha)/2)>0 .
\end{equation}
We derive this identity and the real-space estimates needed below.

\subsection{Multipliers and factorization}
For complex $z$ with $\Re z<d$ set $v=(1-\cos\theta)/2$ and $q=d/2$. The zonal polynomial in the Funk--Hecke formula is
\[
 P_l(1-2v)=\frac{[v(1-v)]^{1-q}}{(q)_l}
       \left(\frac{\dd}{\dd v}\right)^l
                    [v^{l+q-1}(1-v)^{l+q-1}],
\]
where $(q)_l=\Gamma(q+l)/\Gamma(q)$, as verified by weighted orthogonality and endpoint normalization. Integrate with weight $[v(1-v)]^{q-1}$ and chord kernel $(2T\sqrt v)^{-z}$. Integrating by parts $l$ times gives
\[
 k_l(z)=
 2^{d-z}\pi^{d/2}T^{d-z}
 \frac{\Gamma((d-z)/2)}{\Gamma(d-z/2)}
 \frac{(z/2)_l}{(d-z/2)_l}.
\]
Taking $z=b$ proves \eqref{eq:fund}, also for finite measures in the distributional sense.

Write $\alpha=2k+\beta$ with $k\ge0$ integral and $0\le\beta<2$. The gamma recurrence gives
\begin{equation}\label{eq:fact}
 \mathcal A_{\alpha,T}=
 \mathcal A_{\beta,T}
 \prod_{j=0}^{k-1}\left[
 -\Delta+
 T^{-2}\left(\frac{(d-1)^2}{4}
                -\left(j+\frac{1+\beta}2\right)^2\right)\right],
\end{equation}
where $\mathcal A_{0,T}=I$ and the empty product is one. For $0<\beta<2$,
\begin{equation}\label{eq:pv}
 \mathcal A_{\beta,T} f(x)=c_0 T^{-\beta} f(x)
 +c_1\operatorname{pv}\int\frac{f(x)-f(y)}{|x-y|^{d+\beta}}\dd A(y)
\end{equation}
where $c_0,c_1>0$ depend only on $d,\beta$. Indeed $k_l(z)-k_0(z)$ continues to $\Re z<d+2$ by $P_l(1-2v)-1=O_l(v)$. Substituting $z=d+\beta$ gives $c_1>0$ since $\Gamma(-\beta/2)<0$, and $c_0$ is \eqref{eq:inv} at $\alpha=\beta,T=1,l=0$. For smooth functions take concentric truncations in the principal value. The linear term has zero angular average and the quadratic remainder is integrable. Verify first for finite harmonic sums and then take the smooth limit.

\subsection{Tests and the flat limit}
Suppose $\psi$ is supported in $B_t(y)$, $0<t\le cT$, with $|\nabla^j\psi|\le C_j t^{-j}$ through order $2k+2$. Then
\begin{equation}\label{eq:scaled-test}
 |\mathcal A_{\alpha,T}\psi(x)|
       \le C t^{-\alpha}(1+d_g(x,y)/t)^{-d-\gamma}
\end{equation}
where $d_g$ is geodesic distance, $\gamma=\beta$ for $\beta>0$ and $\gamma=1$ otherwise. First apply the differential part of \eqref{eq:fact}, giving bounds $O(t^{-2k-j})$ through order two. In \eqref{eq:pv} cancel the linear term within distance $t$ and integrate directly outside. For $d_g(x,y)\ge2t$ use only the support area bound $Ct^d$. The purely differential case is immediate. Thus if $F$ has absolute integral at most $M$ on each unit ball, for $1\le t\le cT$,
\begin{equation}\label{eq:test}
              \left|\int F\mathcal A_{\alpha,T}\psi\right|
                                      \le C M t^{d-\alpha} ,
\end{equation}
by covering dyadic annuli with unit balls, using at most $C(1+t)^d$ balls within radius $t$. Unspecified integrals on the sphere are taken with respect to area.

As $T\to\infty$ place a fixed smooth compactly supported Euclidean test in normal coordinates at any center and extend by zero. Then $\mathcal A_{\alpha,T}\psi$ converges uniformly on compact sets to
\begin{equation}\label{eq:flat}
                       c_2(-\Delta_{\R^d})^{\alpha/2}\psi
\end{equation}
for $c_2>0$, using Fourier kernel $e^{-\ii x\cdot\xi}$. Smooth local metric convergence handles the differential part. In the principal value the contribution within distance $\eta$ is $O(\eta^{2-\beta})$, and that beyond $B$ is $O(B^{-\beta})$. Take the limit directly in between. Integrating $1-\cos(z\cdot\xi)$ and using rotation and scaling gives a positive multiple of $|\xi|^\beta$ as multiplier of the Euclidean principal value. For sequences with uniformly bounded absolute integral on unit balls, \eqref{eq:scaled-test} controls the tails uniformly in pairings.

\subsection{The variable discrepancy scale}
Return to radius $R$ and put
\[
 M=1+\max_y\int_{B_1(y)} |U-m_b|\dd A,\qquad L=M^{1/\alpha}.
\]
By \eqref{eq:fund} and \eqref{eq:test},
\begin{equation}\label{eq:count}
 \left|\sum_j\psi(x_j)-\int\psi\right|\le CM t^b,\quad
                   \#(X\cap B_t(y))\le C(t^d+M t^b)
                 \quad(1\le t\le cR)
\end{equation}
using for the second estimate a nonnegative cutoff equal to one in the inner ball and vanishing outside a larger ball. For $t\ge cR$ use total area for the count bound. If a ball of radius $t$ is empty, a cutoff equal to one on the inner half-ball gives $ct^d\le CM t^b$. If its radius exceeds $cR$ first truncate to $cR$. Hence
\begin{equation}\label{eq:hole}
                         \max_y d_g(y,X)\le C L .
\end{equation}

\subsection{Excluding macroscopic discrepancy in a unit window}
We first show $M=o(R^\alpha)$, controlling both signs. Remove the near part of $r^{-b}$ smoothly at scale $\eta R$, retaining $K=r^{-b}\chi(r/(\eta R))$, where $\chi$ is smooth with values in $[0,1]$, zero on $[0,1]$ and one on $[2,\infty)$. For fixed $0<\eta<1/10$, equidistribution and compactness of the centers on the unit sphere yield
\begin{equation}\label{eq:trunc}
 \sup_x\left|\sum_j K(x,x_j)-m_b\right|
                  \le C(\eta R)^\alpha+o_\eta(R^\alpha).
\end{equation}
Use a finite net in supremum norm for the unit-sphere kernels and integrate the truncation loss directly. Write $A_\eta$ for the right side. The near kernel is nonnegative, so negative discrepancies are everywhere bounded by $A_\eta$. At each site $x_i$, by \eqref{eq:node} and \eqref{eq:trunc},
\begin{equation}\label{eq:near}
 \sum_{\substack{j\ne i\\ r(x_j,x_i)\le\eta R/2}}
 (1+r(x_j,x_i))^{-b}\le C(1+A_\eta).
\end{equation}
Indeed within radius $1/2$ each listed kernel is bounded below by a constant times the indicated summand and belongs entirely to the near part. Deleting its own far kernel costs at most a constant.

For any $y$ choose a nearest site $x_i$. If $r(y,x_j)\le\eta R/4$, then $r(x_i,x_j)\le2r(y,x_j)$. Each kernel integrates on $B_1(y)$ to at most $C(1+r(y,x_j))^{-b}$. Thus the potential of sources within $\eta R/4$ integrates on that unit ball to at most $C(1+A_\eta)$, including the nearest site. Apply \eqref{eq:trunc} to $U$ again with parameter $\eta/16$, so all near contributions are already included. This gives
\[
                  \limsup_{R\to\infty} M/R^\alpha\le C\eta^\alpha .
\]
Let $\eta\downarrow0$.

\section{The limit at maximum discrepancy}\label{sec:blow}
Suppose the local $L^1$ estimate in \eqref{eq:unit} fails and choose a sequence $M\to\infty$. Necessarily $R\to\infty$ by bounded local integrals of each singular kernel for bounded point counts. Choose a maximizing center $o$ for $M$. Using $L$ as unit of length, write $T=R/L\to\infty$ for the new sphere radius, with subscript $T$ on geodesic balls, chord lengths and area element. Write $z_j$ for the position of $x_j$ in these units. Set
\[
 \mu_T=L^{-d}\sum_j\delta_{z_j},\quad
 V_T=\frac{U-m_b}{M}
     =\int r_T(\cdot,y)^{-b}\,\dd\mu_T(y)-m_b/M .
\]
Here $m_b/M$ is the area integral of the single-source kernel on the sphere of radius $T$. By \eqref{eq:count} and the definition of $M$,
\begin{equation}\label{eq:local}
 \mu_T(B_{t,T}(z))\le C(t^d+t^b),\qquad
         \int_{B_{t,T}(z)}|V_T|\,\dd A_T\le Ct^d
                 \quad(t\ge L^{-1}) ,
\end{equation}
where the second estimate follows by covering with balls of unit original radius. By \eqref{eq:hole} the new covering radius is uniformly bounded.

\subsection{Near and far potentials}
In normal coordinates at $o$ choose a subsequence for which $\mu_T$ converges weakly locally to a nonnegative measure $\mu$. We can also arrange local convergence of the site sets to a closed set $\Lambda$, in the sense of uniform convergence of distance functions on compact sets. Indeed the distance functions are equicontinuous and bounded. Passing to subsequences of nearest points identifies the limit with distance to its zero set. Thus
\[
          \supp\mu\subset\Lambda,\qquad
                   \sup_{z\in\R^d}\dist(z,\Lambda)\le B
\]
for fixed $B$. We show, after further extraction, that
\begin{equation}\label{eq:conv}
 V_T\longrightarrow V\quad\text{strongly in }L^1_{\rm loc}(\R^d),\qquad
                               \|V\|_\infty\le C
\end{equation}
and also, after deleting any at most two sources,
\begin{equation}\label{eq:vlow}
                      U_{-J}-m_b\ge-C M .
\end{equation}

Fix a center $z$ and work in $B_{2,T}(z)$. Choose a smooth cutoff $0\le\zeta\le1$ equal to one on $B_{4,T}(z)$ and zero outside $B_{6,T}(z)$. Write $V_T=A_T+F_T$, where
\[
 A_T(x)=\int\zeta(y)r_T(x,y)^{-b}\,\dd\mu_T(y),\qquad
 F_T(x)=\int_{y\ne x}(1-\zeta(y))r_T(x,y)^{-b}\,\dd\mu_T(y)-m_b/M .
\]
The $A_T$ are uniformly bounded in $L^1$ and for a fixed center converge strongly in $L^1$ to the corresponding local potential. Indeed truncation at distance $\eta$ costs $O(\eta^\alpha)$ in $L^1$ by integrating first in $x$. Use weak convergence of measures and uniform convergence of the truncated kernels for the rest. For an integer $h>\max(1,\alpha)$ the $h$th covariant derivative of $F_T$ is uniformly bounded. Each source contributes kernel derivative at most $C_h r_T^{-b-h}$, as seen by differentiating near and away from the diagonal on the unit sphere and rescaling. Sum over dyadic annuli by \eqref{eq:local} using $h>\alpha$.

Since $F_T$ also has bounded $L^1$ norm, in the inner ball
\[
                    |F_T|+|\nabla F_T|\le C .
\]
Indeed in normal coordinates based at any interior point expand along radial geodesics through order $h-1$. The covariant derivative bound controls the remainder, so the polynomial has bounded $L^1$ norm in a ball of fixed radius. Equivalence of norms on polynomials controls the constant and linear coefficients. All constants are independent of the center, so take a locally uniformly convergent subsequence of the far terms. The local potential is nonnegative and removing two sources decreases the far part by at most $O(L^{-d})$, proving \eqref{eq:vlow}. Diagonal extraction gives strong local convergence and the second part of \eqref{eq:local} with Lebesgue differentiation proves \eqref{eq:conv}. This works at any smaller fixed cutoff scale with scale-dependent bounds.

By \eqref{eq:fund}, $\mathcal A_{\alpha,T}V_T=c_{d,\alpha}(\mu_T-\dd A_T)$. Testing against compactly supported smooth Euclidean functions and using \eqref{eq:flat} and its tail control yields
\begin{equation}\label{eq:vlim}
                     (-\Delta)^{\alpha/2} V=c_3(\mu-\dd x)
                         \quad\text{in }\R^d,\qquad c_3>0 .
\end{equation}

\subsection{The limit retains nonzero discrepancy}
We show $V\ne0$. Otherwise \eqref{eq:vlim} implies $\mu=\dd x$. For fixed small $\eta>0$ change the cutoff above to one centered at $o$, equal to one on $B_{\eta,T}(o)$ and supported in $B_{2\eta,T}(o)$. The far part on $B_{\eta/2,T}(o)$ converges locally uniformly to the negative of the Euclidean local potential, which lies in $[-C\eta^\alpha,0]$. Indeed the local $L^1$ limit uniquely determines subsequential limits, and the truncated potential of Lebesgue measure is continuous. Hence
\begin{equation}\label{eq:smallfar}
  \sup_{B_{\eta/3,T}(o)} |F_T|\le C\eta^\alpha+o_\eta(1).
\end{equation}

Now use \emph{original lengths}. If the nearest node $x_i$ to $o$ satisfies $d_g(o,x_i)\le\eta L/8$, then $B_1(x_i)$ lies in the range of \eqref{eq:smallfar}. Sources with $\zeta=1$ are counted fully in the near potential. Apply \eqref{eq:node} with the contribution of $x_i$ deleted to get
\[
 \sum_{\substack{j\ne i\\d_g(o,x_j)\le\eta L}}
          (1+r(x_i,x_j))^{-b}
             \le C+C M(\eta^\alpha+o_\eta(1)).
\]
Here $\zeta$ depends only on the source position and $x_i$ itself contributes nothing to the far part. Otherwise there are no points in the ball of radius $\eta L/8$. In either case the nearest-site triangle comparison and unit-ball integral bound for each source show that all sources within $\eta L/8$ of $o$ contribute at most the displayed right side plus a constant to the potential integral on $B_1(o)$. Use \eqref{eq:smallfar} once more with $\eta/20$ in place of $\eta$ to obtain
\[
 \frac1M\int_{B_1(o)}|U-m_b|\,\dd A
              \le C/M+C\eta^\alpha+o_\eta(1).
\]
The left side tends to one, a contradiction as $\eta\to0$. This step uses single-point comparison on the original scale. Equidistribution of the limiting measure alone would allow concentration at much smaller scales.

\subsection{The original potential and the contact set}
By \eqref{eq:vlow} and \eqref{eq:mean}, at each $x_j$ for original lengths $0<u\le c_0R$,
\begin{equation}\label{eq:pavg}
 \mathcal M_u P_j\le p_j+C M u^2,\qquad
             \dashint_{B_u(x_j)} P_j\le p_j+C M u^2 .
\end{equation}
Indeed $K_u1\le Cu^2$, while $(h(u)-1)(p_j-m)$ is bounded above by $Cu^2$ by \eqref{eq:p-upper}, \eqref{eq:p-neg} and the sign and growth bounds on $h-1$. Radial integration gives the second estimate. For $s>0$ restore the self term in the ball $u=1$, where its average is $O(1)$. Using $P\ge m-C$ gives
\[
                    m-C M\le p_j\le m+C\qquad(s>0).
\]
For $s=0$ comparison with another site on $B_1(x_j)$ gives $P(x)\ge p_i-D-\log(1+d_g(x_i,x_j))$. The logarithmic self kernel has bounded mean absolute value in this ball, so interchanging the sites gives
\begin{equation}\label{eq:plog}
           |p_i-p_j|\le C M+\log(1+d_g(x_i,x_j))\qquad(s=0).
\end{equation}

Choose a nearest site $x_{i_0}$ to $o$ and introduce
\[
                   W_T(x)=\frac{P(x)-p_{i_0}}{L^{\alpha+2}}
\]
using original potential values at arguments in the new scale. By \eqref{eq:one}, $P(x)\ge p_{i_0}-D+\Phi_s(r(x,x_{i_0}))$, so $W_T\ge-o(1)$ on any fixed ball in the new units. Uniformly at sites in this ball,
\[
                  |p_j-p_{i_0}|/L^{\alpha+2}\to0.
\]
For positive exponents use the $CM$ bound just proved, for zero use \eqref{eq:plog}, and for negative exponents use the difference bound $C(1+r^{-s})$ and $\alpha+2=d-s$. Thus for every fixed radius $t>0$ in the new scale, at sites $z_j$ in bounded regions,
\begin{equation}\label{eq:wavg}
                     \dashint_{B_{t,T}(z_j)} W_T\le C t^2+o(1).
\end{equation}
Indeed take $u=tL$ in \eqref{eq:pavg}. The average self term divided by $L^{d-s}$ is $O_t(L^{-d})$ or $O_t(L^{-d}(1+\log L))$ in the logarithmic case. The constant $C$ is independent of $t$ and the remainder need only vanish at each fixed $t$.

By covering and the lower bound, $W_T$ is locally bounded in $L^1$. Pass to a subsequence converging weakly as local measures to a nonnegative distribution $W$. By \eqref{eq:lap},
\[
    \Delta_T W_T=-\alpha V_T+\kappa T^{-2}W_T
                           +\frac{\kappa(p_{i_0}-m)}{M R^2} .
\]
The last term tends to zero by the $CM$ estimate for positive exponents and by \eqref{eq:p-neg} and $s>-2$ for negative ones. For zero exponent the coefficient vanishes. By smooth convergence of the normal coordinate metrics,
\begin{equation}\label{eq:wlim}
                   W\ge0,\qquad \Delta W=-\alpha V .
\end{equation}
Since $V$ is bounded, $W$ has a continuous representative. For instance, subtract the Newtonian potential of the bounded source on each ball to obtain a harmonic distribution. Let nodes tend to a point of $\Lambda$ in \eqref{eq:wavg}. The limit measure gives no mass to ball boundaries, so smooth approximation or the lower bound for $W_T$ permits passage to the limit. Thus $\dashint_{B_t(z)}W\le Ct^2$ for all $z\in\Lambda$, whence $W=0$ on $\Lambda$ by $t\downarrow0$. Taking $t=B+2$ and using the covering bound for $\Lambda$ gives uniformly bounded unit-ball means of $W$. Since $\Delta W\ge-C$, add a fixed quadratic centered at each point and apply the submean inequality to get a global bound. Together with \eqref{eq:vlim} this yields
\begin{equation}\label{eq:obst}
 0\le W\le C,\quad W|_{\supp\mu}=0,\qquad
           (-\Delta)^\tau W=c_4(\mu-\dd x),\qquad
          \tau=1+\alpha/2,\quad c_4>0 .
\end{equation}
The fractional power is defined by duality on smooth compactly supported tests. To transfer derivatives in \eqref{eq:wlim}, first multiply $(-\Delta)^{\alpha/2}\psi$ by a large-ball cutoff. This function and its derivatives through order two are integrable by the flat limits of \eqref{eq:fact}, \eqref{eq:pv} or direct far-field differentiation, so the large-ball boundary terms vanish.

\section{A weighted quadratic form and rigidity}\label{sec:liou}

\subsection{A Euclidean lemma}
\begin{lem}\label{lem:positive}
Let $\tau>1$, $H>0$, $w(x)=(1+|x|^2)^{-(d+1)/2}$ and $w_H(x)=w(x/H)$. For every smooth real function $u$ bounded with all derivatives,
\begin{equation}\label{eq:weighted}
     \int_{\R^d} w_H u (-\Delta)^\tau u
               \ge -C H^{-2\tau}\int_{\R^d}w_H u^2 ,
\end{equation}
where $C$ depends only on $d,\tau$.
\end{lem}
\begin{proof}
By scaling take $H=1$. Write $P_0=(-\Delta)^\tau$, initially with $u$ smooth and compactly supported. Take smooth $\psi_j$ supported in fixed-radius balls centered at $j\in\Z^d$ with $\sum_j\psi_j^2=1$ and uniform bounds on derivatives of every fixed order. For instance divide lattice translates of a fixed nonnegative bump by the square root of their sum of squares. Set $c_j=w(j)$ and $a_j=\psi_j\sqrt{w/c_j}$, again with uniform derivative bounds. Let $H^\tau$ denote the inhomogeneous Euclidean Sobolev space. Expanding gives
\[
 \int w u P_0 u=\sum_j c_j
   \left(\|(-\Delta)^{\tau/2}(a_j u)\|_2^2
                    -\langle a_j u,[P_0,a_j]u\rangle\right).
\]
The sum of the first terms is at least $c\mathcal E-C\int w u^2$, where $\mathcal E=\sum_j c_j\|a_j u\|_{H^\tau}^2$.

For each $j$ take $\chi_j$ equal to one on the unit neighborhood of $\supp a_j$, supported in a larger fixed ball with uniform derivative bounds. For compactly supported smooth $f$,
\begin{equation}\label{eq:comm}
      \|[P_0,a_j]f\|_{H^{-\tau+1/2}}\le C\|f\|_{H^{\tau-1/2}} .
\end{equation}
Indeed the Fourier kernel is a constant times $(|\xi|^{2\tau}-|\eta|^{2\tau})\widehat a_j(\xi-\eta)$. Put $\langle x\rangle=(1+|x|^2)^{1/2}$. The mean value theorem bounds the difference by $C|\xi-\eta|(\langle\xi\rangle^{2\tau-1}+\langle\eta\rangle^{2\tau-1})$. Multiplication by $\langle\xi\rangle^{-\tau+1/2}\langle\eta\rangle^{-\tau+1/2}$ leaves only fixed polynomial growth in the difference variable. Use uniform rapid decay of $\widehat a_j$ and the convolution inequality.

Take $f=\chi_j u$ in \eqref{eq:comm}. Then $\sum_j c_j\|\chi_j u\|_{H^\tau}^2\le C\mathcal E$ since $\chi_j u=\sum_i(\chi_j\psi_i\sqrt{c_i/w})a_i u$, involving only boundedly many neighboring $i$ with $c_i,c_j$ comparable. The multipliers are compactly supported with uniform smooth bounds. Boundedness of multiplication follows by Fourier convolution and the triangle inequality for the weights. The analogous $L^2$ sum is bounded by $C\int w u^2$. Thus for any $\epsilon>0$ the local commutator terms sum in absolute value to at most $\epsilon\mathcal E+C_\epsilon\int w u^2$, using $\|v\|_{H^{\tau-1/2}}^2\le\epsilon'\|v\|_{H^\tau}^2+C_{\epsilon'}\|v\|_2^2$.

It remains to estimate $P_0((1-\chi_j)u)$ on $\supp a_j$. For integer $\tau$ it vanishes. Otherwise the off-diagonal kernel of $P_0$ has absolute value at most $C|x-y|^{-d-2\tau}$. Split $\tau$ into an integer and a fractional part in $(0,1)$ and differentiate the principal value kernel off the diagonal by the integer power of the Laplacian. The remaining terms thus sum in absolute value to at most
\[
           C\iint w(x)|u(x)u(y)| (1+|x-y|)^{-d-2\tau}\,\dd x\,\dd y
                     \le C'\int w u^2 ,
\]
using $2|u(x)u(y)|\le u(x)^2+u(y)^2$ and $w*(1+|\cdot|)^{-d-2\tau}\le Cw$, obtained by splitting into $|x|\ge|y|/2$ and its complement in the integral at $y$. Absorb the local terms. For general bounded smooth $u$ as in the statement use large-ball cutoffs with uniform bounds on each fixed derivative. Their images after multiplication by $u$ and application of $P_0$ converge pointwise and are uniformly bounded by the integer derivatives and the principal value formula for the fractional part. Integrability of $w$ and bounded convergence finish the proof.
\end{proof}

\begin{cor}\label{cor:obst}
For continuous bounded $W$ and nonnegative $\mu$ of uniformly bounded mass on unit balls, the only solution of \eqref{eq:obst} is $W=0$, $\mu=\dd x$.
\end{cor}
\begin{proof}
Take a smooth compactly supported nonnegative probability kernel $\rho$ and rescale to $\epsilon$. Then $u=W*\rho_\epsilon$ satisfies $P_0 u=c_4(\mu*\rho_\epsilon-1)$ by testing the distributional identity against translates. The function and all derivatives are bounded. Substitute into \eqref{eq:weighted} and for fixed $H$ let $\epsilon\downarrow0$. Then
\[
            \int w_H u (\mu*\rho_\epsilon)
                       \longrightarrow\int w_H W\,\dd\mu=0 ,
\]
by continuity and local uniform convergence on compact sets, controlling tails by the unit-ball mass bound, boundedness of $W$ and summability of the weight. Hence
\[
      c_4\int w_H W\le C H^{-2\tau}\int w_H W^2
                \le C H^{-2\tau}\|W\|_\infty\int w_H W .
\]
Take $H$ large. Positivity of $w_H$ gives $W=0$ and the equation gives the rest.
\end{proof}

\subsection{Separation and covering}
Corollary~\ref{cor:obst} and \eqref{eq:wlim} would give $V=0$, contradicting nonvanishing in Section~\ref{sec:blow}. Thus $M$ is bounded. By \eqref{eq:count} and \eqref{eq:hole} we have covering and local count bounds. Repeat the near and far decomposition on original unit balls. By \eqref{eq:count} and the unit-ball absolute integral estimate the far part minus $m_b$ and its first derivatives are uniformly bounded. Thus deleting all sources within any fixed radius $c>0$ of a given center leaves $U$ there within $C_c$ of $m_b$. Removing boundedly many distant sources also preserves a lower bound. This gives all assertions of \eqref{eq:unit}.

For two sites $x_i,x_j$ put $\delta=r(x_i,x_j)$. At $x_i$ take $J=\{i,j\}$. For $\delta\le1$,
\[
       F_J(x_i)=p_i-m-\Phi_s(\delta).
\]
This is uniformly bounded above for $s>0$. For $s<0$, \eqref{eq:p-neg} gives $|F_J(x_i)|\le C(1+R^{-s})$. For $s=0$ we have $h=1$. Thus the lower bound after deletion and \eqref{eq:mean} give
\[
             \mathcal M_t P_{-J}\le P_{-J}(x_i)+C t^2
\]
for $0<t\le t_0$ and sufficiently small fixed $t_0$. Restore the contribution of $x_j$ in the single-point comparison. For $\delta\le t/8$ chord length from $x_j$ to the averaging sphere is at least $t/2$, so
\begin{equation}\label{eq:last}
                 \Phi_s(\delta)-\Phi_s(t/2)\le D+C t^2 .
\end{equation}
For $s\ge0$ fix $t$ to get separation. For $s<0$ take a common constant $C$ for $0\le D\le1$. With $a=-s\in(0,2)$ the left side is at least $c_a t^a$. First choose small fixed $t$ with $Ct^2\le c_a t^a/4$, then $D_*\le c_a t^a/4$ to obtain a contradiction. This includes bounded $N\ge2$ by taking $t_0$ smaller than every $c_0R$ and noting that $M$ and the required bounds after deletion hold directly for bounded counts. This proves Theorem~\ref{thm:sub}.\hfill$\square$

\section{Critical Riesz potentials and adjacent exponents}\label{sec:scritical}
We now give an independent geometric argument. Let $d\ge1$ and take $N$ distinct points $X=\{x_1,\ldots,x_N\}$ on the sphere of radius $R$ and area $N=\Omega_d R^d$, where $\Omega_j$ denotes the area of the unit $j$-sphere. Write $|x-y|$ for chord length, $d_g$ for geodesic distance and $B_h$ for a geodesic ball. Set
\[
 K(r)=r^{-s}\quad(s>0),\qquad K(r)=-\log r\quad(s=0),
 \qquad U_i(x)=\sum_{j\ne i}K(|x-x_j|).
\]
Fix $\epsilon\ge0$ and assume
\begin{equation}\label{sc:stable}
                     U_i(x_i)\le \inf_x U_i(x)+\epsilon
                         \qquad(1\le i\le N).
\end{equation}
The tolerance is measured on the dilated sphere. Global minimizers have $\epsilon=0$, but we require only a bound on improvement by moving one site at a time.

\begin{thm}\label{thm:scritical}
Suppose either $s>0$ and $s\ge d-2$, or $d=2$ and $s=0$. If $s>d$, assume in addition that $\epsilon=0$. For all sufficiently large $N$ every set satisfying \eqref{sc:stable} has
\[
         \min_{i\ne j}|x_i-x_j|\ge c,\qquad
                         \max_x d_g(x,X)\le C .
\]
At $s=d$, for every center $y$ and $2\le h\le R$,
\begin{equation}\label{sc:disc}
             \big|\#(X\cap B_h(y))-|B_h(y)|\big|
                         \le C h^d/\log h ,
\end{equation}
where $|\cdot|$ denotes cap area. All constants depend only on $d,s,\epsilon$.
\end{thm}

First assume $s>d-2$ and $s>0$. Introduce an extra positive variable in the kernel and normalize by its mean. A maximum principle then controls both extrema and still gives a constant-order bound at $s=d$.

\subsection{Monotonicity of the regularized extrema}
Write $q=s/2$, take $t>0$ and put
\begin{equation}\label{sc:W}
 \begin{split}
 W(t,x)&=\sum_{i=1}^N (|x-x_i|^2+t^2)^{-q},\\
 m(t)&=\frac1N\int W(t,x)\,\dd A(x)\\
     &=\Omega_{d-1}\int_0^{2R}
                (r^2+t^2)^{-q}r^{d-1}(1-r^2/(4R^2))^{(d-2)/2}\,\dd r ,
 \end{split}
\end{equation}
by chord polar coordinates and equality of area and count. For all $s>0$,
\begin{equation}\label{sc:monotone}
         \min_x W(t,x)/m(t)\ \text{nondecreasing},\qquad
         \max_x W(t,x)/m(t)\ \text{nonincreasing}.
\end{equation}
To see this set $z=1+t^2/(2R^2)$, $u=x\cdot x_i/R^2$. Each summand equals $(2R^2)^{-q}(z-u)^{-q}$. Since $\Delta_{S^d}=(1-u^2)\partial_u^2-du\partial_u$ on zonal functions,
\begin{equation}\label{sc:pde}
 \big[\Delta_{S^d}+(z^2-1)\partial_z^2
          +(s+2-d)z\partial_z+q(q+1-d)\big]W=0 .
\end{equation}
Indeed the second derivative terms give $q(q+1)(z+u)$ times the common factor $(2R^2)^{-q}(z-u)^{-q-1}$, cancelling the other terms. Here the angular Laplacian is on the unit sphere. Averaging shows that $m$ satisfies the same equation. Thus $W/m$ satisfies the equation with no zeroth-order term and with $2(z^2-1)\partial_z\log m$ added to the first derivative coefficient. Apply the maximum and minimum principles on closed cylinders $1<z_1\le z\le z_2$. For fixed $R$, $W/m$ tends uniformly to one as $z_2\to\infty$ at the upper end, with mean one on each slice. This proves \eqref{sc:monotone}.

For $s>d-2$ and $0<t\le R$,
\begin{equation}\label{sc:mder}
                     c t^{d-s}\le -t m'(t)\le C t^{d-s}.
\end{equation}
Differentiate \eqref{sc:W} and use $r=tv$ on $r\le R$. The lower bound uses $0\le v\le1$ and the upper bound uses $\int_0^\infty v^{d-1}(1+v^2)^{-q-1}\,\dd v<\infty$. On $r\ge R$ use total area, giving $O(t^2 R^{d-s-2})$, also for $d=1$.

\subsection{Uniform separation}
Write $M=\max_i U_i(x_i)$ and $U(x)=\sum_i K(|x-x_i|)$. Since $s>0$, \eqref{sc:stable} implies $U(x)\ge M-\epsilon$. For fixed $t\in(0,1)$, at a minimum $y$ of $W(t,\cdot)$ use right difference quotients in \eqref{sc:monotone} to get
\begin{equation}\label{sc:min}
  s t^2\sum_i(|y-x_i|^2+t^2)^{-q-1}
       =-t\partial_t W(t,y)
       \le -t m'(t)\frac{W(t,y)}{m(t)}
       \le C t^{d-s}.
\end{equation}
No differentiability of the minimizer in $t$ is needed. If $|y-x_i|\le t$, the left side is at least $ct^{-s}$. Thus for a small fixed $t=t_0$ depending only on $d,s$, all sites lie farther than $t_0$ from $y$. For $r\ge t_0$ use
\[
 0\le r^{-s}-(r^2+t_0^2)^{-q}
           \le C_s t_0^2(r^2+t_0^2)^{-q-1},
\]
and \eqref{sc:min} to obtain $U(y)-W(t_0,y)\le C$. Thus everywhere $W(t_0,x)\ge M-C$. Comparing the two potentials at $x_i$ gives
\[
 \sum_{j\ne i}
    \big(|x_i-x_j|^{-s}-(|x_i-x_j|^2+t_0^2)^{-q}\big)
            =U_i(x_i)+t_0^{-s}-W(t_0,x_i)\le C .
\]
Each summand is nonnegative and diverges as the chord length tends to zero, giving fixed separation. Consequently each cap of radius $h$ contains $O((1+h)^d)$ sites.

\subsection{Upper bounds and empty balls}
Still assume $s>d-2$, $s>0$. Fix a small radius $c_0$ far below the separation bound. On each $B_{c_0}(x_i)$ the covariant Hessian of $U_i$ is uniformly bounded. Indeed each source contributes at most $C_s|x-x_j|^{-s-2}$ and we sum in dyadic annuli about $x_i$ using $s+2>d$. Move a fixed small distance in each unit direction and its opposite. By \eqref{sc:stable} and Taylor's formula $|\nabla U_i(x_i)|\le C$. Thus $U_i\le M+C$ throughout this ball. Outside all such balls $U$ is subharmonic since
\begin{equation}\label{sc:lap}
 \Delta_{S_R^d,x}|x-y|^{-s}
   =s |x-y|^{-s-2}
          \left(s+2-d+(2d-2-s)\frac{|x-y|^2}{4R^2}\right)\ge0 .
\end{equation}
The bracket is affine with endpoint values $s+2-d,d$ at arguments $0,1$. By the boundary maximum principle $U\le M+C$ outside the balls. Inside them $W(t_0,x)\le U_i(x)+t_0^{-s}\le M+C$. Combining with the lower bound gives
\begin{equation}\label{sc:osc}
  |M-m(t_0)|\le C,\qquad |W(t,x)-m(t)|\le C\qquad(t\ge t_0),
\end{equation}
where the second estimate uses \eqref{sc:monotone} and decrease of $m$. In particular for $s=d$, $M=\Omega_{d-1}\log R+O(1)$ by comparison with $1/r$ in \eqref{sc:W} over $[1,R]$. Each $U_i(x_i)$ has the same expression since $W(t_0,x_i)\le U_i(x_i)+t_0^{-s}$.

Suppose a cap of radius $1\le h\le R$ centered at $y$ contains no sites. For $t_0\le t\le h$, by separation and dyadic summation,
\begin{equation}\label{sc:vacant}
 \begin{split}
  m(t_0)-m(t)-C
      &\le U(y)-W(t,y)\\
      &\le C_s t^2 \sum_i |y-x_i|^{-s-2}
                  \le C t^2 h^{d-s-2}.
 \end{split}
\end{equation}
For $s=d$ take $t=h$. By \eqref{sc:mder} the left side is at least $c\log h-C'$, bounding $h$. For $d-2<s<d$ take $t=\delta h$ with $\delta>0$ fixed small. If $t<t_0$ the claim follows immediately. Otherwise the left side is at least $c(\delta h)^{d-s}-C'$ and the right at most $C\delta^2 h^{d-s}$. Use $d-s<2$ and take $\delta$ sufficiently small. Finally for $s>d$ we have $\epsilon=0$. Cap area comparison gives a pair at bounded distance, whence $U(y)\ge M\ge c_s$. Separation gives $U(y)\le C h^{d-s}$. This proves covering in all three cases, truncating larger empty balls first at radius $R$.

\subsection{Point count discrepancy at criticality}
For $s=d$ put
\[
 K_h(r)=(r^2+t_0^2)^{-d/2}-(r^2+h^2)^{-d/2},
       \qquad b_h=m(t_0)-m(h)\asymp \log h
\]
for $2\le h\le R$. This nonnegative kernel integrates to $b_h$ on the sphere. For $B=B_h(y)$, \eqref{sc:osc} yields
\[
 \sum_i\int_B K_h(|x_i-z|)\,\dd A(z)=b_h|B|+O(h^d).
\]
The absolute difference of the left side from $b_h\#(X\cap B)$ is bounded by
\[
 \sum_i\int K_h(|x_i-z|)
                |{\bf1}_{B}(x_i)-{\bf1}_{B}(z)|\,\dd A(z) .
\]
For $d_g(x_i,z)\le1$ only the $O(h^{d-1})$ sites in the unit boundary neighborhood contribute, each a bounded integral. For $r<d_g(x_i,z)\le2r$, $1\le r\le h$, only the $O(h^{d-1}r)$ sites in the $2r$ boundary neighborhood contribute, again each a bounded integral. These counts use separation and the boundary neighborhood area estimate from polar coordinates. For $d_g(x_i,z)\ge h$ use $K_h(u)\le Ch^2u^{-d-2}$. For $x_i\in B$ integrate first in $z$, and for $z\in B$ first sum over sites using separation. Both parts are $O(h^d)$. Dyadic summation gives total error $O(h^d)$, and division by $b_h$ proves \eqref{sc:disc}.

\subsection{The endpoint $s=d-2$, including logarithms in dimension two}
Now let $d\ge3$, $s=d-2$ or $d=2$, $s=0$. Write $U=\sum_i K(|x-x_i|)$ and $M_i=U_i(x_i)$. By \eqref{sc:lap} and small-ball flux, distributionally
\begin{equation}\label{sc:end}
       \Delta U_i=A_i-b_d\sum_{j\ne i}\delta_{x_j},
\qquad
 (A_i,b_d)=
 \begin{cases}
   \big(\frac{d(d-2)}{4R^2} U_i,\ (d-2)\Omega_{d-1}\big),&d\ge3,\\
   \big(\frac{N-1}{2R^2},\ 2\pi\big),&d=2 .
 \end{cases}
\end{equation}
In dimension two differentiate the negative logarithm of chord length directly.

Let $h_i(r)$ be the average of $U_i$ on the boundary of the geodesic cap at $x_i$ of radius $r$, with boundary area $S(r)=\Omega_{d-1}(R\sin(r/R))^{d-1}$. For $0<r\le1$ with $\partial B_r(x_i)$ disjoint from the sites, radial integration gives
\[
 S(r) h_i'(r)=\int_{B_r(x_i)}A_i\,\dd A
                  -b_d\#\{j\ne i:d_g(x_i,x_j)<r\}.
\]
This follows from the divergence theorem. We integrate in $r$ on the intervals between the finitely many exceptional radii. The average is continuous even at radii meeting sites since the boundary has dimension $d-1$ and the power singularity of order $d-2$ or the logarithm is uniformly integrable in local smooth boundary coordinates.

The integral of $A_i$ in the ball is at most $Cr^d$, immediately in dimension two. In higher dimensions \eqref{sc:stable} and averaging give $M_i\le CR^2$. Discard the negative count term and integrate from zero to $r$, using $S(r)\asymp r^{d-1}$ to get
\[
 \sup_{0\le r\le1} h_i(r)\le M_i+\frac{C}{R^2}\sup_{0\le r\le1}h_i(r)
                      \le C'R^2
\]
by absorption for large $R$. This gives the required ball integral estimate. If a neighbor has geodesic distance $\delta<1$ to $x_i$,
\[
       -\epsilon\le h_i(1)-M_i
                       \le C-c\int_\delta^1 r^{1-d}\,\dd r .
\]
Divergence as $\delta\downarrow0$ gives fixed separation.

We give a covering argument avoiding possibly large long-range potential differences in the two-dimensional logarithmic case. In a fixed small ball at $x_i$ the function $u_i=U_i-M_i+\epsilon$ is nonnegative and subharmonic. Integrating the flux bound gives $h_i(r)-M_i\le Cr^2$ and hence a uniform bound for the integral of $u_i$ there, so $u_i\le C$ on a slightly smaller ball. Here and below the spherical submean inequality follows directly by integrating the Laplacian on caps. For a smooth cutoff $\chi$ supported in this smaller ball,
\[
       \int \chi^2|\nabla u_i|^2
             \le 4\int u_i^2|\nabla\chi|^2 ,
\]
by multiplying $\Delta u_i\ge0$ by $\chi^2u_i$ and integrating by parts. For $V=U_i$ or $U$ away from the corresponding sources the Bochner identity gives
\[
 \tfrac12\Delta|\nabla V|^2
   =|\nabla^2 V|^2+\langle\nabla V,\nabla\Delta V\rangle
                                  +(d-1)R^{-2}|\nabla V|^2\ge0 ,
\]
with nonnegative middle term by \eqref{sc:end}. Another use of the submean inequality gives $|\nabla U_i|\le C$ in a still smaller fixed ball. Remove such balls of equal radii about the sites. On the boundary of the remaining region $|\nabla U|$ is uniformly bounded, hence so it is throughout.

If a ball of radius $1\le h\le R$ is empty, choose the small radii below $1/4$. Then $|\nabla U|\le C$ in the concentric ball of radius $h/2$. Also $\Delta U\ge c>0$, being $N/(2R^2)$ in dimension two and using $U\ge N(2R)^{2-d}$ in higher dimensions. The divergence theorem gives $ch^d\le Ch^{d-1}$, bounding $h$. This proves Theorem~\ref{thm:scritical}.\hfill$\square$

\begin{proof}[Completion of Theorem~\ref{thm:all}]
For $s<d-2$ apply Theorem~\ref{thm:sub}. In Theorem~\ref{thm:scritical} take $\epsilon=sD$ for $s>0$ and $\epsilon=D$ for logarithms. Thus zero tolerance handles all remaining exponents. For finitely many small $N$ use \eqref{sc:stable} directly. At fixed $N$ there is a comparison point at uniformly positive distance from all sources, bounding each deleted potential at its site from above. Each summand is bounded below, giving separation. Use the diameter for covering. Divide lengths by $R$ to return to the unit sphere and use cap area comparison for the reverse orders.
\end{proof}

\section{Potential discrepancy and quadrature for higher exponents}\label{sec:highq}
Take $d\ge2$, $d-2\le s<d$ and now write $\alpha=d-s\in(0,2]$. Return to \eqref{eq:one}, with $\Phi_s(r)=r^{-s}/s$ for positive exponents and $\Phi_0(r)=-\log r$. Thus in Section~\ref{sec:scritical} use $\epsilon=sD$ for positive exponents and $\epsilon=D$ for logarithms. Allow arbitrary fixed $D$. Put
\[
 \mu_X=\sum_i\delta_{x_i},\qquad
 m=\int_{S_R^d}\Phi_s(|x-y|)\,\dd A(y),\qquad
 P^\circ(x)=P_{i(x)}(x),
\]
where $x_{i(x)}$ is any nearest site to $x$. Ties give the same value of $P^\circ$. For $h\ge1$ define
\[
 \mathcal E_\alpha(h)=
    \begin{cases}
       1,&1<\alpha\le2,\\
       \log(2+h),&\alpha=1,\\
       h^{1-\alpha},&0<\alpha<1 .
    \end{cases}
\]

For $0<h<1$ put $\mathcal E_\alpha(h)=\mathcal E_\alpha(1)$.

\begin{thm}\label{thm:highq}
If single-point comparison \eqref{eq:one} holds, then on $S_R^d$
\begin{align}
   |P^\circ(x)-m|&\le C
                              && (s>0),\label{hq:pot}\\
   |P^\circ(x)-P^\circ(y)|&\le C\log(2+d_g(x,y))
                              && (d=2,\ s=0).\label{hq:log}
\end{align}
Furthermore,
\begin{align}
  W_\infty(\mu_X,\dd A)&\le C\mathcal E_\alpha(R),\label{hq:winf}\\
  \big|\#(X\cap B_h(y))-|B_h(y)|\big|
          &\le C h^{d-1}\mathcal E_\alpha(h),\qquad 1\le h\le R.
                                                  \label{hq:disc}
\end{align}
Here $W_\infty$ is the infimum over transport plans between equal-mass measures of the essential supremum of geodesic displacement. Constants depend only on $d,s,D$. On the unit sphere divide the right side of \eqref{hq:winf} by $R$. Dividing both measures by $N$ leaves maximum displacement unchanged.
\end{thm}

\subsection{Potential after deleting one source}
Write $p_i=P_i(x_i)$. By Theorem~\ref{thm:scritical} we have fixed separation and covering bounds. For $d-2<s<d$, integrating \eqref{sc:mder} shows $|m(t_0)-sm|\le C$, where $m(t)$ is the regularized mean of \eqref{sc:W} without division by $s$. By \eqref{sc:osc} and $W(t_0,x_i)\le sp_i+t_0^{-s}$, each $|p_i-m|\le C$. The Hessian estimates there give $|P_i-p_i|\le C$ in a fixed small neighborhood of each site. Outside these neighborhoods the maximum principle from \eqref{sc:lap} bounds $P$ from above and \eqref{eq:one} from below. Deleting the nearest term changes it by a bounded amount. This proves \eqref{hq:pot} in this range.

For $s=d-2>0$ the local estimates after \eqref{sc:end} again give $|P_i-p_i|\le C$ in fixed small neighborhoods. Put $p_*=\max_i p_i$. Then $P\ge p_*-D$, and outside these neighborhoods $P\le p_*+C$ by the maximum principle. On each boundary use the lower bound to get $p_i\ge p_*-C$. Averaging $P$ and using integrability of the single-source singularity in each small ball yields $|m-p_*|\le C$, proving \eqref{hq:pot} again.

For $d=2$, $s=0$ the endpoint argument bounds $\nabla P_i$ uniformly near $x_i$ and $\nabla P$ outside these neighborhoods. Take $z$ at fixed small distance from $x_j$ away from all other sites. For $i\ne j$,
\[
 p_i\le P_i(z)+D=P_j(z)-\log|z-x_j|+\log|z-x_i|+D
                             \le p_j+C+\log(2+d_g(x_i,x_j)).
\]
Interchanging indices gives the two-sided bound at nodes. If $x_i$ is nearest to $x$, the short arc joining them stays in its closed Voronoi cell, an intersection of hemispheres. Its length is controlled by covering. Along this arc $|\nabla P_i|\le C$, using the local estimate near $x_i$ and the gradient estimate on $P$ elsewhere. Thus $|P^\circ(x)-p_i|\le C$, giving \eqref{hq:log}.

For later use this implies
\begin{equation}\label{hq:unit}
 \begin{split}
   \int_{B_1(y)}|P-m|\,\dd A&\le C \qquad(s>0),\\
   \int_{B_1(y)}|P-P^\circ(x)|\,\dd A
                        &\le C\log(2+d_g(x,y))\qquad(d=2,\ s=0),
 \end{split}
\end{equation}
by restoring the deleted term and using bounded local counts, covering and local integrability of a single-source singularity. In the logarithmic case averaging over the whole sphere also gives $|P^\circ(x)-m|\le C\log(2+R)$.

\subsection{Smoothed densities, cap discrepancy and maximum transport distance}
Assume $R$ large. Take a smooth radial averaging operator $B$ of fixed radius with nonnegative kernel of integral one, bounded below by a positive constant within twice the covering radius. Apply a fixed compactly supported smooth cutoff to squared geodesic distance and divide by the kernel integral. All derivatives of fixed order are uniformly bounded. Set
\[
             f=B\mu_X,\qquad F=B(P-m).
\]
Then $c\le f\le C$. For positive exponents $F$ and all derivatives are bounded. For logarithms its positive-order derivatives are bounded, by \eqref{hq:unit} after differentiating the kernel and subtracting the constant $P^\circ(x)$.

If $s>0$, \eqref{eq:fund} with $b=s$ and commutation of radial convolution with harmonic multipliers give
\begin{equation}\label{hq:inv}
               f-1=s\, c_{d,\alpha}^{-1}\mathcal A_{\alpha,R}F .
\end{equation}
For $\alpha=2$ the right side is a fixed linear combination of $-\Delta F$ and $R^{-2}F$ by \eqref{eq:fact}. For the two-dimensional logarithm $f-1=-\Delta F/(2\pi)$ directly. If $0<\alpha<2$, \eqref{eq:pv} gives a fixed linear combination of $R^{-\alpha}F$ and
\[
      L_\alpha F(x)=\operatorname{pv}\int_{S_R^d}
                         \frac{F(x)-F(y)}{|x-y|^{d+\alpha}}\,\dd A(y).
\]

First estimate the integral of $f-1$ on $C_h=B_h(y_0)$. Replacing the count by $\int_{C_h}f$ affects only a fixed-width boundary neighborhood, at cost $O(h^{d-1})$ by separation. For $\alpha=2$ use the divergence theorem and derivative bounds. For $0<\alpha<2$ the zeroth-order term contributes at most $CR^{-\alpha}h^d\le Ch^{d-\alpha}$. For $L_\alpha F$, symmetry cancels pairs inside the cap, leaving only $x\in C_h$, $y\notin C_h$. When $r\le d_g(x,y)<2r$, $0<r\le h$, then $x$ lies in a boundary neighborhood of width $2r$ and volume $O(h^{d-1}r)$. Since $|F(x)-F(y)|\le C\min(r,1)$, this range contributes at most
\[
                      C h^{d-1}r^{1-\alpha}\min(r,1).
\]
The dyadic sum for $r<1$ converges, justifying symmetric cancellation by first truncating the principal value and passing to the limit. The sum over $1\le r\le h$ is at most $Ch^{d-1}\mathcal E_\alpha(h)$ and larger distances cost at most $Ch^{d-\alpha}$. This proves \eqref{hq:disc}.

For \eqref{hq:winf} construct a smooth tangent field $V$ with
\begin{equation}\label{hq:field}
                 \operatorname{div} V=f-1,\qquad
                   \|V\|_\infty\le C\mathcal E_\alpha(R).
\end{equation}
Use $-\nabla F$ for $-\Delta F$. Since $F$ has mean zero, $R^{-\alpha}F(x)=(R^{-\alpha}/N)\int(F(x)-F(y))\,\dd A(y)$. Thus we need only handle differences integrated against a constant or power kernel $K(|x-y|)$, both for positive exponents where $F$ is bounded.

For smooth test $\psi$ the pairing is
\[
 \frac12\iint K(|x-y|)(F(x)-F(y))(\psi(x)-\psi(y))\,\dd A(x)\dd A(y).
\]
Let $\gamma_{x,v}$ be the unit-speed geodesic from $x$ in unit direction $v$ and put $y=\gamma_{x,v}(r)$ for $0<r<\pi R$. Express $\psi(x)-\psi(y)$ as a negative integral of the directional derivative. For each $t\in[0,r]$ the map $(x,v)\mapsto(\gamma_{x,v}(t),\dot\gamma_{x,v}(t))$ preserves the product of sphere area and area in unit tangent directions, since rotating every orthonormal two-frame $(x/R,v)$ by the same planar angle preserves rotation-invariant probability. Thus the pairing equals $-\int\nabla\psi\cdot V_K\,\dd A$ with
\begin{align*}
 V_K(x)&=\frac12\int_{|v|=1} v\int_0^{\pi R}
    K(2R\sin(r/(2R))) (R\sin(r/R))^{d-1}\\
   &\hspace{18mm}\cdot\int_0^r
        \big(F(\gamma_{x,v}(-t))-F(\gamma_{x,v}(r-t))\big)
                        \,\dd t\,\dd r\,\dd v .
\end{align*}
where the outer integral is over the unit sphere in $T_x S_R^d$. For the power kernel this is bounded in absolute value by
\[
             C\int_0^{\pi R}r^{-\alpha}\min(r,1)\,\dd r
                         \le C'\mathcal E_\alpha(R).
\]
For the constant kernel $R^{-\alpha}/N$ the bound is $CR^{1-\alpha}$. The field is smooth since for fixed $R$ we can differentiate along rotations, replacing $F$ by its rotation derivatives whose differences still vanish to first order at zero. The corresponding linear combination gives \eqref{hq:field}.

Let $\rho_t=1+t(f-1)$ and take velocity $-V/\rho_t$. By the positive lower bound and \eqref{hq:field} its flow on $0\le t\le1$ moves each point by at most $C\mathcal E_\alpha(R)$. The continuity equation $\partial_t\rho_t+\operatorname{div}(-V)=0$ shows the flow sends area to $f\,\dd A$, also by direct differentiation of the Jacobian along the flow. Finally return each source's smoothed density under $B$ to the source, adding at most a fixed displacement. This proves \eqref{hq:winf}.

\subsection{Equal-weight quadrature in standard Sobolev norms}
Rescale to the unit sphere with uniform probability $\sigma$ and let $Y_{lj}$ be orthonormal spherical harmonics relative to $\sigma$. Write
\[
 \|u\|_{H^\tau}^2
   =\sum_{l,j}(1+l(l+d-1))^\tau |\widehat u_{lj}|^2,\qquad
 e_\tau(X)=\sup_{\|u\|_{H^\tau}\le1}
          \left|\frac1N\sum_i u(x_i/R)-\int u\,\dd\sigma\right| .
\]
Throughout we take $\tau>d/2$ and use the continuous representative for point evaluations. At each degree $l$ the sum of $|\widehat u_{lj}|^2$ over $j$ is the squared $L^2(\sigma)$ norm of the corresponding orthogonal projection. Sequences attaining $O(N^{-\tau/d})$ error are called QMC designs of this smoothness.

\begin{thm}\label{thm:hqqmc}
Under the hypotheses of Theorem~\ref{thm:highq}, for positive exponents
\begin{equation}\label{hq:sob}
                 c_\tau R^{-\tau}\le e_\tau(X)
                           \le C_\tau R^{-\min(\tau,\alpha)} .
\end{equation}
For the two-dimensional logarithm, if $D=0$ or if we assume stationarity $\nabla P_i(x_i)=0$ at each site, \eqref{hq:sob} still holds with $\alpha=2$. With only fixed $D$ for logarithms the upper bound persists for $\tau<2$ and is $C_\tau R^{-2}\log(2+R)$ for $\tau\ge2$. Thus for $d/2<\tau\le d-s$, positive exponents or exact logarithmic single-point comparison give QMC designs.
\end{thm}

\begin{proof}
Write
\[
 A_l=\sum_j\left|\frac1N\sum_iY_{lj}(x_i/R)\right|^2,\qquad A_0=1 .
\]
Hilbert space duality gives $e_\tau^2=\sum_{l\ge1}(1+l(l+d-1))^{-\tau}A_l$. The harmonic addition formula and Poisson kernel expansion give for $0<r<1$
\[
 \sum_{l\ge0} r^l A_l
       =\frac1{N^2}\sum_{i,k}
         \frac{1-r^2}{((1-r)^2+r|x_i-x_k|^2/R^2)^{(d+1)/2}} ,
\]
also obtained from the Gegenbauer generating function by adjusting the parameter and multiplying by $1-r^2$. Take $r=\exp(-1/M)$, $M\ge R$. The kernel is bounded by $CM^d(1+M|x_i-x_k|/R)^{-d-1}$. By separation and summation over dyadic annuli,
\[
              \sum_{l\le M}A_l\le C M^d/N .
\]
Thus degrees $l>R$ contribute at most $C_\tau R^{-2\tau}$ to squared error. Conversely keep only diagonal terms of the Poisson kernel, taking $M=C_0R$ with $C_0$ sufficiently large. The diagonal contributes at least $cM^d/N$, so $\sum_{l\ge1}r^l A_l\ge1$. Using $r^l\le C_\tau M^{2\tau}(1+l(l+d-1))^{-\tau}$ gives the general lower bound.

View $P$ as $P(R\,\cdot)$ on the unit sphere, keeping its values. Write $\Pi_l$ for projection onto degree $l$ and use probability $L^2$ norms. For $l\ge1$,
\begin{equation}\label{hq:spec}
           \|\Pi_l P\|_2^2\asymp (R/l)^{2\alpha} A_l .
\end{equation}
For positive exponents this follows from the multiplier of $I_s/s$ in \eqref{eq:inv}, \eqref{eq:fund} and gamma ratio estimates. The average on the right arises from dividing by $N$ to pass from area to probability. For the two-dimensional logarithm, $-\Delta P=2\pi(\mu_X-\dd A)$ gives multiplier $2\pi R^2/(l(l+1))$. If $P\notin L^2$, interpret projections by the coefficients of an $L^1$ function.

Let $\mathcal P_r$ be the Poisson average on the unit sphere with multipliers $r^l$. For $r=\exp(-1/R)$ its kernel for area on the dilated sphere is bounded by $C(1+d_g)^{-d-1}$. For positive exponents \eqref{hq:unit} gives $\|\mathcal P_r(P-m)\|_\infty\le C$. Thus $\sum_{1\le l\le R}\|\Pi_lP\|_2^2\le C$, and by \eqref{hq:spec} the low-frequency squared error is at most
\[
               C R^{-2\alpha}\max_{1\le l\le R}l^{2\alpha-2\tau},
\]
proving the upper bound for positive exponents.

For logarithms first use only \eqref{hq:unit}. Fix $1\le M\le R$ and set $r=\exp(-1/M)$. Both $\mathcal P_r,\mathcal P_{r^2}$ have area kernels bounded by $Ch^{-d}(1+d_g/h)^{-d-1}$, $h=R/M$. Their difference kills constants, so at center $x$ replace $P$ by $P-P^\circ(x)$. Summing \eqref{hq:unit} over annuli gives
\[
       \|(\mathcal P_r-\mathcal P_{r^2})P\|_\infty\le C\log(2+R/M).
\]
On $M\le l\le2M$ the multiplier $r^l-r^{2l}$ has a fixed positive lower bound. Thus by \eqref{hq:spec} the band contributes at most $CR^{-4}M^{4-2\tau}\log^2(2+R/M)$ to squared error. For $\tau<2$ dyadic summation gives $O_\tau(R^{-2\tau})$. For $\tau\ge2$ take one low-frequency smoothing with $M=R$. Use $|P^\circ-m|\le C\log(2+R)$ and \eqref{hq:unit} to obtain $\|\mathcal P_{\exp(-1/R)}(P-m)\|_\infty\le C\log(2+R)$, giving squared error at most $CR^{-4}\log^2(2+R)$.

\smallskip\noindent\textbf{Removing the endpoint logarithm by stationarity.}
Suppose $d=2$, $s=0$ and $\nabla P_i(x_i)=0$. On a fixed small ball $B_c(x_i)$,
\begin{equation}\label{hq:taylor}
                  |\nabla P_i(x)|\le C\,d_g(x,x_i).
\end{equation}
Indeed $\Delta P_i=(N-1)/(2R^2)$ there and $P_i-p_i$ is uniformly bounded. With $r=d_g(x,x_i)$ subtract the radial function $-(N-1)\log\cos(r/(2R))$, whose Laplacian is exactly this constant, to get a harmonic function. The radial term has uniformly bounded second derivatives in a fixed small ball. In stereographic coordinates centered at $x_i$ with lengths unscaled, two-dimensional harmonic functions remain harmonic in the plane. Interior derivative estimates after a fixed shrinkage give $|\nabla^2 P_i|\le C$. Stationarity gives \eqref{hq:taylor} and follows from single-point minimality when $D=0$.

With spherical metric $g$ use the symmetric stress tensor
\[
 T(v)=\dd v\otimes\dd v-\tfrac12|\nabla v|^2g,\qquad
                      \operatorname{div}T(v)=(\Delta v)\dd v .
\]
Take disjoint small balls as above with fixed smooth radial cutoffs $\chi_i$ supported there and equal to one in radius $c/2$. Let $v_i(x)=-\log|x-x_i|$ and set
\[
                  T_0=T(P)-\sum_i\chi_i T(v_i)
                     \qquad (x\notin X).
\]
By \eqref{hq:taylor} the cross terms near each center are $O(1)$ since $|\nabla v_i|\le C/d_g(x,x_i)$. The gradient bounds of Section~\ref{sec:scritical} bound $T_0$ elsewhere. Off the sites $\Delta P=2\pi$ and $\Delta v_i=1/(2R^2)$. With $u=d_g(x,x_i)$,
\[
 \operatorname{div}(\chi_i T(v_i))
   =\left(\frac{\chi_i v_i'}{2R^2}
                +\tfrac12\chi_i'(v_i')^2\right)\dd u=\dd g_i ,
\]
where $g_i$ integrates the parenthesis from $c$ to $u$ and is zero outside the ball. Then $|g_i|\le C(1+|\log u|)$. Hence
\begin{equation}\label{hq:stress}
                  \operatorname{div} T_0=\dd\big(2\pi P-\sum_i g_i\big).
\end{equation}
First compute for the difference tensor on the punctured sphere. Since $T_0$ is bounded and the primitive on the right is at worst logarithmically singular, removing disks of vanishing radii and integrating by parts gives vanishing boundary terms. Thus \eqref{hq:stress} holds globally as distributions, without treating $T(P)$ separately as integrable.

Let $w=2\pi P-\sum_i g_i$ and subtract its mean to get $w_0$. Solve $\Delta v=w_0$ with mean zero. The integrated Bochner identity gives $\|\nabla^2 v\|_{L^2(\dd A)}\le\|w_0\|_{L^2(\dd A)}$. Testing \eqref{hq:stress} with $\nabla v$ gives $\|w_0\|_{L^2(\dd A)}\le\|T_0\|_{L^2(\dd A)}\le C\sqrt N$. One may first solve using truncated harmonic expansions of $w_0$ and pass to the limit. Since the $g_i$ have disjoint supports and uniformly bounded square integrals,
\[
                      \int_{S_R^2}|P-m|^2\,\dd A\le C N .
\]
This is a uniform square integral bound in probability measure. Substitution in the low-frequency sum following \eqref{hq:spec} gives $e_\tau\le C_\tau R^{-2}$ for $\tau\ge2$.
\end{proof}

\section{Derivatives, transport and smooth tests for low exponents}\label{sec:lowq}
Return to the notation of Theorem~\ref{thm:sub}. For $-2<s<d-2$ put $b=s+2$, $\alpha=d-b$ and $U(x)=\sum_j r(x,x_j)^{-b}$. Write
\[
 h=d-s=\alpha+2>2,\qquad
 \mu=\sum_{i=1}^N\delta_{x_i},\qquad
 \nu=\mu-\dd A,\qquad F=P-m .
\]
Here $h$ is a constant unrelated to the auxiliary function in Section~\ref{sec:means}. A test at scale $1\le t\le R$ is a function $\psi$ supported in a geodesic ball of radius $C_0 t$ with $|\nabla^j\psi|\le C_j t^{-j}$. For sufficiently large radius this may cover the entire sphere. We use only finitely many smoothness bounds, on which constants may depend. Impose analogous conditions on vector-valued tests. Compute all derivatives and distances on $S_R^d$.

\begin{thm}\label{thm:lowq}
Assume \eqref{eq:one} with fixed $D\ge0$.
\begin{enumerate}
\item For any fixed $a>0$ at $x$ delete all sources in $B_a(x)$, with deleted index set $J$. For every integer $j\ge1$,
\begin{equation}\label{lq:der}
  |\nabla^j P_{-J}(x)|+
  \sum_{i=0}^j|\nabla^i(U_{-J}-m_b)(x)|\le C_{a,j},
\end{equation}
holding $J$ fixed after its determination at $x$ when differentiating.
\item The $W_\infty$ distance between $\mu/N$ and $\dd A/N$ is bounded by a constant. There is a coupling with uniformly bounded displacement almost everywhere.
\item For every test at scale $t$,
\begin{equation}\label{lq:pre}
        |\nu(\psi)|\le C
        \begin{cases}
        t^s,&s>0,\\
        1+\log t,&s=0,\\
        1,&s<0 .
        \end{cases}
\end{equation}
For $D=0$, throughout $-2<s<d-2$,
\begin{equation}\label{lq:sharp}
                            |\nu(\psi)|\le C t^s .
\end{equation}
\end{enumerate}
For fixed $D\ge0$, \eqref{lq:sharp} also holds under \eqref{eq:one} if $r(x_i,x_j)\ge\delta>0$ for $i\ne j$ on $S_R^d$ and $\nabla P_i(x_i)=0$ for every $i$. The separation bound $\delta$ is independent of $N$. The constants here and in Section~\ref{sec:lowend} may then depend on $\delta$.
\end{thm}

In particular after rescaling both measures to the unit sphere the transport distance is $O(N^{-1/d})$. For $D=0$ the equal-weight error for each fixed smooth integrand on the unit sphere is $O(N^{-1+s/d})$. We prove Sobolev norm bounds up to the endpoint below.

\subsection{Smooth estimates after deleting nearby sites}
Set
\[
     B(t)=\begin{cases}
        1,&s>0,\\
        1+\log t,&s=0,\\
        t^{-s},&s<0
            \end{cases}\qquad(t\ge1).
\]
By Theorem~\ref{thm:sub} the $M$ of \eqref{eq:count} is uniformly bounded. Choose $x_i$ nearest to $y$. For each fixed $C_1$,
\begin{equation}\label{lq:growth}
 \begin{aligned}
 \int_{B_{C_1}(y)} |P-p_i|\,\dd A&\le C,\\
 |p_i-p_j|&\le C B(1+d_g(x_i,x_j)),\qquad
 |p_i-m|\le C B(R).
 \end{aligned}
\end{equation}
Here and below first take $R$ sufficiently large. For the first estimate use covering and a slightly larger ball at $x_i$, controlling the negative part and mean of $P_i-p_i$ by \eqref{eq:one} and \eqref{eq:pavg}. The self term is locally absolutely integrable. For the second line use respectively the positive-exponent estimate after \eqref{eq:pavg}, \eqref{eq:plog}, and for negative exponents the relocation estimate and \eqref{eq:p-neg}. The last inequality follows also by summing the first over a unit-ball covering with bounded overlap and using the intersite comparison, since $P$ has mean $m$.

On $B_{a/2}(x)$ the absolute integrals of $P_{-J}-p_i$ and $U_{-J}-m_b$ are uniformly bounded by \eqref{lq:growth}, \eqref{eq:unit} and local integrability of boundedly many sources. For integers $k>h$, individual $k$th covariant derivatives of the summands of $P,U$ are bounded by $C_k r^{-s-k},C_k r^{-b-k}$ respectively. Differentiate near and away from the diagonal on the unit sphere and rescale. The logarithmic scaling constant disappears on differentiation. By local count bounds and dyadic summation in chord length, the $k$th derivatives after deletion are uniformly bounded. Expand in fixed-radius normal coordinates and use equivalence of norms on polynomials as in the proof of \eqref{eq:vlow} to bound lower derivatives. More explicitly the coefficients along radial geodesics at the center are symmetrized covariant derivatives, hence ordinary Taylor coefficients in normal coordinates. These control all ordinary derivatives and the metric derivatives are bounded in converting back. Taking $k$ arbitrarily large gives \eqref{lq:der}. This argument also gives $|P_{-J}(x)-p_i|\le C_a$. For $D=0$ take $a$ below the separation bound to estimate all positive-order derivatives of the single-deletion potentials at their sites.

\subsection{Inverting the original potential and preliminary tests}
By \eqref{eq:fund} and \eqref{eq:lap},
\begin{equation}\label{lq:inv}
 \mathcal A_{h,R} F=\alpha c_{d,\alpha}\nu,\qquad
 \mathcal A_{h,R}:=\mathcal A_{\alpha,R}(-\Delta+\kappa/R^2).
\end{equation}
Since $\kappa=((d-1)^2-(\alpha+1)^2)/4$, this adds one second-order factor to \eqref{eq:fact}. The definition works even for $h\ge d$. In particular the constant-mode multiplier vanishes at $s=0$. For a scale-$t$ test $\psi$ centered at $z$,
\begin{equation}\label{lq:tail}
 |\nabla^j\mathcal A_{h,R}\psi(x)|
     \le C_j t^d(t+d_g(x,z))^{-d-h-j}\qquad(j\ge0),
\end{equation}
requiring only the corresponding finitely many derivative bounds. For the near region use \eqref{eq:scaled-test} with the second-order factor in \eqref{lq:inv}. For derivatives use the fields $V_{uv}=(x_u e_v-x_v e_u)/R$ of rotation in coordinate planes with angular speed $1/R$. Differentiation along these fields commutes with scalar radial operators, $\sum_{u<v} V_{uv}\otimes V_{uv}=\mathrm{Id}$ on tangent planes and their $j$th covariant derivatives are $O_j(R^{-j})$. Thus iterated rotation derivative bounds give covariant bounds. When $t$ is comparable to $R$ use finitely many small balls after rescaling to the unit sphere. In the far region the result is zero when $\beta=0$ in \eqref{eq:fact}. Otherwise integrate all second-order factors by parts onto the kernel in \eqref{eq:pv}. Each pair of derivatives or coefficient $O(R^{-2})$ gives two inverse powers of distance and the extra $x$ derivatives also act directly on the kernel. Multiply by the source volume bound $Ct^d$ to get \eqref{lq:tail}.

Test \eqref{lq:inv} with $\psi$. In the pairing with the original potential first replace $F$ by $P-p_i$ for $x_i$ nearest to $z$. By \eqref{lq:growth} its absolute integral on $B_u(z)$ for $u\ge1$ is at most $Cu^d B(u)$. Sum \eqref{lq:tail} over $t,2t,4t,\ldots$ to get $Ct^{d-h}B(t)$ since $h>\max(0,-s)$. Changing the constant costs at most $CB(R)t^d R^{-h}$, covered by the same bound. This proves \eqref{lq:pre}.

\subsection{Uniformly bounded transport}
By \eqref{lq:pre}, for some $a_0>1$ all scale-$t$ tests satisfy $|\nu(\psi)|\le Ct^{d-a_0}$ since $d-s>2$ and $d\ge2$. For $1\le t\le cR$ use a nonnegative radial smooth probability kernel $\eta_t(x,y)$ by applying a fixed nonnegative smooth profile, one near zero and supported in $[0,1)$, to $d_g(x,y)/t$ and normalizing by spherical volume. Take $c>0$ fixed small. On $cR\le t\le R$ interpolate linearly from $\eta_{cR}$ to the constant $1/N$. In each parameter interval
\[
  |\nabla_y^j\eta_t|+t|\nabla_y^j\partial_t\eta_t|
                      \le C_j t^{-d-j}.
\]
Define the tangent vector kernel $K_t(x,y)$ at $x$ along the radial unit direction from $y$ to $x$, with signed magnitude
\[
        \frac1{p(r)}\int_0^r p(u)\partial_t\eta_t(u)\,\dd u,
           \qquad p(u)=(R\sin(u/R))^{d-1},\quad r=d_g(x,y).
\]
Then $\operatorname{div}_x K_t=\partial_t\eta_t$. The integral over the full radial interval vanishes, so for $t\le cR$ this is supported within radius $t$. On the macroscopic interval one may integrate back from the antipode. In normal coordinates at scale $t$ the radial magnitude is smooth odd at the center, equal to distance times a smooth even function, and similarly near the antipode. Thus in ambient components $|\nabla_y^j K_t|\le C_j t^{-d-j}$ by scaling the integral to unit size. The integral in $y$ is zero since the stabilizer of $x$ acts transitively on unit tangent directions.

Write $f_t(x)=\int\eta_t(x,y)\dd\mu(y)$ and $W_t(x)=\int K_t(x,y)\dd\mu(y)$. By the test estimate,
\[
      |f_t-1|+|W_t|\le C t^{-a_0},\qquad
                         \partial_t f_t=\operatorname{div} W_t .
\]
Starting at a fixed large $t_0$ we have $f_t\ge1/2$. The flow with time-dependent velocity $-W_t/f_t$ sends $f_{t_0}\dd A$ to $f_R\dd A=\dd A$, by differentiation of the Jacobian along the flow separately on the two intervals. Each trajectory has length at most $C\int_{t_0}^R t^{-a_0}\dd t\le C'$. Couple $\mu$ to $f_{t_0}\dd A$ using $\eta_{t_0}$ itself at distance at most $t_0$. Composition gives the asserted $W_\infty$ bound. In particular for smooth $g$,
\begin{equation}\label{lq:transport}
         |\nu(g)|\le C\int_{S_R^d}\sup_{B_C(x)}|\nabla g|\,\dd A(x),
\end{equation}
by starting at the continuous endpoint and integrating the gradient along a shortest arc to the coupled site.

\subsection{Double cancellation in the stationarity equations}
Now assume uniform separation and stationarity at every site. For smooth tangent fields $H$ set
\[
 \begin{gathered}
   \mathcal{D}H=|\nabla H|+R^{-1}|H|,\qquad
   K(x,y)=\nabla_x\Phi_s(r(x,y)),\\
   J_H(x,y)=H(x)\cdot K(x,y)+H(y)\cdot K(y,x).
 \end{gathered}
\]
Set diagonal kernel values to zero. In the ambient inner product
\[
             J_H(x,y)=-\frac{(x-y)\cdot(H(x)-H(y))}{r(x,y)^{s+2}}
                              \quad(x\ne y).
\]
Thus short-distance losses after integration involve only $\mathcal D H$. Stationarity gives
\begin{equation}\label{lq:force}
     \int H\cdot\nabla P\,\dd A
             =-\tfrac12\iint J_H(x,y)\,\dd\nu(x)\dd\nu(y) .
\end{equation}
Indeed on the right the two counting measures give zero by stationarity and the two area measures also give zero. The cross terms yield the left side since the continuous potential is constant. The kernel derivative is locally area integrable since $s+1<d$.

Use a smooth dyadic partition in distance, with one term supported at $r\le2$ and the rest $\chi_t(r)$ supported at $r\asymp t$ for $t=1,2,4,\ldots$ up to $t\le CR$, with derivatives $O_j(t^{-j})$. The contribution near $r\le2$ has absolute value at most
\begin{equation}\label{lq:near}
                C\int\sup_{B_C(x)} \mathcal{D}H\,\dd A(x).
\end{equation}
For mixed terms and two area factors integrate along short arcs and use integrability of $r^{-s}$. For two sites use separation. Finally bound local suprema at sites by integrals of slightly enlarged suprema over unit balls, whose overlap is uniformly bounded.

First for a test field at scale $T$ we prove
\begin{equation}\label{lq:localforce}
                    \left|\int H\cdot\nabla P\,\dd A\right|\le C T^{d-1}.
\end{equation}
Choose $a_1>\max(0,s)$ sufficiently close to $\max(0,s)$ that
\[
         2a_1-s<d,\qquad a_1<s+2,\qquad a_1\ne s+1 ,
\]
using both strict inequalities $-2<s<d-2$. By \eqref{lq:pre} tests at scale $t$ give error $O(t^{a_1})$, also at $t\asymp R$ since constant scale factors are harmless. For $t\le T$ on $r\asymp t$,
\begin{equation}\label{lq:jk}
   |\nabla_x^i\nabla_y^j(\chi_t J_H)|\le
                    C_{i,j}T^{-1} t^{-s-i-j}.
\end{equation}
For the undifferentiated $H(x)-H(y)$ use $O(t/T)$. When differentiated use $T^{-k}\le T^{-1}t^{1-k}$ for $k\ge1$. Derivatives of order $k$ of the chord length and vector $x-y$ are bounded by $C_k t^{1-k}$ in this range by rescaling or differentiation in smooth coordinates near the diagonal.

Localize the first variable at radius $t$ by a partition with scaled derivative bounds, for example using radial cutoffs on a maximal $t/10$-separated net divided by their sum. The overlap is bounded and $O((T/t)^d)$ balls contribute. In each localized term both variables are supported in a common ball of radius $Ct$. Apply the test bound in the second variable and then the first. Mixed derivatives in \eqref{lq:jk} allow the first application after differentiating in the first variable. Each scale therefore costs at most
\[
             C(T/t)^d T^{-1} t^{2a_1-s}
                  =C T^{d-1} t^{2a_1-s-d} ,
\]
summable to $O(T^{d-1})$.

For $t>T$ let
\[
         A_t(x)=\int\chi_t(r)K(x,y)\,\dd\nu(y),
               \qquad A_{>T}=\sum_{t>T} A_t .
\]
One test and scaled kernel derivative bounds give
\begin{equation}\label{lq:ak}
      |\nabla^j A_t|\le C_j t^{a_1-s-1-j}.
\end{equation}
Set $\gamma=a_1-s-1<1$. For $j\ge1$ summation gives $|\nabla^j A_{>T}|\le C_j T^{\gamma-j}$. If $\gamma<0$ the zeroth order also sums directly. If $\gamma>0$, at every site the sum of fields over all scales including the near part vanishes by stationarity and vanishing of the area integral of every radially truncated force. The near field at nodes is bounded by separation and the diagonal convention. Summation for $t\le T$ now gives $|A_{>T}|\le CT^\gamma$ at nodes. Use covering and the first derivative bound to extend to all points. By symmetry the far sum is $2\nu(H\cdot A_{>T})$ of absolute value at most $CT^{a_1+\gamma}\le CT^{d-1}$. Together with \eqref{lq:near} this proves \eqref{lq:localforce}.

\subsection{From gradient tests back to point counts}
For a mean-zero test $\psi$ of scale $t$,
\begin{equation}\label{lq:osc}
                   \left|\int F\psi\,\dd A\right|\le C t^d .
\end{equation}
Indeed write $\psi=\operatorname{div}H$ with $H/t$ a test field of the same scale and slightly larger support and apply \eqref{lq:localforce}. To construct $H$ for $t\le cR$ with $c$ small, rescale normal coordinates to unit size and multiply $\psi$ by volume density to obtain a Euclidean divergence equation with zero-integral right side. In a fixed cube write the latter as $f(x_1,x')$ supported away from the boundary. Take compactly supported smooth $\eta(x_1)$ of integral one inside the coordinate interval and let $g(x')=\int f(u,x')\dd u$. Use first component
\[
      \int_{-\infty}^{x_1}\big(f(u,x')-\eta(u)g(x')\big)\,\dd u .
\]
It is compactly supported. Solve the remainder $\eta(x_1)g(x')$ recursively in lower dimension with uniform bounds on the needed derivatives. Divide by volume density and undo the scaling. For $t\asymp R$ use a partition on the unit sphere into finitely many fixed small coordinate balls. Make each piece have zero integral by a spanning tree on the overlap graph, transferring integrals from leaves toward the root with smooth unit-integral functions in the overlaps. Apply the preceding construction to each piece.

Test \eqref{lq:inv} with arbitrary scale-$t$ test $\psi$ and put $f=\mathcal A_{h,R}\psi$. Split $f$ into terms $f_j$ at scales $t_j=2^jt$ from the central ball to dyadic annuli with the last term covering the remainder, $t_J\asymp R$. By \eqref{lq:tail}, with $b_j=\int f_j\,\dd A$,
\[
 |\nabla^i f_j|\le C_i t^d t_j^{-d-h-i},\qquad
 |b_j|\le C t^d t_j^{-h},\qquad
 \left|\sum_{i=0}^j b_i\right|\le C t^d t_j^{-h}.
\]
For the last bound use $\mathcal A_{h,R}1=O(R^{-h})$ to bound the total and subtract the tail. Choose smooth unit-integral functions $\eta_j$ supported in concentric balls of radius $Ct_j$ with $|\nabla^i\eta_j|\le C_i t_j^{-d-i}$, taking $\eta_J=1/N$. Then
\[
 f=\sum_{j=0}^J(f_j-b_j\eta_j)
     +\sum_{j=0}^{J-1}\left(\sum_{i=0}^j b_i\right)(\eta_j-\eta_{j+1})
     +\frac1N\sum_{j=0}^J b_j .
\]
The last term pairs to zero with $F$. Each term in the first two sums obeys \eqref{lq:osc} with amplitude factor $O(t^d t_j^{-d-h})$. Hence $|\int Ff|\le C\sum_j t^d t_j^{-h}\le Ct^s$. By \eqref{lq:inv} this gives \eqref{lq:sharp}, proving Theorem~\ref{thm:lowq}.\hfill$\square$

\section{Site potentials and the Sobolev quadrature endpoint}\label{sec:lowend}
Let $-2<s<d-2$ and assume \eqref{eq:one} for a fixed $D\ge0$. Suppose either $D=0$ or the sites are separated by at least a fixed $\delta>0$ on $S_R^d$ and satisfy $\nabla P_i(x_i)=0$ for every $i$. Applying \eqref{lq:sharp} scale by scale risks a logarithmic loss at the endpoint. We use stationarity again to obtain the following.

\begin{thm}\label{thm:lowend}
There exist $c,C>0$ with
\begin{equation}\label{lq:exp}
     \frac1N\sum_i \exp(c|p_i-m|)\le C,\qquad
     |p_i-p_j|\le C\log(2+r(x_i,x_j)).
\end{equation}
For $s\le0$ also $\frac1N\int\exp(c|P-m|)\,\dd A\le C$ with possibly smaller $c$. For every $s<d/2$ in the range of this section,
\begin{equation}\label{lq:pot2}
                  \int |P-m|^2\,\dd A\le C N .
\end{equation}
With uniform probability $\sigma$ on the unit sphere and an orthonormal harmonic basis $Y_{l,j}$ of $L^2(\sigma)$ define
\[
 \begin{aligned}
 \|g\|_{H^\tau}^2
    &=\sum_{l,j}(1+l(l+d-1))^\tau|\langle g,Y_{l,j}\rangle|^2,\\
 e_\tau(X)
    &=\sup_{\|g\|_{H^\tau}\le1}\left|
         N^{-1}\sum_i g(x_i/R)-\int g\,\dd\sigma\right|.
 \end{aligned}
\]
Then for every $\tau>d/2$,
\begin{equation}\label{lq:qmc}
                 e_\tau(X)\le C_\tau R^{-\min(\tau,d-s)}.
\end{equation}
Thus if $d-s>d/2$, the error is $O_\tau(N^{-\tau/d})$ throughout $d/2<\tau\le d-s$.
\end{thm}

\subsection{Testing against arbitrary smooth fields}
We prove
\begin{equation}\label{lq:stress}
       \left|\int H\cdot\nabla P\,\dd A\right|
          \le C\mathcal{R}(H),\qquad
          \mathcal{R}(H)=\int\sup_{B_{C_*}(x)}
                    (|\nabla H|+R^{-1}|H|)\,\dd A(x)
\end{equation}
for a large fixed $C_*$. Enlarging a fixed radius costs only a constant since the supremum is bounded by integrating unit-neighborhood suprema on a slightly larger fixed ball. Apply \eqref{lq:force}. The near part satisfies \eqref{lq:near}. For dyadic $t\ge1$ now use \eqref{lq:sharp} in the proof of \eqref{lq:ak}, replacing $a_1$ by $s$ to obtain
\begin{equation}\label{lq:Afinal}
                  |A_t|+t|\nabla A_t|\le C/t .
\end{equation}

Average each ambient component of $H$ against a nonnegative smooth radial probability kernel at scale $ct$ for fixed small $c$ and project orthogonally onto tangent planes to obtain $H_t$. For a ball $B$ of radius $C_1t$ put $D_B=\dashint_{B'}\mathcal D H\,\dd A$, with $B'$ a fixed concentric enlargement, using the whole sphere if necessary. Then
\begin{equation}\label{lq:Hs}
 \begin{gathered}
  \sup_B R^{-1}|H_t|\le C D_B,\qquad
  \sup_B|\nabla^jH_t|\le C_j t^{1-j}D_B\quad(j\ge1),\\
  \int_B|H-H_t|\,\dd A\le C t^{d+1}D_B.
 \end{gathered}
\end{equation}
Indeed the averaging kernel has derivative bounds $C_j t^{-d-j}$. Differentiating its normalization shows that positive-order derivatives integrate to zero in the second variable. Thus one may subtract the ambient mean of $H$ on $B'$ after differentiation. The scaled $L^1$ Poincar\'e inequality bounds the remaining absolute integral by $Ct^{d+1}D_B$ since ambient derivatives are controlled by $\mathcal D H$. Use normal coordinates on small balls and the whole sphere at scales comparable to $R$. Tangent projection has $j$th derivatives $O_j(R^{-j})$ and preserves $H(x)$ at $x$, giving \eqref{lq:Hs}.

First use $H_t$ in this dyadic term. As in \eqref{lq:jk}, the localized mixed derivative bound becomes $C_{i,j}D_B t^{-s-i-j}$. Applying \eqref{lq:sharp} twice gives cost at most $Ct^s D_B$ per piece. Enlarged balls still have bounded overlap, giving a total at most $Ct^{s-d}\int\mathcal D H\,\dd A$. By symmetry the remainder is $2\nu((H-H_t)\cdot A_t)$. By \eqref{lq:transport} and \eqref{lq:Afinal} its absolute value is bounded by
\[
 \frac Ct\int\sup_{B_C(x)}|\nabla(H-H_t)|\,\dd A(x)
 +\frac C{t^2}\int\sup_{B_C(x)}|H-H_t|\,\dd A(x)
 \le \frac {C'}t \mathcal{R}(H).
\]
For the last step use \eqref{lq:Hs} and bounded overlap for $H_t$ in the first integral. In the second, a fixed-ball supremum is at most the center value plus a constant times the gradient supremum, controlled by \eqref{lq:Hs} and the first integral. Both estimates sum over dyadic $t$ since $s<d$. This proves \eqref{lq:stress}.

\subsection{Local mean-square oscillation}
Take a fixed nonnegative radial smooth probability averaging operator $S$ supported in geodesic radius one with uniformly bounded kernel derivatives, for example $\eta_1$ from the transport argument. Write $F_0=SF$. By \eqref{lq:growth},
\begin{equation}\label{lq:F0}
 |\nabla F_0|\le C,\qquad
   \sup_{B_{C_1}(x_i)}|F_0-(p_i-m)|\le C_{C_1}
\end{equation}
for any fixed $C_1$. In computing the gradient first subtract a local constant. We show for each geodesic ball $B$, including the whole sphere,
\begin{equation}\label{lq:bmo}
      \int_B |F_0-(F_0)_B|^2\,\dd A\le C |B|,\qquad
                          (F_0)_B=\dashint_B F_0\,\dd A .
\end{equation}
Scales below one follow from \eqref{lq:F0}.
For $B$ of radius $T\ge1$ take $g\in L^2(B)$ of integral zero, extended by zero to the sphere. We must estimate $\int F_0g=\int F Sg$. Let $f=Sg$. Then $\int f=0$, the support is within radius $T+1$ and $\|\nabla^j f\|_2\le C_j\|g\|_2$ at every fixed order.

We claim $\operatorname{div}H=f$ is solvable with support within concentric radius $CT$ and
\begin{equation}\label{lq:div}
       T^{-1}\|H\|_2+\sum_{j=1}^{d+2}\|\nabla^j H\|_2
                                                \le C\|g\|_2 .
\end{equation}
For $T\le cR$ use normal coordinates. Multiply $f$ by the volume density and extend by zero to Euclidean space to get $\widetilde f$ with the same derivative norm bounds. Put $U=\nabla\Delta_{\R^d}^{-1}\widetilde f$. Its $L^2$ norm within radius $CT$ is bounded by $CT\|g\|_2$ since the kernel $O(|x|^{1-d})$ truncated at this scale has $L^1$ norm $O(T)$. Fourier multipliers bound the first and required higher derivatives in $L^2$. Cut $U$ off smoothly in the annulus from $3T$ to $4T$. Its divergence acquires an extra mean-zero term $f_1$. Since the annulus stays at least $T$ from the support of $\widetilde f$, the bound $\|\widetilde f\|_1\le CT^{d/2}\|g\|_2$ gives $|\partial^j f_1|\le C_j T^{-d/2-j}\|g\|_2$. Remove this term by the cube primitive in the proof of \eqref{lq:osc}, with correcting field derivatives at most $C_j T^{1-d/2-j}\|g\|_2$. Finally divide by the volume density. The positive-order metric derivatives are $O_j(R^{-j})$, giving \eqref{lq:div}.

For $T$ comparable to $R$ take $H=\nabla\Delta^{-1} f$, removing the zero frequency. On the sphere $\|H\|_2\le CR\|g\|_2$ by the first positive eigenvalue $d/R^2$. Use the rotation derivatives $D_i$ in the proof of \eqref{lq:tail}. Since $\sum_iD_i^*D_i=-\Delta$ and each $D_i$ commutes with $\Delta$, the sum of squared norms over rotation derivatives of length $j$ on a scalar $u$ equals $\|(-\Delta)^{j/2}u\|_2^2$. Covariant derivatives of order $j$ are bounded by these iterates and lower orders, with a factor $O_j(R^{i-j})$ at order $i$ by successive differentiation of the tight frame identity. Apply to $u=\Delta^{-1} f$ with the bounds on $f$ to obtain \eqref{lq:div}.

Fixed-ball Sobolev estimates and bounded overlap give for tensors $Z$
\[
  \left\|\sup_{B_{C_*}(x)} |Z|\right\|_{L^2(\dd A(x))}
             \le C\sum_{j=0}^{d+1}\|\nabla^j Z\|_2 ,
\]
by the Euclidean Sobolev inequality in fixed normal coordinate balls and integration over centers. Apply this to $Z=\nabla H,H/R$ and use support volume and \eqref{lq:div} to get $\mathcal R(H)\le CT^{d/2}\|g\|_2$. Substituting into \eqref{lq:stress} and integrating by parts gives
\[
             \left|\int F_0 g\right|\le C |B|^{1/2}\|g\|_2 .
\]
Duality on mean-zero $g$ proves \eqref{lq:bmo}.

\subsection{Exponential tails and the unsmoothed potential}
Since $\int F_0=0$, \eqref{lq:bmo} implies $\int |F_0|^2\le CN$. We also have
\begin{equation}\label{lq:jnew}
                  \int e^{c|F_0|}\,\dd A\le C N .
\end{equation}
Here is a direct dyadic argument. Partition the sphere by radial projection of hypercube faces, bisecting each parameter cube recursively. Each cell $Q$ is contained in a geodesic ball of comparable volume and the child to parent volume ratios are bounded below by uniform bi-Lipschitz parametrization. Thus $\dashint_Q |F_0-(F_0)_Q|\le C_2$. Initial means are uniformly bounded by the global square integral bound. In $Q$ take maximal proper subcells where the average of $|F_0-(F_0)_Q|$ exceeds $2C_2$. They have total volume at most $|Q|/2$. The mean on each selected cell differs from $(F_0)_Q$ by at most $C_3$ since its parent did not exceed the threshold. Outside these cells the pointwise difference is at most $2C_2$ by continuity and shrinking diameters. Iterate within selected cells. After $j$ steps the remaining exceptional volume is at most $2^{-j}|Q|$ and elsewhere the deviation is at most $2C_2+jC_3$. This proves \eqref{lq:jnew}.

Integrate \eqref{lq:F0} in fixed small balls about the sites and use bounded overlap to get the first part of \eqref{lq:exp}. Unit-ball averages differ by a bounded amount from center values. Doubling the radius changes the average by a bounded amount by \eqref{lq:bmo}. Expand simultaneously from two sites to radii comparable to one plus their separation, then compare with a common larger ball to get the second part of \eqref{lq:exp}.

On any unit ball, after deleting sources within a fixed larger neighborhood the remaining potential stays within a bounded amount of nearby node values, by the observation following \eqref{lq:der}. Deleting the same slightly larger fixed ball of sources throughout removes only boundedly many additional terms at positive distance. Thus $F-F_0$ has uniformly bounded absolute integral on unit balls and, when $2s<d$, uniformly bounded square integral by local integrability of $r^{-2s}$ or the squared logarithm and bounded local counts. This proves \eqref{lq:pot2}. For $s<0$ near-source terms themselves are bounded. For $s=0$ the exponential of a sufficiently small positive multiple of the absolute value of a bounded sum of logarithmic terms has uniformly bounded integral on each unit ball by H\"older's inequality. Apply Cauchy--Schwarz with \eqref{lq:jnew} for the unsmoothed exponential tail.

\subsection{Quadrature estimate}
Write $S_l=\sum_j|\sum_iY_{l,j}(x_i/R)|^2$. By harmonic expansion and continuity of evaluations for $\tau>d/2$,
\[
             e_\tau(X)^2=\frac1{N^2}\sum_{l\ge1}
                          (1+l(l+d-1))^{-\tau} S_l .
\]
Since $\int |F_0|^2\le CN$ and $F-F_0$ has bounded absolute integrals on unit balls, every harmonic polynomial $g$ of degree at most $R$ satisfies on the enlarged sphere
\[
  \left|\int Fg\right|
   \le C\sqrt N\|g\|_2+C\int\sup_{B_2(x)}|g|\,\dd A(x)
   \le C'\sqrt N\|g\|_2.
\]
For the first estimate sum over a unit-ball cover with bounded overlap. For the second use the fixed-ball supremum estimate above. The degree bound gives $L^2$ norm $O_j(\|g\|_2)$ for each fixed order of rotation derivatives. Thus the low-frequency projection of $F$ has $L^2$ norm at most $C\sqrt N$. At degree $l\ge1$ the multiplier of $\mathcal A_{h,R}$ in \eqref{lq:inv} is uniformly comparable to $R^{-h}l^h$ by \eqref{eq:inv}, \eqref{eq:fact} and gamma ratio asymptotics. The first denominator gamma argument is at least $1+s/2>0$. Divide $Y_{l,j}$ by $\sqrt N$ for orthonormality with respect to area. Parseval and \eqref{lq:inv} give
\begin{equation}\label{lq:qlow}
           \frac1{N^2}\sum_{1\le l\le R} l^{-2h} S_l
                                           \le C R^{-2h}.
\end{equation}

For $L\ge R$, set $z=e^{-1/L}$. By the spherical Poisson kernel expansion,
\[
 \begin{aligned}
 \sum_{l\le L}S_l
 &\le e\sum_{l\ge0}z^l S_l
 =e\sum_{i,j}\frac{1-z^2}{((1-z)^2+z r(x_i,x_j)^2/R^2)^{(d+1)/2}}\\
 &\le C L^d\sum_{i,j}(1+r(x_i,x_j))^{-d-1}
 \le C' L^d N .
 \end{aligned}
\]
For the last step use the unit-window count bound of Theorem~\ref{thm:sub} and spherical volume growth, summing over dyadic distances. Thus the contribution from $l>R$ to $e_\tau^2$ is at most $C_\tau N^{-1} R^{d-2\tau}=O_\tau(R^{-2\tau})$. In \eqref{lq:qlow} the weight needs an additional factor at most $R^{2\max(h-\tau,0)}$. This proves \eqref{lq:qmc} and Theorem~\ref{thm:lowend}.\hfill$\square$

On $S^2$, for configurations maximizing the sum of distances ($s=-1$), Brauchart, Saff, Sloan and Womersley \cite[Theorem~16]{BSSW} obtain the optimal quadrature rate at $\tau=3/2$. Theorem~\ref{thm:lowend} gives $e_\tau(X)=O_\tau(N^{-\tau/2})$ for $1<\tau\le3$ under exact single-point comparison. Experiments with numerically optimized point sets suggest a QMC strength of four for the distance-sum problem \cite[\S8, Table~1]{BSSW}, \cite[\S1.1]{SW}.

\section{Worst cases at fixed tolerance}\label{sec:sharpD}
Let $D>0$ be a constant on the enlarged sphere and $\mathcal C_D$ the class satisfying \eqref{eq:one}. Each lower bound below concerns the supremum over $\mathcal C_D$. The configuration can depend on the quantity and scale being tested.

\begin{thm}\label{thm:sharpD}
Let $d\ge2$, $s>-2$ and $D>0$ be fixed. Define
\[
 L_s(t)=
 \begin{cases}
  1,&s<d-1,\\
  \log(2+t),&s=d-1,\\
  t^{1-d+s},&d-1<s<d,\\
  t/\log(2+t),&s=d,\\
  t,&s>d .
 \end{cases}
\]
For sufficiently large $N$,
\begin{align}
 \sup_{X\in\mathcal C_D} W_\infty(\mu_X,\dd A)&\asymp L_s(R),
                                                  \label{sd:winf}\\
 \sup_{\substack{X\in\mathcal C_D,\ z\in S_R^d\\ h/2\le u\le h}}
     \big|\#(X\cap B_u(z))-|B_u(z)|\big|
         &\asymp h^{d-1} L_s(h)\qquad (h_0\le h\le R),
                                                  \label{sd:cap}
\end{align}
where $h_0$ is sufficiently large and counts include multiplicity. For $e_\tau$ on the unit sphere take fixed $\tau>d/2$. If $s\ne0$,
\begin{equation}\label{sd:q}
 \sup_{X\in\mathcal C_D}e_\tau(X)\asymp
 \begin{cases}
 R^{-\min(\tau,d-s-1)},& -2<s\le-1,\\
 R^{-\min(\tau,d)},& -1<s<0,\ \tau\ne d,\\
 R^{-d}\sqrt{\log R},& -1<s<0,\ \tau=d,\\
 R^{-\min(\tau,d-s)},&0<s<d,\\
 1/\log R,&s=d,\\
 1,&s>d .
 \end{cases}
\end{equation}
For $s=0$,
\begin{equation}\label{sd:log}
 \sup_{X\in\mathcal C_D} e_\tau(X)
     \le C_{\tau,D}\big(R^{-\tau}+R^{-d}\log R\big).
\end{equation}
The last bound is sharp in order for $\tau<d$ for every $D>0$. For $\tau\ge d$ the matching lower bound below is given only for some sufficiently large fixed $D$ and larger values. All these lower bounds are attained in order with uniform separation and covering.
\end{thm}

\subsection{Upper bounds and band endpoints}
For $s\le d$ the cap discrepancy upper bounds have already been proved, using bounded transport directly for $s<d-2$ since errors come only from a fixed-width boundary strip. Only $s=d$ remains for transport. For $s>d$ the argument from \eqref{sc:min} to fixed separation in Theorem~\ref{thm:scritical} holds unchanged at fixed $\epsilon=sD$. It is the covering argument in that range that uses $\epsilon=0$. Thus separation controls cap discrepancy, maximum transport distance is at most $\pi R$ and point evaluation continuity bounds $e_\tau$ uniformly.

Take $s=d$. Integrating \eqref{sc:disc} by parts in geodesic radius gives for $f_t=\eta_t\mu_X$ of Section~\ref{sec:lowq}
\begin{equation}\label{sd:sm}
            \|f_t-1\|_\infty\le C/\log t,\qquad 2\le t\le cR.
\end{equation}
Indeed the radial kernel derivative is bounded by $Ct^{-d-1}$. Use bounded counts below radius two and integrate $u^d/\log u$ up to $t$ otherwise. Take $t=R/(\log R)^b$ for fixed $b\ge1$. From $\mu_X$ to $f_t\dd A$ the displacement is at most $t$. The transport distance from $f_t\dd A$ to area is at most $CR/\log R$. Indeed use the radial primitive $K_u$ of Section~\ref{sec:lowq} and put $W=\int_{u_0}^R K_u(f_t-1)\dd u$ for any initial $u_0>0$, using the same kernel below scale one. Since $\sup_x\int|K_u(x,y)|\dd A(y)\le C$, letting $u_0\downarrow0$ gives $\|W\|_\infty\le CR\|f_t-1\|_\infty$ and $\operatorname{div}W=1-f_t$. This field is smooth since rotation derivatives can be transferred to the smooth input, rotation of vectors adding only smooth coefficients. Interpolate linearly from $f_t$ to one and use the flow of $-W$ divided by the interpolating density. For quadrature choose $0<\beta<\min(1,\tau-d/2)$ and use the $C^\beta$ bound from Sobolev embedding on the unit sphere. Take $b>1/\beta$. The two errors are $O((t/R)^\beta)$ and $O(\|f_t-1\|_\infty)$ respectively, hence $O(1/\log R)$ in total.

For $s<d-2$ the harmonic coefficients of $P$ still satisfy \eqref{hq:spec} with $\alpha$ replaced by $h'=d-s$, by \eqref{lq:inv} and the multiplier calculation before \eqref{lq:qlow}. This requires no stationarity. Above degree $R$ use the Poisson kernel estimate at the end of the proof of Theorem~\ref{thm:lowend}, which needs only the unit-window count bound. For $s\ge0$, \eqref{lq:growth} gives the bounds of \eqref{hq:unit}, using the nearest site's $p_i$ for the local logarithmic constant. For $s>0$ apply the low-frequency estimate in the proof of Theorem~\ref{thm:hqqmc}. For $s=0$ the same band argument with $h'=d$ bounds the contribution of $M\le l\le2M$ to the squared error by
\[
 C R^{-2d} M^{2d-2\tau}\log^2(2+R/M).
\]
For $\tau<d$ sum over dyadic $M\le R$. For $\tau\ge d$ use a single smoothing at $M=R$. By \eqref{lq:growth}, $\|\mathcal P_{\exp(-1/R)}(P-m)\|_\infty\le C\log(2+R)$, and the multiplier on $l\le R$ is at least $e^{-1}$. Thus the low degrees contribute at most $C R^{-2d}\log^2(2+R)$ to the squared error.

For $-2<s\le-1$, by \eqref{lq:der} and local counts, $P$ is uniformly Lipschitz since each source within fixed distance is Lipschitz. On the unit sphere with probability measure, $P(R\,\cdot)$ thus satisfies
\[
              \sum_{l\ge1}l^2\|\Pi_l P\|_2^2\le C R^2 .
\]
Together with \eqref{hq:spec} this gives $\sum_{l\ge1} l^{-2(h'-1)}A_l\le CR^{-2(h'-1)}$. Change to the desired weight on $l\le R$ and add the high-frequency tail. For $-1<s<0$, put $a=-s\in(0,1)$. By \eqref{lq:growth}, on any $B_1(y)$ the absolute integral of $P-p_{i(x)}$ is bounded by $C(1+d_g(x,y))^a$, with $i(x)$ a nearest site index to $x$. Use the difference of Poisson kernels with $r=\exp(-1/M)$ in Theorem~\ref{thm:hqqmc}. Since $a<1$, dyadic distance summation gives
\[
    \|(\mathcal P_r-\mathcal P_{r^2})P\|_\infty
                       \le C (R/M)^a,\qquad 1\le M\le R .
\]
Thus the squared error for $M\le l\le2M$ is at most $CR^{-2d}M^{2d-2\tau}$. Dyadic summation gives a logarithmic factor precisely at $\tau=d$. This proves all upper bounds. The Poisson kernel diagonal in Theorem~\ref{thm:hqqmc} also gives $e_\tau\ge c_\tau R^{-\tau}$ for every configuration.

\subsection{Local stability of single-site comparison}
Unless otherwise specified start with an exact global minimizer $X$. Write $p_i=P_i(x_i)$. The sites have uniform separation and covering. In a fixed small neighborhood of each one $P_i$ has uniformly bounded gradient by \eqref{lq:der} for low exponents and the proof of Section~\ref{sec:scritical} for the higher range. All these constants are independent of $N$.

For $s\ge0$ we record a useful rule. Fix $\eta>0$ below one tenth of the separation bound. Let $T$ be a bijection of the sphere changing every chord length by a factor $1+O(\delta)$, $0<\delta\ll1$. Suppose at every $x$ that
\begin{equation}\label{sd:far}
 \left|\sum_{j:\ r(x,x_j)\ge\eta}
       \big(\Phi_s(r(Tx,Tx_j))-\Phi_s(r(x,x_j))\big)\right|\le C\delta .
\end{equation}
Then $TX\in\mathcal C_{C'\delta}$. Indeed one may remove any one far term since each changes by at most $C\delta$. At each original node the deleted potential accordingly changes by at most $C\delta$. For a trial position $x$, if a near source $j$ remains after removing $i$, then $P_{-\{i,j\}}(x)\ge p_i-C$. Apply exact comparison at distance $\eta$ from $x_j$ and use the local gradient bound for $P_j$, noting that the $i$th term also has uniformly bounded gradient there. Shrink $\eta$ further if necessary. The near logarithmic term changes by at most $C\delta$. For positive exponents the near term loses at most a fraction $C\delta$ of itself. Multiply $P_i(x)\ge p_i$ by $1-C\delta$ and the two-deletion bound just obtained by $C\delta$ and add. Thus the new deleted potential at $Tx$ is at least $p_i-C'\delta$, proving the rule.

In particular use the gradient flow of the degree-one harmonic $Y(z)=z_1$ on the unit sphere for time $\pm\delta b$, then dilate, with
\[
 b=R^{s-d}\ (0<s<d),\qquad
 b=1/\log R\ (s=d),\qquad b=1\ (s>d).
\]
The relative chord error is at most $C\delta b$. On $r\ge\eta$, $\sum_j r^{-s}\le C/b$ by dyadic summation and separation, proving \eqref{sd:far}. The node averages of $Y$ after the two flows differ by at least $c\delta b$ since $|\nabla Y|^2$ has a positive lower bound on a fixed cap containing a positive proportion of the sites by covering, and $Y$ is monotone along the flow. Testing by $Y$, at least one flow gives $e_\tau\ge c_\tau\delta b$. Choosing $\delta$ small gives the positive-exponent quadrature lower bounds for every $D>0$.

\subsection{Moment-preserving displacements in a fixed-width band}
First prove the lower bound in \eqref{sd:cap} for $s<d-1$. To include low exponents, correct high moments in disjoint bounded regions. Fix an integer $k>d+2+|s|$. At each selected node $z$ take normal coordinates centered at $z$. Move $z$ a distance $\delta$ in a prescribed direction and move a fixed number of nearby sites each by $O(\delta)$ to preserve the sums over all these sites, including $z$, of every monomial of degree at most $k$ in these coordinates. We may also require all auxiliary nodes on the prescribed outward side of $z$ with components in that direction at least a fixed large number.

Indeed let $p(v)$ be the vector of monomials of degrees one through $k$. Choose finitely many distinct $v_j$ in the Euclidean open ball $B_1(3e_1)$ such that the columns of all $Dp(v_j)$ together span the target. Otherwise a nonzero polynomial without constant term has vanishing gradient on this ball. Choose $e_1$ in the prescribed direction and take a sufficiently large fixed $A$. Use covering to find sites near $Av_j$. After division by $A$ these approximate the $v_j$ arbitrarily well, so the rank persists and a fixed square submatrix has uniformly bounded inverse. Apply the implicit function theorem in the corresponding components of these sites to restore all moments changed by the center displacement. The inverse bound in a compact neighborhood and polynomial second derivative bounds give uniform solvability radius and displacement constants. With $A$ fixed the actual displacements are $O(\delta)$. Taking centers more than $20A$ apart allows simultaneous corrections.

At an observation point $x$ at distance $r\ge10A$ from a group center, the group changes $P(x)$ by at most $C_A\delta r^{-s-k-1}$. Expand in source coordinates to order $k$ and apply the mean value theorem to the remainder. Kernel derivatives of order $k+1$ are bounded by $Cr^{-s-k-1}$ by single-source covariant bounds and a factor $O(R^{-1})$ per extra order of metric coefficients in normal coordinates, or by differentiating on the unit sphere and rescaling. Since $s+k+1>d$, all far groups are absolutely summable. Only boundedly many groups are near. For $s\ge0$ each source in them beyond distance $\eta$ from $x$ changes by $O_\eta(\delta)$. Thus at fixed $x$ comparison of far terms in the old and new deleted potentials costs $O(\delta)$ even when the deleted source belongs to a far group. To evaluate the new deleted potential at the new site, additionally integrate the bounded old gradient of $P_i$ along the displacement of $x_i$, giving node value at most $p_i+C\delta$. For any trial position with an undeleted near source originally within $\eta$, fix the constant of the two-deletion lower bound first at a larger fixed distance. Then take $\eta$ small enough for $\Phi_s(2\eta)$ to exceed that constant, followed by sufficiently small $\delta$. The new near term contributes at least $\Phi_s(2\eta)$. This proves membership in $\mathcal C_{C\delta}$ without any relative distance bound for trial positions arbitrarily near a source.

For $s<0$ write $a=-s$. At each $x$ the full potential changes by at most $C(\delta+\delta^a)$ by the modulus of continuity for near groups. Removing the $i$th term adds at most $C(\delta+\delta^a)(1+r(x,x_i)^{\max(a-1,0)})$. At the node again use the old deleted gradient bound. On the other hand \eqref{lq:exp}, covering and the local estimates following \eqref{lq:der} give for the original configuration at every $x$
\[
 P_i(x)-p_i=P(x)-p_i+r(x,x_i)^a/a
      \ge r(x,x_i)^a/a-C\log(2+r(x,x_i)).
\]
Beyond a sufficiently large fixed distance this margin absorbs the change. Elsewhere exact single-point comparison gives error at most $C'(\delta+\delta^a)$. Thus for each $D>0$ choose $\delta$ to make the perturbation admissible. For all exponents sufficiently small $\delta$ also preserves separation and covering.

Fix a center $o$. Covering gives at least $ch^d$ sites in the annulus of radii $3h/5$ to $4h/5$. Integrating in radius shows that for some $h/2\le u\le h$ at least $c\delta h^{d-1}$ sites lie between radii $u-\delta/2$ and $u-\delta/4$. By separation greedily choose a fixed proportion of centers more than $20A$ apart. Move each outward by $\delta$. All auxiliary sites start and remain outside radius $u$ since the distance Hessian in this region is bounded by $C/h$ and $h$ greatly exceeds the fixed $A^2$. Thus the old and new admissible configurations differ in cap count by at least $c'\delta h^{d-1}$, proving the lower bound in \eqref{sd:cap} in this range.

\subsection{Larger displacements and the critical band}
Take $s\ge d-1$, hence $s>0$. Fix $H=h$ and center $o$. Let $v(y)=d_g(o,y)-H$ be signed distance and $n=\nabla v$. Take a nonnegative even smooth cutoff $\chi$ supported in $(-1/2,1/2)$ and equal to one on $[-1/4,1/4]$. Move along $n$ to change signed distance to $v\pm\delta b(v)$, obtaining maps $T_\pm$, with
\begin{equation}\label{sd:strip}
 b(v)=
 \begin{cases}
  \chi(v/H)L_s(H),&s>d-1,\\
  \chi(v/H)\log(H/\sqrt{1+v^2}),&s=d-1 .
 \end{cases}
\end{equation}
On the active region $|\nabla n|\le C/H$ and $|b'|\le C$. Both maps are bijections with chord ratios $1+O(\delta)$. Indeed $T_\pm-\mathrm{Id}$ has ambient first derivative $O(\delta)$, so compare endpoints along a geodesic. For $s>d-1$ a term at original chord distance $r\ge\eta$ changes by at most
\[
                 C\delta L_s(H)\min(r/H,1)r^{-s-1}.
\]
Dyadic summation by separation for $r\le H$ and $r>H$ gives $O(\delta)$, with inner cost $O(\delta L_s(H)\log(H)/H)$ at $s=d$. Thus \eqref{sd:far} holds.

We prove the same for $s=d-1$. Set $V(y)=b(v(y))n(y)$, zero off the support. Since $|b'(u)|\le C/(1+|u|)$,
\[
 |V(x)-V(y)|\le C\log(2+r),\qquad
                  |D V(y)|\le C/(1+|v(y)|)
\]
with ambient derivatives. In the first estimate variation of the normal contributes at most $C\min(r/H,1)\log H$. If one point lies off the support compare only scalar values. First-order expansion of $T_\pm$ in ambient space has remainder bounded by $C\delta^2 R^{-1}\log^2 H$. Thus the sum in \eqref{sd:far} has linear term $\mp\delta$ times
\begin{equation}\label{sd:lin}
    \sum_{j:\ r(x,x_j)\ge\eta} B_x(x_j),\qquad
    B_x(y)=\frac{(x-y)\cdot(V(x)-V(y))}{r(x,y)^{d+1}}.
\end{equation}
The second-order error per term is bounded by
\[
 C_\eta\delta^2\big(r^{-d-1}\log^2(2+r)
                         +R^{-1}r^{-d}\log^2 H\big),
\]
which sums to $O_\eta(\delta^2)$ by separation. We bound the discretization error of \eqref{sd:lin} and the area integral separately.

\smallskip\noindent\textbf{Discretization.}
For $r\le2$, $|B_x|\le Cr^{1-d}$, giving bounded area integral and bounded discrete sum after deleting $r<\eta$. Use a smooth dyadic decomposition elsewhere and let $g$ be a term of $B_x$ at $r\asymp t$, $1\le t\le CR$. We have
\begin{equation}\label{sd:bg}
 \begin{aligned}
 |g|&\le Ct^{-d}\log(2+t),\\
 |\nabla g|&\le Ct^{-d}
      \left(t^{-1}\log(2+t)+\frac1{1+|v|}\right).
 \end{aligned}
\end{equation}
In any ball of radius $Ct$ the area where $|v|\le u$ is at most $C't^{d-1}u$ for $1\le u\le C''t$. If $u\le H/2$ use coarea and comparability of the parallel sphere radii with $H$. Each parallel sphere is round in ambient space and meets the radius-$Ct$ ball in $(d-1)$-area at most $C't^{d-1}$. If $u>H/2$ the band lies inside radius $3u$. By separation the same bounds hold for counts upon enlarging neighborhoods by fixed width.

Smooth the counting measure by a smooth radial probability kernel $\eta_w$ of radius $w=\sqrt t$. The original configuration satisfies \eqref{hq:disc}, so integration by parts as for \eqref{sd:sm} yields
\[
                  \|\eta_w\mu_X-1\|_\infty\le C\log(2+w)/w .
\]
Thus the smoothed and area integrals of $g$ differ by at most $Ct^{-1/2}\log^2(2+t)$. To bound the smoothing error itself, in $|v|\le2w$ use the count and supremum bounds to get $C(w/t)\log(2+t)$. Elsewhere use $Cw$ times the gradient bound of \eqref{sd:bg}, since $1+|v|$ changes by at most a constant factor along an arc of length $w$. Split $2w<|v|\le t$ dyadically. In each piece the sum of $(1+|v|)^{-1}$ is at most $Ct^{d-1}$, while for $|v|>t$ use $Ct^d$ sites directly. The total change is again $O((w/t)\log(2+t))$. These bounds are dyadically summable, so \eqref{sd:lin} differs from $\int B_x\dd A$ by a bounded amount.

\smallskip\noindent\textbf{The continuous integral.}
The principal value of the $V(x)$ term against area vanishes by rotational symmetry. It remains to bound
\[
        \operatorname{pv}\int
              \frac{(x-y)\cdot n(y)}{r(x,y)^{d+1}} b(v(y))\,\dd A(y).
\]
Since $\int_{\R}|b(u)|\dd u\le CH$, the part farther from $x$ than a small constant times $H$ is bounded directly. This suffices if $|v(x)|\ge3H/4$. Otherwise set $z=v(x)$ and use local coordinates $a=v(y)-z$ normal to the parallel sphere and normal coordinates $w\in\R^{d-1}$ on $v=z$, transporting its points radially to $v=z+a$. Within $|u|\le cH$ for $u=(a,w)$ the parametrization has isometric differential at zero and ambient second derivatives $O(1/H)$ by polar coordinates
$y=(R\cos((H+z+a)/R),R\sin((H+z+a)/R)\theta(w))$.
The kernel including area density therefore equals
\[
               -a/|u|^{d+1}+O(H^{-1}|u|^{1-d}).
\]
Principal value truncation may use $|u|$ instead of chord length, since at radius $\epsilon$ the difference is a layer of thickness $O(\epsilon^2/H)$ of vanishing effect for fixed $H$. The error integrates to a bounded amount against $|b(z+a)|$. Indeed on the ball of radius $t\le cH$ the latter has average at most $C(1+\log(H/t))$ by moving the $a$ interval toward zero and integrating the logarithm. Sum $C(t/H)(1+\log(H/t))$ over dyadic scales.

Extend the principal term to all Euclidean space. The absolute integral added is bounded using $\int|b|\le CH$ and the absolute kernel integral in $w$ at most $C/H$ for $|u|\ge cH$. Integration in $w$ now gives a constant multiple of
\[
           \int_0^\infty \frac{b(z+a)-b(z-a)}a\,\dd a .
\]
Pair positive and negative $a$ by oddness before applying Fubini, so the difference vanishes linearly at zero. This expression is uniformly bounded. At $z=0$ the integral vanishes by evenness. By symmetry it remains to take $z>0$. For $a<z/2$ bound the numerator by $Ca/(1+z)$ and for $a>2z$ by $Cz/(1+a)$. In the middle subtract $b(3z)$ from each term. By the derivative bound and evenness the absolute integral of the numerator is at most $C\int_0^{3z}\log((1+3z)/(1+u))\dd u\le C'z$. This bounds the continuous integral and proves \eqref{sd:far} in the critical case too.

Take $\delta$ fixed small enough for both maps to give configurations in $\mathcal C_D$. Their counts in radius $H$ differ by at least $c\delta H^{d-1}L_s(H)$. Indeed on $|v|\le c'\delta L_s(H)$ we have $b(v)\ge c'' L_s(H)$, so points throughout this band lie on opposite sides under the two maps. Its width tends to infinity with $H$. After removing fixed-width margins, covering by bounded balls gives the asserted count lower bound. At least one sign therefore gives the required discrepancy, completing \eqref{sd:cap}. For all exponent ranges, apply \eqref{sd:cap} at $h=R$. If the maximum transport distance is $b_0$, any cap discrepancy is at most its boundary neighborhood area of width $b_0$, hence $CR^{d-1}b_0$. This gives the lower bound of \eqref{sd:winf} as well.

\subsection{An external field for negative exponents}
We now prove the quadrature lower bounds for $-2<s<0$ and each fixed $D>0$. Write $a=-s$, $\rho=\min(a,1)$ and $h'=d+a$. We first construct a global minimizer in an external field $V$, then verify single-point comparison for the original problem. On the unit sphere let $\theta$ be polar angle in the first two ambient coordinates and choose a nonzero real smooth cutoff $\zeta$ invariant under rotations in these coordinates, supported where the sum of their squares exceeds $1/4$. Dilating to $S_R^d$, write
\[
             \psi_m=\zeta\cos(m\theta),\quad m=1,2,4,\ldots,
              \qquad t_m=R/m .
\]
Take
\begin{equation}\label{sd:V}
 V=\delta\sum_{m\in I}t_m^\rho\psi_m,\qquad
 I=
 \begin{cases}
 \{1\},& a\ge1,\\
 \{2^j:0\le j\le\lfloor (\log_2R)/4\rfloor\},&0<a<1 ,
 \end{cases}
\end{equation}
where $0<\delta\le1$ will be fixed at the end. We have $|\nabla^j\psi_m|\le C_j t_m^{-j}$ and $t_m\ge R^{3/4}$. Summing separately for $t_m$ above and below $r=r(x,y)$ gives
\begin{equation}\label{sd:Vbounds}
 \begin{gathered}
 |V(x)-V(y)|\le C\delta r^\rho,\qquad
               \|\nabla V\|_\infty\le C\delta,\\
 \|\nabla^j V\|_\infty\le C_j\delta\quad(j\ge2).
 \end{gathered}
\end{equation}
using $C\min(1,r/t_m)$ for differences and only one summand for $\rho=1$.

Among all $N$-point configurations take a global minimizer of
\[
          \sum_{i\ne j}\Phi_s(r(x_i,x_j))-2\sum_i V(x_i)
\]
which exists by compactness and continuity, initially allowing coincidences. Each $x_i$ then globally minimizes $P_i-V$. We first show the following with constants independent of $0<\delta\le1$.
\begin{enumerate}
\item There is uniform separation and covering, and \eqref{eq:unit}, \eqref{lq:der}, \eqref{lq:growth} and \eqref{lq:pre} all hold.
\item For every scale-$T$ test field $H$,
\begin{equation}\label{sd:force}
       \left|\int H\cdot\nabla(P-V)\,\dd A\right|\le C T^{d-1}.
 \end{equation}
\end{enumerate}

\smallskip\noindent\textbf{First claim.}
Check each use of single-point comparison in the proof of Theorem~\ref{thm:sub}. The error in \eqref{eq:p-upper} is now at most $CR^\rho$, still tending to zero after multiplication by $R^s/N$. The energy lower bound and equidistribution persist. Testing relocation to another site gives $|p_i-p_j|\le C(1+r(x_i,x_j)^a)$, so \eqref{eq:p-neg} is unchanged. Unit-scale comparison has bounded error, enough for \eqref{eq:node}. All subsequent estimates through \eqref{eq:pavg} persist. On the discrepancy scale $L\to\infty$ the original potential lower bound becomes
\[
 P(x)\ge p_{i_0}+\Phi_s(r(x,x_{i_0}))+V(x)-V(x_{i_0}) .
\]
The field difference on each fixed rescaled ball is $O(L^\rho)$, vanishing upon division by $L^{d+a}$. The limiting contact set and Liouville argument are unchanged, giving \eqref{eq:unit}, covering and unit-window counts. Finally in deriving \eqref{eq:last} replace $D$ by the upper bound $Ct^2$ on $V(x_i)-\mathcal M_tV$ since the first-order term averages to zero and Hessians are uniformly bounded. This still yields separation since $a<2$, hence stationarity $\nabla P_i(x_i)=\nabla V(x_i)$. For \eqref{lq:growth} only fixed-scale comparison and the site differences above are used. The proofs of \eqref{lq:der} and \eqref{lq:pre} apply as before. In particular every scale-$t$ test integrates against $\nu=\mu_X-\dd A$ to $O(1)$.

\smallskip\noindent\textbf{Second claim.}
Expanding the double integral in \eqref{lq:force} again gives
\begin{equation}\label{sd:ff}
 \int H\cdot\nabla(P-V)\,\dd A
       =-\tfrac12\iint J_H(x,y)\dd\nu(x)\dd\nu(y)+\nu(H\cdot\nabla V).
\end{equation}
The first term retains the $O(T^{d-1})$ bound of \eqref{lq:localforce}. The only use of stationarity in that estimate was after \eqref{lq:ak}, to find the far field at sites for $\gamma>0$. Now the full field there equals $\nabla V$, still $O(1)$ and absorbed into $O(T^\gamma)$. For the last term, if $t_m\ge T$ then $H\cdot\nabla(t_m^\rho\psi_m)$ is a scale-$T$ test of amplitude $O(t_m^{\rho-1})$. These amplitudes are summable since $\rho<1$ or there is just one term. If $t_m<T$, first use a partition of unity at radius $t_m$, giving integral against $\nu$ at most $C(T/t_m)^d t_m^{\rho-1}$. The sum over such $m$ is at most
\[
       C T^d R^{-3(d+1-\rho)/4}\le C T^{d-1}
\]
since $T\le R$ and $d\ge2$. This proves \eqref{sd:force}.

\smallskip\noindent\textbf{Single-point comparison after removing the field.}
By \eqref{sd:force} and the divergence primitive of \eqref{lq:osc}, for each mean-zero scale-$T$ test $\varphi$,
\[
                 \left|\int(P-V)\varphi\,\dd A\right|\le C T^d .
\]
Test with $T^d$ times the difference of concentric smooth probability kernels of radii $T,2T$. The two averages of $P-V$ differ by a bounded amount. The same holds for comparable radii and centers within a constant multiple of the radius. At macroscopic scales compare directly with the global mean. By the local bound following \eqref{lq:der} the unit-radius average differs from the center value by a bounded amount, since $s<0$ makes the near-source terms bounded. Doubling radii from two points up to scales comparable to one plus their separation gives
\begin{equation}\label{sd:osc}
 |(P-V)(x)-(P-V)(y)|\le C\log(2+r(x,y)).
\end{equation}
For any trial position $x$ put $r=r(x_i,x)$. Since $\Phi_s(0)=0$ and $p_i=P(x_i)$,
\[
                P_i(x)-p_i\ge r^a/a-C\log(2+r)-C\delta r^\rho.
\]
As $\rho\le a$, first restrict $\delta$ below a sufficiently small fixed constant, then take $r_0$ fixed large enough that this is nonnegative for $r\ge r_0$, independently of further decreases in $\delta$. For $r<r_0$ use exact single-point comparison in the field directly to get $P_i(x)-p_i\ge V(x)-V(x_i)\ge-C\delta r_0^\rho$. Thus for any prescribed $D>0$ choose $\delta>0$ so that all configurations belong to $\mathcal C_D$.

\smallskip\noindent\textbf{Response in each band.}
Test \eqref{lq:inv} with $\psi_m$ and put $f_m=\mathcal A_{h',R}\psi_m$. Each $f_m$ retains angular frequency $m$ and
\begin{equation}\label{sd:fm}
 |\nabla^j f_m|\le C_j t_m^{-h'-j},\qquad
               \int \psi_m f_m\,\dd A\ge c N t_m^{-h'} .
\end{equation}
For the first estimate use \eqref{lq:tail} after partitioning $\psi_m$ smoothly at scale $t_m$, then sum over centers since distance decay has exponent greater than $d$. For the second expand in harmonics. Angular frequency $m$ requires harmonic degree at least $m$, since harmonics of degree $l$ restrict homogeneous polynomials of that degree. The multiplier there is at least $c(m/R)^{h'}$ and $\int\psi_m^2\dd A=c_\zeta N$.

We also have uniformly
\begin{equation}\label{sd:ferr}
                 \left|\int (P-V) f_m\,\dd A\right|\le C N t_m^{-h'} .
\end{equation}
Use the rotation generator $Z=\partial_\theta$, divergence free with $|\nabla^j Z|\le C_j R^{1-j}$. Replace cosine in $\psi_m$ by sine and apply $\mathcal A_{h',R}$ to obtain $\widetilde f_m$. Rotation commutation gives $Z\widetilde f_m=m f_m$. Thus $H_m=m^{-1}\widetilde f_m Z$ has divergence $f_m$ and derivative bounds $C_j t_m^{1-h'-j}$. Localize $H_m$ on the sphere at radius $t_m$ and apply \eqref{sd:force}. Integration by parts gives the bound $C(R/t_m)^d t_m^{1-h'}t_m^{d-1}$, proving \eqref{sd:ferr}.

Distinct angular frequencies are orthogonal and $f_m$ has mean zero. By \eqref{lq:inv}, \eqref{sd:V}, \eqref{sd:fm} and \eqref{sd:ferr}, for all sufficiently large $N$ simultaneously,
\[
        \frac1N\nu(\psi_m)
             \ge c\delta t_m^{\rho-h'}-C t_m^{-h'}
             \ge c'\delta (m/R)^{h'-\rho}\qquad(m\in I).
\]
Taking $m=1$ gives the lower bound of order $R^{-(h'-\rho)}$. For $-1<s<0$ and $\tau=d$ we have $h'-\rho=d$. On the unit sphere take $g=\sum_{m\in I}m^{-d}\psi_m$, rescaling each function back. Distinct angular frequencies remain orthogonal in $H^d$, and $\|\psi_m\|_{H^d}\le Cm^d$ by derivative bounds or iterated spherical Laplacians. Thus $\|g\|_{H^d}\le C\sqrt{\# I}$ while the quadrature difference is at least $c'\delta R^{-d}\# I$. Since $\# I\asymp\log R$ this gives the square root of a logarithm in \eqref{sd:q}.

\subsection{A converse construction for logarithms}
We prove the large-$D$ lower bound in \eqref{sd:log} by an independent local quadrature construction. Take $s=0$, write $Y(x)=x_1/R$ and define
\[
               f=1+\epsilon R^{-d}\log R\,Y
\]
with fixed sufficiently small $\epsilon>0$. Its integral is $N$. Applying the logarithmic kernel gives
\begin{equation}\label{sd:flog}
    \int-\log r(x,y) f(y)\dd A(y)
                 =m+c_d\epsilon\log R\,Y(x)
\end{equation}
where $c_d>0$. By rotational symmetry and scaling the first harmonic coefficient is fixed. Its positivity follows by pairing hemispheres of opposite $y_1$ at $x=Re_1$.

We discretize $f\dd A$ by equal-weight points with uniform separation and covering and $O(1)$ far-field error. Fix an integer $k>d$. First consider probability densities on the unit cube bounded above and below by fixed positive constants. There is $n_0$ such that for every $n_0\le n\le2n_0$ we can match all moments of degree at most $k$ with $n$ equal-weight sites at uniformly positive distances from one another and the boundary.

Indeed let $p(v)$ be the vector of monomials of degrees one through $k$. The closure of the moment vectors of these densities is a compact subset of the interior of $\operatorname{conv}p([0,1]^d)$. Otherwise attainment of a supporting hyperplane would give a nonzero nonnegative polynomial with integral tending to zero against the densities, contradicting their lower bound. For each such moment vector $b$ take finitely many distinct interior points $v_j$ so that $b$ lies in the interior of $\operatorname{conv}\{p(v_j)\}$. For instance take points on either side of $b$ in every coordinate direction, write them as finite convex combinations and move the underlying positions slightly into the cube while preserving interior containment. Add positions making the columns of $Dp(v_j)$ collectively full rank as in the moment-preserving displacement argument. Now $b=\sum_j w_j p(v_j)$ with all $w_j>0$ of sum one, by first assigning every site a small common weight and using interior containment for the rest.

Round $nw_j$ to nearby integers $n_j$ of sum $n$. For large $n$, $n_j>0$ and $n_j/n=w_j+O(1/n)$. By full rank and the implicit function theorem shift the group centers slightly to attain $b$ or any target in a fixed neighborhood with the new weights. This still works with small fixed offsets within each group. Replace its term by $n^{-1}\sum_{l=1}^{n_j}p(v_j+u_j+e_{jl})$ with $u_j$ the adjustable group displacement. As a function of the $u_j$, the map and first two derivatives in a fixed neighborhood differ from the original unrounded map without offsets by $O(1/n+\max|e_{jl}|)$. Thus the same invertible submatrix and a sufficiently small common neighborhood still work. Take a uniform $n_0$ using a finite cover. Since only $n_0\le n\le2n_0$ are needed we can choose distinct offsets within each group with separation depending on $n_0$. Group centers stay positively separated from each other and the boundary, proving the assertion.

Partition the sphere by radial projection of hypercube faces parametrized by cubes of side comparable to $R$. The chart differentials and inverses are uniformly bounded and derivatives of order $j$ are $O_j(R^{1-j})$. Add a constant $O(R^{-d})$ to $f$ in each initial block to make its mass integral while preserving total mass $N$. Round each block mass up or down with the same sum. Denote the new density by $\widetilde f$. The change in \eqref{sd:flog} is uniformly $O(1)$ since we may use $-\log(r/R)$ with absolute area integral $O(R^d)$. Split along the longest parameter side with child masses given by rounding half the parent mass up and down, until each mass belongs to $[n_0,2n_0]$. The fractions of the side in both pieces are bounded below by the uniform density bounds, keeping aspect ratios bounded. Terminal side lengths have fixed positive lower and finite upper bounds. After affine conversion to the unit cube and mass normalization the density bounds depend only on the original uniform bounds, so $n_0$ can be chosen beforehand. Apply the finite-dimensional assertion in each terminal block to get exactly $N$ sites with uniform separation and covering.

Let $U(x)=\int-\log r(x,y)\widetilde f(y)\dd A(y)$. For each terminal block far from $x$, expand in the parameters through order $k$. The discrete sum differs from the integral by at most $Cr^{-k-1}$ with $r$ distance to the block, since derivatives of order $j\ge1$ are bounded in absolute value by $C_j r^{-j}$ and the lower moments coincide. Summing over blocks farther than a large fixed constant costs $O(1)$. Only boundedly many blocks are near. The continuous integral there is bounded in absolute value, discrete terms are bounded below, and at $x=x_i$ after self deletion they are bounded above by separation. Thus
\[
             p_i\le U(x_i)+C,\qquad
             P_i(x)\ge U(x)+\log(2+r(x,x_i))-C .
\]
In the second inequality use the exact deleted value if $x_i$ belongs to a far block. For a near block the added logarithm is bounded. By \eqref{sd:flog},
\[
      U(x_i)-U(x)\le c_d\epsilon(\log R)\,r(x,x_i)/R+C.
\]
For $0\le r\le2R$, $(r/R)\log R\le C'\log(2+r)$. Taking $\epsilon$ small therefore gives single-point comparison at some fixed tolerance. The fixed cost of discretizing the terminal blocks accounts for the large-$D$ hypothesis in this lower bound.

Finally the same Taylor expansion for $Y$ gives $\sum_iY(x_i)-\int Y\widetilde f\dd A=O(NR^{-k-1})=o(1)$. Rounding costs $O(1)$ while $\int Yf\dd A=c'_d\epsilon\log R$ with $c'_d>0$. Testing by $Y$ gives $e_\tau\ge c_\tau\epsilon R^{-d}\log R$. This proves Theorem~\ref{thm:sharpD}.\hfill$\square$

\section{Gaussian energy and quantitative periodic approximation}\label{sec:period}
We now turn to global minimizers, initially with $s>0$. One aim is the second term at $s=d$ in all dimensions and a power improvement for global minimizers over the preceding $1/\log R$ quadrature bound. We first establish a quantitative Euclidean limit over periodic configurations. The truncation also works for $0<s<d$ and $s>d$.

\subsection{Normalization and statement}
Let $d\ge2$. Put
\[
 \beta=d-s,\qquad g_t(x)=t^{-d}e^{-\pi|x|^2/t^2},\qquad
 c_s=\frac{2\pi^{s/2}}{\Gamma(s/2)}.
\]
Use Fourier kernel $\exp(-2\pi\ii x\cdot\xi)$. Thus $\widehat g_t(\xi)=e^{-\pi t^2|\xi|^2}$ and
\begin{equation}\label{per:mell}
                r^{-s}=c_s\int_0^\infty t^\beta g_t(r)\,\frac{\dd t}t
                              \qquad (r>0).
\end{equation}
Allow any full-rank period lattice $\Lambda$ with finitely many sites in a fundamental cell $Q$, periodically extended to a set of distinct sites $Y$ of density $\lambda=\#(Y\cap Q)/|Q|$. Write
\[
 \begin{aligned}
 b_\xi&=|Q|^{-1}\sum_{x\in Y\cap Q}e^{-2\pi\ii \xi\cdot x}
                                  &&(\xi\in\Lambda^*),\\
 G_t(Y)&=|Q|^{-1}\sum_{x\in Y\cap Q}\sum_{y\in Y}g_t(x-y)
         =\sum_{\xi\in\Lambda^*}|b_\xi|^2 e^{-\pi t^2|\xi|^2},
 \end{aligned}
\]
where $\Lambda^*$ is the dual lattice. The last identity follows by Gaussian Poisson summation or calculation of the Fourier coefficients of the periodized Gaussian in a cell. Thus $G_t$ is nonincreasing in $t$ and $G_t\ge\lambda^2$. Write the pair difference measure per unit volume as
\[
   \Gamma_Y=|Q|^{-1}\sum_{x\in Y\cap Q}\sum_{y\in Y}\delta_{y-x}.
\]
It includes $\lambda\delta_0$ and $G_t=\int g_t\dd\Gamma_Y$.

For $1\le T\le\infty$ define
\begin{equation}\label{per:E}
 \begin{aligned}
 E_T(Y)&=\int_0^1 t^\beta(G_t-\lambda t^{-d})\frac{\dd t}t
                   +\int_1^T t^\beta(G_t-\lambda^2)\frac{\dd t}t,\\
 m_s(T)&=\inf_{\lambda=1} E_T(Y),\qquad b_s=m_s(\infty).
 \end{aligned}
\end{equation}
Both integrands are nonnegative. For each fixed periodic configuration, positive minimum spacing at zero and positive shortest nonzero dual frequency at infinity give convergence. In particular $0\le m_s(T)\le b_s<\infty$. Put
\[
 L(T)=\int_1^T t^\beta\frac{\dd t}t,\qquad
 J(T)=\int_1^T t^{-s}\frac{\dd t}t .
\]
Then for $1\le T<\infty$,
\begin{equation}\label{per:short}
 \int_0^T t^\beta(G_t-\lambda t^{-d})\frac{\dd t}t
                      =E_T(Y)+\lambda^2 L(T)-\lambda J(T).
\end{equation}

\begin{thm}\label{thm:period}
There are $p>0$ and $C$ depending only on $d,s$ such that for all $T\ge2$
\begin{equation}\label{per:rate}
                     0\le b_s-m_s(T)\le C T^{-p}.
\end{equation}
There is also a density-one configuration $Y_T$ with cubic period of side $P\asymp T$ satisfying $E_\infty(Y_T)\le b_s+CT^{-p}$.
\end{thm}

One must simultaneously control new short-range interactions on periodizing a near-minimizer and the full frequency cost above truncation. At $s=d$ the weight $t^\beta$ supplies no decay.

First record scaling. Let $a=\lambda^{1/d}>0$, so $\overline Y=aY$ has density one. Since $G_t(Y)=\lambda^2 G_{at}(\overline Y)$, for $aT\ge1$,
\begin{equation}\label{per:scale}
 E_T(Y)=\lambda^{1+s/d} E_{aT}(\overline Y)+B_s(\lambda),
 \qquad B_s(\lambda)=\lambda^{1+s/d}
             \int_1^a t^\beta(1-t^{-d})\frac{\dd t}t\ge0 ,
\end{equation}
by changing variables and moving the split from $a$ to one. In particular $E_\infty(Y)\ge b_s\lambda^{1+s/d}$, also for the empty configuration. At $s=d$ the extra term is $(\lambda^2\log\lambda+\lambda-\lambda^2)/d$.

\subsection{Cutting out a random cube}
Choose a density-one near-minimizer $Y$ with
\[
              E_T(Y)\le m_s(T)+T^{-1},\qquad T\ge 2 .
\]
All constants in this section are independent of its period lattice. First,
\begin{equation}\label{per:local}
   G_1(Y)\le C,\qquad
   \Gamma_Y(B_u)\le C u^d,\qquad
   \sum_{|\xi|\le u}|b_\xi|^2\le C u^d\quad (u\ge1).
\end{equation}
For the first estimate use $G_t\ge G_1$ on $1/2\le t\le1$ in \eqref{per:E}. For the second use $G_u\le G_1$. For the third use $G_{1/u}\le u^d G_1$ by pointwise Gaussian comparison.

Choose independently a side length $B$ uniform in $[T,2T]$, a center uniform in a fundamental cell of $\Lambda$, and an orthogonal transformation $O$ with Haar probability on $\mathrm O(d)$. Allowing reflections leaves the law of the cube unchanged by symmetry. Cut out $Y$ in the resulting cube about this center and extend periodically along the edge directions to obtain $Y'$. For $s\le d$ take new period side $P=B$. For $s>d$ take $P=B+2$, leaving a gap of width two. Write $\lambda'$ for the new density and $a_B=(B/P)^d$. Averaging only over translations gives $\mathbb E_{\rm tr}\lambda'=a_B$. Boundary hits have probability zero.

\begin{lem}\label{lem:percross}
For $0<t\le T$,
\begin{equation}\label{per:cross}
 \mathbb E(G_t(Y')-\lambda't^{-d})
  \le (\mathbb E a_B)(G_t(Y)-t^{-d})
       + C(t/T)\exp(-c\,{\bf1}_{s>d}/t^2).
\end{equation}
\end{lem}
\begin{proof}
For pairs in the same cut-out cell, at fixed difference $z$, translation averaging gives the intersection volume of the two cubes divided by $P^d$, namely
\[
       a_B\, w_B(z),\qquad
           w_B(z)=\prod_{\ell=1}^d(1-|(O^{-1}z)_\ell|/B)_+ .
\]
Indeed fix the first site in a fundamental cell and sum over its $\Lambda$ translates. Combined with integrating the random center over the cell, this gives the volume of all centers for which the first site and the second at difference $z$ both lie in the cube. With the diagonal removed this gives the first term as an upper bound. Contributions between distinct copies sum over $k\in\Z^d\setminus\{0\}$ the expressions
\[
          a_B\int w_B(z)\,g_t(z-POk)\,\dd\Gamma_Y(z).
\]
When $w_B>0$, $|z|\le2\sqrt d\,T$. Comparing the coordinate of any nonzero component of $k$ gives $w_B(z)\le |z-POk|/B$ and $|z-POk|\ge P-B$. By random $B$ and independent rotation, $POk$ has volume density bounded by $C(T|k|)^{-d}$ in polar coordinates. For fixed $z$ the expected integrand is thus bounded by
\[
          C (t/T)(T|k|)^{-d}\exp(-c\,{\bf1}_{s>d}/t^2),
\]
using half the Gaussian exponent on $P-B$ and integrating the rest over space. For $|k|>4\sqrt d$ extract also $\exp(-c'|k|^2)$ since $|z-POk|\ge T|k|/2$ and $t\le T$. Sum and use \eqref{per:local}.
\end{proof}

For $s>d$ this suffices. Indeed for $1\le t\le T$, since $\mathbb E_{\rm tr}(\lambda')^2\ge a_B^2$,
\[
 \mathbb E(G_t(Y')-(\lambda')^2)
    \le G_t(Y)-1+C/T+Ct/T .
\]
Also $\mathbb E G_T(Y')\le C$, so use monotonicity for $t\ge T$. Hence
\begin{equation}\label{per:hyp}
              \mathbb E E_\infty(Y')\le m_s(T)+C T^{-p_0}
\end{equation}
for instance with $p_0=\min(1,s-d)/2$. Small-time exponential decay accommodates any fixed $s$, while the weight integrates to $O(T^{d-s})$ for $t\ge T$.

\subsection{Directional averaging and medium to long scales}
Now take $0<s\le d$, so $P=B$ and $\mathbb E\lambda'=1$. Write
\[
 D(t)=G_t(Y)-1,\qquad
 D_*(t)=\sum_{\xi\ne0}|b_\xi|^2(1+t|\xi|)^{-d-1}.
\]
\begin{lem}\label{lem:perspec}
We have
\begin{equation}\label{per:spec}
 \mathbb E\big(G_t(Y')-(\lambda')^2\big)\le
 \begin{cases}
    D(t)+C(t/T)D_*(t),&1\le t\le T,\\
    C e^{-c(t/T)^2}D_*(T),&t\ge T .
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Let $b'_k$ denote the new coefficient at frequency $Ok/B$, $k\in\Z^d$. Given $B,O$, Parseval in the translation parameter gives
\begin{equation}\label{per:sinc}
 \mathbb E_{\rm tr}|b'_k|^2
     =\sum_{\xi\in\Lambda^*}|b_\xi|^2
       \prod_{j=1}^d \operatorname{sinc}^2((B O^{-1}\xi)_j-k_j),
 \qquad
 \operatorname{sinc} u=\frac{\sin\pi u}{\pi u},
\end{equation}
with continuous extension at zero. Indeed using coordinates relative to the cube center, $b'_k$ as a function of center is the convolution of the periodic point measure with the cube indicator times an exponential, divided by $B^d$. Compute Fourier coefficients directly. For each fixed original configuration this function is bounded, so the $L^2$ identity applies.

For $0<v\le1$ define
\[
           F_v(u)=\sum_{k\in\Z}e^{-\pi v^2k^2}
                                   \operatorname{sinc}^2(u-k).
\]
We need the one-dimensional estimate
\begin{equation}\label{per:one}
            |F_v(u)-e^{-\pi v^2u^2}|\le C v/(1+v^2 u^2).
\end{equation}
The Fourier transform of the difference is
\[
       A_v(z)=(1-|z|)_+\sum_{j\in\Z}h_v(z-j)-h_v(z),
             \qquad h_v(z)=v^{-1}e^{-\pi z^2/v^2},
\]
by the triangular transform $(1-|z|)_+$ of $\operatorname{sinc}^2$ and Gaussian Poisson summation. We have $\|A_v\|_1\le Cv$ and total variation $\|A_v''\|_{\rm TV}\le C/v$ for the distributional second derivative. Combine $j=0$ with the last term, giving coefficient $-\min(1,|z|)$. For $j\ne0$ the coefficient is at most $|z-j|$ on its support. For $j=0,1,-1$ integrating $|z-j||h_v^{(k)}(z-j)|$ gives $O(v^{1-k})$. The remaining sum decays exponentially. When one derivative falls on the piecewise linear factor use $\|h_v'\|_1\le C/v$. Two derivatives there give atoms only at three corners, with coefficients bounded by $C/v$. Fourier inversion proves \eqref{per:one}.

Take $v=t/B\le1$, multiply \eqref{per:sinc} by $e^{-\pi v^2|k|^2}$ and sum over $k$. For a given $\xi$ the factor is a product of $d$ functions $F_v$. Replacing them one by one by Gaussians via \eqref{per:one} bounds the difference from $e^{-\pi t^2|\xi|^2}$ by
\[
             C(t/B)\prod_{j=1}^d(1+t^2|(O^{-1}\xi)_j|^2)^{-1}.
\]
For $\xi=0$ the difference vanishes exactly. Otherwise the product has directional average at most $C(1+t|\xi|)^{-d-1}$. Divide the unit directions into $2d$ charts by the largest absolute component and its sign. This component has magnitude at least $1/\sqrt d$, giving quadratic decay. The others are coordinates with bounded area density, each giving one order of decay upon integration. Subtracting $\mathbb E(\lambda')^2\ge1$ proves the first part of \eqref{per:spec}.

For $t\ge T$ sum only over $k\ne0$ in \eqref{per:sinc}. The term $\xi=0$ contributes nothing. Use
\[
 e^{-\pi(t/B)^2|k|^2}\le e^{-c(t/T)^2}e^{-c|k|^2},\qquad
 \operatorname{sinc}^2(u-k_j)\le C(1+k_j^2)/(1+u^2)
\]
and the same directional average for the second bound.
\end{proof}

\subsection{Eliminating the unknown scale error}
Still take $0<s\le d$. By \eqref{per:cross} for $0<t<1$ and \eqref{per:spec},
\begin{equation}\label{per:total}
 \mathbb E E_\infty(Y')
       \le E_T(Y)+C/T+\frac CT\int_1^T t^\beta D_*(t)\dd t
                                       +C T^\beta D_*(T).
\end{equation}
Monotonicity of $D_*$ bounds the last term by a constant times the preceding integral term. For $t\ge1$ split dyadically in $t|\xi|$ to obtain
\[
 D_*(t)\le C\sum_{0\le j\le\lfloor\log_2 t\rfloor}
          2^{-j(d+1)} D(t/2^j)+C t^{-d-1}.
\]
Use a fixed Gaussian lower bound for frequencies at most $2^j/t$ and sum the rest by \eqref{per:local}. Changing variables $u=t/2^j$ gives summable weights $2^{-j(d-\beta)}=2^{-js}$. Thus since $\beta<d$,
\begin{equation}\label{per:ineq}
 \mathbb E E_\infty(Y')
   \le E_T(Y)+C/T+\frac CT\int_1^T t^\beta D(t)\,\dd t .
\end{equation}
Integrate the last term by parts using $E_t'(Y)=t^{\beta-1}D(t)$ to obtain
\[
 \int_1^T t^\beta D(t)\dd t
       =T E_T(Y)-E_1(Y)-\int_1^T E_t(Y)\dd t
       \le Tm_s(T)+1-\int_1^T m_s(t)\dd t .
\]
Conversely by \eqref{per:scale} and Jensen's inequality $\mathbb E E_\infty(Y')\ge b_s\mathbb E[(\lambda')^{1+s/d}]\ge b_s$. Put $e(t)=b_s-m_s(t)\ge0$. We obtain
\begin{equation}\label{per:gron}
             (1+C)e(T)\le \frac CT\int_1^T e(t)\dd t+C'/T ,
\end{equation}
where the constant multiplying the integral is the same $C$ added on the left. For $F(T)=\int_1^T e(t)\dd t$ this gives $F'(T)\le\theta F(T)/T+C''/T$ almost everywhere with $\theta=C/(1+C)<1$. Multiplying by $T^{-\theta}$ and integrating gives $F(T)\le CT^\theta$. Substitute into \eqref{per:gron} to obtain \eqref{per:rate} with $p=1-\theta>0$. By \eqref{per:ineq} and the integration by parts estimate we also have $\mathbb E E_\infty(Y')\le b_s+CT^{-p}$.

Finally select periods in both cases. For $s>d$, $\mathbb E\lambda'\ge1-C/T$, so \eqref{per:scale} still gives $\mathbb E E_\infty(Y')\ge b_s-C'/T$. Together with \eqref{per:hyp} this proves \eqref{per:rate} in that case. In both cases
\[
   0\le\mathbb E\!\left[E_\infty(Y')-b_s(\lambda')^{1+s/d}\right]
                                                \le C T^{-p}
\]
decreasing $p$ if necessary. Also $\mathbb E[(\lambda')^2]\le\mathbb E G_1(Y')\le C$ by \eqref{per:cross} at $t=1$. The first moment is bounded below, so for fixed $0<c_1<C_1$ appropriately chosen there is fixed positive probability that $\lambda'\in[c_1,C_1]$. Indeed values below $c_1$ contribute at most $c_1$ to the mean and those above $C_1$ at most $C/C_1$. Choose a realization in this event with the nonnegative difference above at most $C'T^{-p}$, then normalize density by \eqref{per:scale}. The cubic period remains comparable to $T$, proving Theorem~\ref{thm:period}.\hfill$\square$

\section{Power-saving remainders for spherical energy minima}\label{sec:sphereper}
Take $d\ge2$, $s>0$. Use ordered pairs and drop the normalizing $1/s$ used earlier,
\[
       \mathcal E_s(X)=\sum_{i\ne j}r(x_i,x_j)^{-s},\qquad
                      M_s(R)=\min_{\#X=N}\mathcal E_s(X),
\]
on the dilated sphere of area $N=\Omega_d R^d$. Division by $N$ gives energy per site. Multiply by $R^s$ for the unit sphere. Retain $g_t,\beta=d-s,c_s,b_s$ from Section~\ref{sec:period}. We use Theorem~\ref{thm:period} to obtain a power-saving remainder by approximating the periodic infimum.

For compact homogeneous submanifolds, Beltrán, Giannitsi, Hardin and Matzke \cite[Theorem~1.4]{BGHM} bound the magnitude of the correction to the continuous energy above and below by multiples of $N^{1+s/d}$ for $-2<s<d$, $s\ne0$. For logarithmic energy the correction is $-N\log N/d+O(N)$. For each fixed $-2<s<d$ on $S^d$, Galant et al.\ \cite{Galant} give the next coefficient with remainder $o(N^{1+s/d})$ for $s\ne0$ and $o(N)$ for the logarithmic kernel. We obtain a power saving via periodic configurations. Theorem~\ref{thm:negper} gives a common error exponent on compact subintervals that may contain zero.

In dimensions $2,8,24$, Kitamura \cite{Kitamura} identifies the next coefficients on spheres in this integrable range, including the logarithmic case, in terms of the triangular, $E_8$ and Leech lattices, respectively. Goel \cite[Theorems~1.1 and~1.2, Remark~1.4(a)]{Goel} gives one-sided lattice bounds and extends the sharp formulas to compact extrinsically homogeneous submanifolds in those dimensions. For logarithmic energy on $S^2$, Bi \cite[Theorem~1.1]{Bi} gives a remainder of order $\sqrt N$ after the linear term.

For $s=d=2$, Steinerberger \cite{Steinerberger} constructs configurations attaining the predicted upper bound through order $N^2$. In dimensions $2,8,24$, Goel \cite[Theorem~1.4]{GoelCritical} determines the critical $N^2$ coefficient and the leading term for $s>d$ on compact extrinsically homogeneous submanifolds. Theorem~\ref{thm:sphereper} expresses the spherical coefficients in every dimension $d\ge2$ through the same periodic infimum.

For ambient differences in $\R^{d+1}$ we retain the factor $t^{-d}$ in $g_t$. Define the continuous Gaussian integral, independent of $x$, and its finite part by
\[
 I(t/R)=\int_{S_R^d}g_t(x-y)\dd A(y),\qquad
          C_d^0=\int_0^\infty\big(I(u)-{\bf1}_{u\le1}\big)\frac{\dd u}u .
\]
For $0<s<d$ also write $m_s^0(R)=\int_{S_R^d}r(x,y)^{-s}\dd A(y)$ for the single-source area integral, distinct from $m_s(T)$ of the preceding section.

\begin{thm}\label{thm:sphereper}
For some $p=p(d,s)>0$,
\begin{equation}\label{sp:asym}
 \frac{M_s(R)}{c_s N}=
 \begin{cases}
   m_s^0(R)/c_s+b_s-1/(d-s)-1/s+O(R^{-p}),&0<s<d,\\
   \log R+C_d^0+b_d-1/d+O(R^{-p}),&s=d,\\
   b_s+1/(s-d)-1/s+O(R^{-p}),&s>d .
 \end{cases}
\end{equation}
In particular the coefficients of $N^2\log N$ and $N^2$ in the critical ordered-pair energy on the unit sphere are respectively
\[
        \frac{c_d}{d\Omega_d},\qquad
        \frac{c_d}{\Omega_d}
            \left(C_d^0+b_d-\frac{1+\log\Omega_d}d\right),
\]
where $c_d=2\pi^{d/2}/\Gamma(d/2)=\Omega_{d-1}$. Every global minimizer after rescaling to the unit sphere satisfies
\begin{equation}\label{sp:trans}
         W_\infty\!\left(\frac1N\sum_i\delta_{x_i/R},\sigma\right)
              \le C R^{-p'},\qquad
         e_\tau(X)\le C_\tau R^{-p_\tau}\quad(\tau>d/2)
\end{equation}
with $p',p_\tau>0$. The last two estimates are useful mainly for $s\ge d$. See the sharper bounds above for lower exponents.
\end{thm}

\subsection{Centering and charts}
By chord polar coordinates
\[
 I(u)=\Omega_{d-1}\int_0^{2/u}
 e^{-\pi v^2}v^{d-1}(1-u^2v^2/4)^{(d-2)/2}\dd v.
\]
For $0<u\le1$, $I(u)=1+O(u^2)$ by expanding after truncation at $1/u$. For $u\ge1$, $I(u)\le Cu^{-d}$. Thus $C_d^0$ is finite. Write
\[
 \begin{aligned}
 G_t^R(X)&=\frac1N\sum_{i,j}g_t(x_i-x_j),\\
 S_T^R(X)&=\int_0^T t^\beta(G_t^R(X)-t^{-d})\,\frac{\dd t}t,\\
 F^R(X)&= S_1^R(X)+
              \int_1^\infty t^\beta(G_t^R(X)-I(t/R))\,\frac{\dd t}t .
 \end{aligned}
\]
Applying ambient Gaussian positive definiteness to counting measure minus area gives $G_t^R(X)\ge I(t/R)$, using homogeneity of the sphere here. By \eqref{per:mell},
\begin{equation}\label{sp:cen}
      \frac{\mathcal E_s(X)}{c_sN}
             = F^R(X)+\int_1^\infty t^\beta I(t/R)\frac{\dd t}t-\frac1s .
\end{equation}
For $0<s<d$ the integral on the right is $m_s^0(R)/c_s-1/\beta+O(R^{-2})$. For $s=d$ it is $\log R+C_d^0+O(R^{-2})$. For $s>d$ it is $1/(s-d)+O(R^{-\min(2,s-d)}\log R)$. Compare respectively with the integral starting at zero, the integral cut at $R$, or the integral replacing $I$ by one. Thus it remains to prove $\min_X F^R(X)=b_s+O(R^{-p})$.

Write $O_{\rm pow}(1)$ for some $O(R^{-c})$, $c=c(d,s)>0$, decreasing the exponent through finitely many estimates as needed. Take lengths
\begin{equation}\label{sp:scales}
 A=R^{1/(2(d+2))},\qquad W=A^{2/3},\qquad
             T=A^{1/(6(d+2))},\qquad P_0=T^{1/2},
\end{equation}
using $A$ for local charts, $W$ for transitions between charts with integrable kernels, $T$ for energy truncation and $P_0$ for selecting periods. In particular all the following are $O_{\rm pow}(1)$,
\[
      \frac{A^{d+1}}R,\quad \frac WA,\quad
                \frac{T^{d+1}}W,\quad \frac{T^{d+2}}A,\quad \frac{P_0}T .
\]

Subdivide each face of the ambient hypercube of side $2R$ into congruent parameter cubes of side $\asymp A$ and project radially onto the sphere to obtain $O(N/A^d)$ blocks. Linearly change coordinates by the differential at each center, translating the center to zero. This gives Euclidean parallelepipeds $Q_i$ with maps $\phi_i$ to the sphere. Their edge lengths are comparable to $A$ and the linear maps and inverses have uniformly bounded norms. The maps $\phi_i$ extend smoothly to a neighborhood of width a small fixed multiple of $A$ with isometric central differential and derivative bounds $O_j(R^{1-j})$, $j\ge1$. Thus
\begin{equation}\label{sp:charts}
  r(\phi_i(v),\phi_i(w))=(1+O(A/R))|v-w|,
  \qquad J_i(v)=1+O(A/R)
\end{equation}
where the area density satisfies $|\nabla^j J_i|\le C_j R^{-j}$ for every $j\ge1$. The original partition boundaries have zero area and sites on them can be assigned to any adjacent block. We have $\sum_i |Q_i|=N(1+O(A/R))$. Inner and outer boundary strips of width $u\le cA$ in each block have area at most $CuA^{d-1}$.

\subsection{Lower bound and block densities}
Take a global minimizer $X$. Theorem~\ref{thm:all} gives uniform separation and covering at the present scale. If block $i$ contains $n_i$ sites, then $cA^d\le n_i\le CA^d$. For the lower bound use covering on a smaller concentric ball separated from the boundary by a fixed multiple of $A$. In $Q_i$ extend these sites periodically using as cell the parallelepiped dilated concentrically by $1+T^2/A$. Call the periodic configuration $Y_i$ with cell volume $V_i$ and density $\lambda_i=n_i/V_i$. Different copies have a gap of at least $cT^2$. For $a_i=V_i/N$,
\begin{equation}\label{sp:mass}
   c\le\lambda_i\le C,\qquad \sum_i a_i\lambda_i=1,\qquad
               \sum_i a_i=1+O(A/R+T^2/A).
\end{equation}
For any fixed $k>1$, Jensen gives $\sum_i a_i\lambda_i^k\ge1-O_k(A/R+T^2/A)$.

Compare within-block spherical energy with flat periodic energy. By \eqref{sp:charts} choose $a=1+CA/R$ so that $g_t(\phi_i(v)-\phi_i(w))\ge a^{-d}g_{t/a}(v-w)$. Counting only distinct pairs in the same block, changing variables and using \eqref{per:short} gives
\begin{equation}\label{sp:slo}
 S_T^R(X)\ge
       a^{-s}\sum_i a_i\big(E_{T/a}(Y_i)+\lambda_i^2 L(T/a)
                                      -\lambda_i J(T/a)\big)-O_{\rm pow}(1).
\end{equation}
Contributions added between copies are negligible. For $t\le T$ their cost per site is at most $C(1+t^{-d})\exp(-cT^4/t^2)$ by separation and annular counts using the gap. By \eqref{per:scale} and \eqref{per:rate}, $E_{T/a}(Y_i)\ge\lambda_i^{1+s/d}(b_s-CT^{-p})$. Also $G_t^R-I(t/R)\ge0$, whence
\[
 F^R(X)\ge S_T^R(X)+J(T)-\int_1^T t^\beta I(t/R)\frac{\dd t}t .
\]
The integral is $L(T)+O_{\rm pow}(1)$ since the error is at most $CT^{d+2}/R^2$. Substituting \eqref{sp:slo} and using \eqref{sp:mass} and $|L(T)-L(T/a)|+|J(T)-J(T/a)|\le C(A/R)T^d$ gives
\begin{equation}\label{sp:lower}
       F^R(X)\ge b_s+ L(T)\sum_i a_i(\lambda_i-1)^2-O_{\rm pow}(1).
\end{equation}
Indeed $\sum_i a_i\lambda_i^2-1=\sum_i a_i(\lambda_i-1)^2+1-\sum_i a_i$, and the geometric errors still have power decay after multiplication by $1+L(T)\le CT^d$.

\subsection{Upper bound at and above criticality}
Take $s\ge d$. By Theorem~\ref{thm:period} choose a density-one configuration with cubic period $P\asymp P_0$ and $E_\infty\le b_s+O_{\rm pow}(1)$. Compress uniformly to density
\[
                \lambda=1+C_0(P_0/A+A/R)
\]
for a sufficiently large fixed $C_0$. Write $Y$ for the result, still of period comparable to $P_0$. By \eqref{per:scale}, $E_\infty(Y)\le b_s+O_{\rm pow}(1)$. We need no uniform spacing of the chosen periodic configuration itself.

In each $Q_i$ take an independent uniform translation of $Y$, keeping sites at distance at least one from the boundary and mapping them to the sphere by $\phi_i$. Write $n$ for the total count. For every realization
\begin{equation}\label{sp:n}
           N\le n\le N\big(1+C(P_0/A+A/R)\big).
\end{equation}
Indeed full period cells contain $\lambda$ times their volume in sites and cells meeting the boundary lie in a strip of width $O(P_0)$, costing at most $CNP_0/A$ in total uniformly for $\lambda\in[1,2]$. Apply \eqref{sp:charts} and the choice of $C_0$. We can finally delete any $n-N$ sites since every off-diagonal pair energy is nonnegative. Below take expectations of ordered-pair sums before deletion, always dividing by the target count $N$.

First take the off-diagonal part for $t\le T$. Within a block fix the first site and extend the second-site region to the full periodic configuration. By \eqref{sp:charts} some $a=1-CA/R>0$ gives $g_t(\phi_i(v)-\phi_i(w))\le a^{-d}g_{t/a}(v-w)$. Apply this comparison before extending the region. Translation averaging gives the periodic sum per unit volume. By \eqref{per:short} the total over blocks is therefore at most
\[
 \frac{\sum_i |Q_i|}{N}\,a^{-s}
        \left(E_\infty(Y)+\lambda^2 L(T/a)-\lambda J(T/a)\right)
             \le b_s+L(T)-J(T)+O_{\rm pow}(1),
\]
using $L(T)=O(1+\log T)$. For different blocks independent translations give pair intensity equal to the product of two bounded densities, with distance bounded below. If the first site has geodesic distance $v$ to its block boundary, a site in another block lies at distance at least $v$. Thus the second-site integral is at most $C\exp(-c(1+v^2)/t^2)$ by distance comparability and volume growth. The boundary strip estimate gives a mean bound $C(t/A)e^{-c/t^2}$ per site. Integrating with $t^\beta$ up to $T$ costs $O_{\rm pow}(1)$.

For $t\ge T$ include diagonal terms. To avoid further assumptions on spacing inside a period cell, fix all translations and a first site $x$. Fill all period cells meeting the retained regions and replace site counting in each cell by $\lambda$ times Lebesgue volume. On a single period cell the oscillation of $g_t(x-\phi_i(\cdot))$ is at most
\[
             C(P_0/t)t^{-d}e^{-c r^2/t^2},
\]
by the first derivative and $P_0\ll T$, with $r$ chord length to any site of the cell. Summing over cells costs at most $C(P_0/t)\min(1,(R/t)^d)$ by \eqref{sp:charts}, bounded overlap and the Gaussian area integral. Passing to area gives factor $1+O(P_0/A+A/R)$. Extra regions outside the original chart blocks lie in strips of width $CP_0$. Their Gaussian integral is at most $C(P_0/t)\min(1,(R/t)^d)$ for $T\le t\le A$ and $C(P_0/A)\min(1,(R/t)^d)$ for $t\ge A$. Indeed a ball of radius $T\le u\le A$ meets boundedly many charts with total strip area at most $CP_0u^{d-1}$ by bi-Lipschitz comparison and the flat faces. For $u\ge A$ the number of charts met is at most $C(\min(u,R)/A)^d$. Use the strip area per chart and sum for $u=t,2t,\ldots$ with Gaussian decay. Thus for each $x$ the full sum before deletion is at most
\[
           I(t/R)+C(P_0/T+P_0/A+A/R)\min(1,(R/t)^d).
\]
By \eqref{sp:n} the same bound holds after summing over first sites and dividing by $N$. Integrating against $t^\beta$ for $t\ge T$ gives error $O_{\rm pow}(1)$, with at most an extra $O(\log R)$ factor at $\beta=0$. Combining the parts and using $J(T)=1/s+O(T^{-s})$ yields
\[
      \frac{M_s(R)}{c_sN}\le
           b_s+\int_1^\infty t^\beta I(t/R)\frac{\dd t}t-\frac1s
                       +O_{\rm pow}(1),
\]
as required by \eqref{sp:cen}.

\subsection{Gluing by random weights for integrable kernels}
Let $0<s<d$, so $\beta>0$. In transition strips allow two or more periodic configurations and use equal-weight sampling with nonpositive pair correlations. This permits exact subtraction in expectation of the uniform background throughout the far field.

Take a smooth partition $\sum_i f_i=1$, $0\le f_i\le1$, with $f_i$ supported in the $CW$ neighborhood of block $i$, equal to one in the block farther than $CW$ from its boundary, and $|\nabla^j f_i|\le C_j W^{-j}$. For instance use width-$W$ cutoffs in linear face coordinates of the extended parameter charts, equal to one on the original block and zero slightly farther out. Divide by their sum, which is at least one, with uniformly bounded overlap. Put
\[
                 w_i(v)=J_i(v)f_i(\phi_i(v)).
\]
Extend by zero in Euclidean coordinates and let $A_i(z)=\int w_i(v)w_i(v+z)\dd v$. Then
\begin{equation}\label{sp:weights}
 \begin{gathered}
 0\le w_i\le 1+C A/R,\qquad
 \|\partial^j w_i\|_\infty\le C_j W^{-j},\qquad
 \sum_i\int w_i=N,\\
 \sum_i A_i(0)=N\big(1+O(W/A+A/R)\big),\qquad
 |\widehat w_i(\xi)|\le C_m A^d(1+W|\xi|)^{-m}.
 \end{gathered}
\end{equation}
The first estimate of the second line uses total transition volume $O(NW/A)$, the second integration by parts.

Choose a density-one periodic near-minimizer as above, now compressed to $\lambda=1+C_1 A/R$ with $C_1$ large enough for $\lambda-\sup_i\|w_i\|_\infty\ge A/R$. Again denote the result by $Y$ with period $P\asymp P_0$ and $E_\infty(Y)\le b_s+O_{\rm pow}(1)$. Take independent uniform translations in each chart and assign initial weight $w_i(v)/\lambda$ to each site $v$. For every choice of translations their total weight $n_*$ satisfies
\begin{equation}\label{sp:count}
             n_*/N=1+O_m(R^{-m})\qquad\text{for every fixed }m>0 .
\end{equation}
Indeed in each chart the zero frequency contributes $\int w_i$, the nonzero frequencies belong to $P^{-1}\Z^d\setminus\{0\}$ and the periodic coefficients have magnitude at most $\lambda$. By \eqref{sp:weights} nonzero terms sum to at most $C_k A^d(P/W)^k$ for arbitrarily large $k>d$. Sum over charts to prove \eqref{sp:count}.

Multiplying all weights by $N/n_*$ keeps them in $[0,1]$ and gives integer sum $N$. Conditional on translations, round randomly to zero or one preserving total and individual expectations without increasing the expected product of any two distinct entries. Indeed choose two fractional weights at each step, preserving their sum. Choose randomly between the endpoints of the allowed segment so conditional means stay unchanged. The product of the active entries is concave in one entry, so its conditional mean cannot increase. Other product means are preserved. At least one additional entry becomes integral at each step. Mapping by $\phi_i$ gives $N$ spherical sites with almost surely no interchart coincidences by independent continuous translations.

By kernel nonnegativity the expected energy is at most the original weighted off-diagonal expectation times $1+O_m(R^{-m})$. Consider the original weights first. Between different charts independence gives expected cross energy exactly the continuous energy of densities $f_i,f_j$ against area, using $s<d$ for integrability. Within each chart first compute in Euclidean distances. By translation averaging and \eqref{per:mell} the difference of the discrete expectation and continuous energy divided by $c_s$ equals
\begin{equation}\label{sp:cov}
 \int_0^\infty t^\beta
 \left[\lambda^{-2}
       \int g_t(z) A_i(z)\dd(\Gamma_Y-\lambda\delta_0)(z)
                          -\int g_t(z) A_i(z)\dd z\right]\frac{\dd t}t .
\end{equation}
For fixed $Y$ both terms are integrable. The first has no diagonal near zero and convergence at infinity follows from bounded support and $s>0$.

For $t\le T$ use
\[
    0\le A_i(z)\le A_i(0),\qquad
                  A_i(z)\ge A_i(0)-C A^d |z|/W ,
\]
by Cauchy--Schwarz and the first derivative bound respectively. By \eqref{per:short} this part is at most
\begin{equation}\label{sp:covshort}
 \lambda^{-2}A_i(0)
     \left(E_\infty(Y)-\lambda^2/\beta-\lambda J(T)\right)
                     +C A^d T^{\beta+1}/W ,
\end{equation}
using $L(T)-\int_0^T t^\beta\dd t/t=-1/\beta$.

For $t\ge T$ include the diagonal to bound the sum from above. By Fourier expansion the resulting bracket in \eqref{sp:cov} equals
\begin{equation}\label{sp:covfar}
 \lambda^{-2}\sum_{\xi\in P^{-1}\Z^d\setminus\{0\}}
      |b_\xi|^2\int_{\R^d}e^{-\pi t^2|\eta|^2}
                        |\widehat w_i(\eta-\xi)|^2\dd\eta .
\end{equation}
Indeed the periodic pair difference measure has coefficients $|b_\xi|^2$ and $A_i$ has Fourier transform $|\widehat w_i|^2$. The continuous term exactly cancels $\xi=0$. On $|\eta|\le|\xi|/2$ use rapid decay from \eqref{sp:weights}. Elsewhere extract $e^{-ct^2|\xi|^2}$ from half the Gaussian. Since $T/P,W/P$ grow as positive powers of $R$ and $|b_\xi|\le\lambda$, \eqref{sp:covfar} is at most $C_m A^{2d}t^{-d}R^{-m}$ for arbitrary $m$, integrable with $t^\beta$ up to infinity. By \eqref{sp:covshort}, \eqref{sp:covfar}, $J(T)=1/s+O(T^{-s})$ and \eqref{sp:weights}, the sum of \eqref{sp:cov} over all charts divided by $N$ is at most
\[
                     b_s-1/\beta-1/s+O_{\rm pow}(1).
\]

Convert the two within-chart energies back to the sphere separately. The continuous Euclidean energy is at most $CA^{d+\beta}$ per chart and the single-chart upper bound just proved gives the same for the expected off-diagonal discrete energy. By \eqref{sp:charts} the conversion errors summed and divided by $N$ are at most $C(A/R)A^\beta=O_{\rm pow}(1)$. Interchart expectations already use the spherical kernel. The relative error of \eqref{sp:count} is smaller than any power, hence negligible even times the full continuous energy per site $O(R^\beta)$. Finally
\[
     \frac{M_s(R)}{c_s N}
           \le m_s^0(R)/c_s+b_s-1/\beta-1/s+O_{\rm pow}(1),
\]
which proves the last remaining case of \eqref{sp:asym}.

\subsection{Transport and quadrature for global minimizers}
For a global minimizer the upper bound just proved and \eqref{sp:lower} with $L(T)\ge c>0$ give
\[
               \sum_i a_i(\lambda_i-1)^2=O_{\rm pow}(1).
\]
Rescale the blocks back to the unit sphere. The ratio of area probability $\sigma_i$ to $a_i$ is $1+O(A/R+T^2/A)$, while site mass is $a_i\lambda_i$. By Cauchy--Schwarz the sum of absolute differences over blocks is $O_{\rm pow}(1)$. Couple the common mass arbitrarily within each block and the remainder arbitrarily over the sphere. Since block diameter is $O(A/R)$ this gives mean distance at most $\epsilon=CR^{-c}$ for some $c>0$.

For the maximum distance write $\nu_0$ for the discrete probability and $S_t$ for the closed $t$-neighborhood of any nonempty node subset $S$. The coupling gives $\nu_0(S)\le\sigma(S_t)+\epsilon/t$. If $S_{2t}$ does not cover the unit sphere there is by continuity a point at distance $3t/2$ from $S$. Its radius-$t/4$ ball is in $S_{2t}\setminus S_t$, giving $\sigma(S_{2t})-\sigma(S_t)\ge c_d' t^d$ for $0<t\le1$. Take $t=C'\epsilon^{1/(d+1)}$ so every $S$ satisfies $\nu_0(S)\le\sigma(S_{2t})$. Partition the sphere into finitely many measurable cells according to membership in the radius-$2t$ node balls. Use cell masses and node demands as capacities in a bipartite network. The inequalities are exactly the supply conditions of max-flow min-cut, since total demand of each node subset is bounded by the mass of neighboring cells. The flow allocates cell mass to sites. Distribute proportionally within cells for a coupling of maximum distance at most $2t$. Embedding $H^\tau$ into $C^\delta$ on the unit sphere for $0<\delta<\min(1,\tau-d/2)$ gives \eqref{sp:trans}. This proves Theorem~\ref{thm:sphereper}.\hfill$\square$

\section{Negative exponents, logarithms and uniform periodic limits}\label{sec:signedperiod}
We extend Theorem~\ref{thm:period} to the parameters needed for positive powers of distance and logarithms, with uniformity in the parameter. Keep $d\ge2$, $E_T,m_s(T),b_s$ of \eqref{per:E} and $\beta=d-s$, for now without multiplying by $c_s$. For $s\le0$ the subtraction of self-interaction at the lower end and of the zero frequency at the upper end still gives convergence for distinct periodic sites.

\begin{thm}\label{thm:signedperiod}
For every compact interval $I\subset(-2,d)$ there exist $a,p,C>0$ such that for all $s\in I$, $T\ge2$,
\[
 0\le b_s-m_s(T)\le C T^{-p}.
\]
There is also a density-one configuration with cubic period of side $P\asymp T^{1+a}$ and $E_\infty\le b_s+CT^{-p}$. Constants are uniform over $s\in I$.
\end{thm}

With \eqref{per:total} alone the error from high frequencies entering low ones need not vanish at $s\le-1$. We use a larger period and a smooth window, round with small count error and finally use a small smooth flow to make the low-frequency background constant. This changes the whole configuration, requiring energy estimates up to the high-frequency end.

\subsection{Smooth window and folding into a period cell}
All constants are uniform on $I$. Set $\beta_0=\min_{s\in I}(d-s)>0$. Testing $\Z^d$ gives $b_s\le C_I$. Fix $a>0$ sufficiently small as specified below. It suffices to consider large $T$. For bounded $T$, use $\Z^d$ with cubic period $\lceil T^{1+a}\rceil$ and enlarge $C$. Take a density-one periodic $Y$ satisfying $E_T(Y)\le m_s(T)+T^{-1}$. The estimates \eqref{per:local} are uniform since they use only $1/2\le t\le1$. Take the center and orientation of a random cube as in Section~\ref{sec:period}, with side $B$ uniform on $[T^{1+a},2T^{1+a}]$. Call the cube $Q$. For a nonnegative radial smooth probability density $\eta$ supported in the unit ball put $\eta_T(x)=T^{-d}\eta(x/T)$ and form
\[
                   w={\bf1}_Q*\eta_T .
\]
Fold all sites of $Y$ with $w(y)>0$ and weight $w(y)$ onto the torus of fundamental cell $Q$. Write $Y^w$ for the resulting weighted periodic measure. Random side length and orientation exclude coincidences almost surely. Weights lie in $[0,1]$, equaling one inside farther than $T$ from the boundary. Only finitely many candidates are needed, including zero weights in the relevant region. Normalize periodic Fourier coefficients by $B^{-d}$ and write density $\lambda_w$, so $\mathbb E_{\rm tr}\lambda_w=1$.

For $t<1$ let $G_t^\circ(Y^w)$ be the pair sum with product weights, removing self-interaction of a candidate in the same copy and normalizing by $B^{-d}$. Then
\begin{equation}\label{sip:small}
             \E G_t^\circ(Y^w)\le G_t(Y)-t^{-d}+C T^{-a}.
\end{equation}
For each pair of original sites with difference $z$, reindex the sum over periodic copies after folding so that the displacements are $z-BOk$, $k\in\Z^d$. Folding translates the two sites by period vectors, so it only permutes this sum. For $k=0$ the coefficient is $B^{-d}\int w(y)w(y+z)\dd y\le1$. For $k\ne0$ this coefficient is supported in $|z|\le C_dB$ and at most
\[
                C_d B^{-1}(T+|z-BOk|),
\]
since in any nonzero component of $k$ the two support cubes of side $B+2T$ overlap in width at most $2T+|z-BOk|$. Multiply by $g_t(z-BOk)$ and argue as in \eqref{per:cross} using the density bound on $BOk$ and $\Gamma_Y(B_{CB})\le C'B^d$. This gives $O((T+t)/T^{1+a})$ with exponential decay for large $k$. Thus \eqref{sip:small} follows, with integrated error still $O(T^{-a})$ against $t^{\beta-1}$ up to one.

For $1\le t\le T$ let $D(t)=G_t(Y)-1$. Then for every fixed $K>d$,
\begin{equation}\label{sip:mid}
  \E\big(G_t(Y^w)-\lambda_w^2\big)
    \le D(t)+C_K(t/T^{1+a})\log(2T)
        \sum_{\xi\ne0}|b_\xi|^2(1+t|\xi|)^{-K}.
\end{equation}
Indeed each frequency in \eqref{per:sinc} gains a weight $|\widehat\eta(T(O^{-1}\xi-k/B))|^2$. Fix $\xi$ and set $u=BO^{-1}\xi$, $v=t/B$, $p_k=\prod_j\operatorname{sinc}^2(u_j-k_j)$. We have $\sum p_k=1$ by Parseval on the unit cube and $\sum_{|k-u|\ge l}p_k\le C_d/l$ for $l\ge1$ by the one-dimensional square tails and a union bound. In particular $\sum p_k\min(1,v|k-u|)\le Cv\log(2/v)$. For $|k-u|\le |u|/2$ the Gaussian difference satisfies
\[
           |e^{-\pi v^2|k|^2}-e^{-\pi v^2|u|^2}|
          \le C_K(1+v|u|)^{-K}\min(1,v|k-u|).
\]
Elsewhere the smooth window supplies $(1+v|u|)^{-K}$ since $T\ge t$. Use the global Lipschitz estimate for the Gaussian. Multiplying the Gaussian difference by the window factor gives the required upper estimate since the factor is at most one. The frequency $\xi=0$ contributes one only at $k=0$. Discarding the remaining $k=0$ terms gives \eqref{sip:mid}.

Take $K>d+\max_I\beta+2$. As in the dyadic estimate after \eqref{per:total},
\[
 \int_1^T t^{\beta-1}
      \sum_{\xi\ne0}|b_\xi|^2(1+t|\xi|)^{-K}\dd t\le C_I .
\]
For frequencies below one split according to $t|\xi|$, giving $C\sum_{2^j\le t}2^{-jK}D(t/2^j)$ plus $O(t^{-K})$. For the rest use \eqref{per:local}. After substitution use $\sum_j2^{j(\beta-K)}<\infty$. Thus the integrated error of \eqref{sip:mid} is $O(T^{-a}\log T)$. Taking $k=0$ in the same Fourier formula also gives
\begin{equation}\label{sip:mass}
           \E|\lambda_w-1|^2\le C T^{-\beta}.
\end{equation}
Indeed the variance is at most $C_K\sum_{\xi\ne0}|b_\xi|^2(1+T|\xi|)^{-K}$. Integrate the preceding estimate over $T/2\le t\le T$ and use monotonicity.

\subsection{Pairwise rounding}
Bisect $Q$ repeatedly in all directions to side in $[1,2)$. Starting in the smallest cells replace two fractional weights $p_1,p_2$ in each cell by $p_1+\delta,p_2-\delta$, choosing randomly between the endpoints of the interval keeping both in $[0,1]$ with conditional mean $\E(\delta\mid\mathrm{past})=0$. At least one becomes integral, and for any two distinct candidates the conditional expectation of the final product is at most the original product since choosing these two decreases the expected product by $\E\delta^2$. When at most one fractional weight remains in each cell move up one level. Round the last by a mean-preserving Bernoulli choice. The resulting unweighted configuration $Y'$ has density $\lambda'$ with $|\lambda'-\lambda_w|\le B^{-d}$.

For $t<1$ the expectation still satisfies \eqref{sip:small} except that the same candidate in distinct copies now has expected product equal to its original weight instead of the square. The extra integrated error is $O(e^{-cB^2})$ by $\E_{\rm tr}\lambda_w=1$ and Gaussian decay. For $1\le t\le T$ each pair rounding increases the conditional expectation of the energy with the zero mode removed by at most
\[
        C B^{-d}\E(\delta^2\mid\text{past})\,
                     t^{-d}\min(1,l^2/t^2),
\]
where $l$ is the current cell side. Indeed the Fourier coefficient change has magnitude at most $CB^{-d}|\delta|\min(1,l|k|/B)$. Sum with Gaussian weights, noting that cross terms have conditional mean zero. Use $l=B$ for the last single rounding. Fix $\max(0,-\min I)<\gamma<2$ with $\gamma<d$. Integrating against $t^{\beta-1}$ costs at most $C_I l^\gamma$ apart from the factor $CB^{-d}\E\delta^2$, by $\min(1,l^2/t^2)\le(l/t)^\gamma$.

The number of roundings per level is bounded by the initial fractional count, of expectation at most $CB^{d-1}T$ given $B$ since it lies in the boundary strip. Above the smallest level the number is also at most $C(B/l)^d$ since each child leaves only one. At the smallest level the first estimate suffices, as $T/B$ is small and $1\le l<2$. Thus the additional cost is bounded by
\[
       C\sum_{l\ \text{dyadic}} l^\gamma\min(T/B,l^{-d})
              \le C'(T/B)^{1-\gamma/d},
\]
splitting at $l=(B/T)^{1/d}$. This uses $s>-2$ and $d\ge2$. In summary for some $p_1>0$,
\begin{equation}\label{sip:chosen}
 \E E_T(Y')\le m_s(T)+C T^{-p_1},\qquad
                    \E|\lambda'-1|^2\le C T^{-\beta_0}.
\end{equation}
Chebyshev gives $|\lambda'-1|\le T^{-\beta_0/4}$ with probability $1-O(T^{-\beta_0/2})$. By nonnegativity choose a realization in this event satisfying $E_T(Y')\le m_s(T)+CT^{-p_2}$ for some $p_2>0$. Fix this realization.

\subsection{Energy under small smooth deformations}
On the torus of side $B$ the frequencies are $\xi\in B^{-1}\Z^d$. For a zero-mass real signed measure $q$ write $q_\xi$ for Fourier coefficients per volume. Introduce the nonnegative forms
\[
 \begin{aligned}
  \mathcal{E}_m(q)&=\sum_{\xi\ne0} m(\xi)|q_\xi|^2,\qquad
           m(\xi)=\int_1^\infty t^{\beta-1}e^{-\pi t^2|\xi|^2}\dd t,\\
  \mathcal{E}_w(q)&=\sum_{\xi\ne0} w_0(\xi)|q_\xi|^2,\qquad
           w_0(\xi)=|\xi|^{-\beta}(1+|\xi|^2)^{-k_0},
 \end{aligned}
\]
with integer $k_0>d+3$, writing $\mathcal E_{w_0}=\mathcal E_w$. For $p=m,w_0$ we have $|p|+|\xi||\nabla p|\le C w_0$. For $m$ substitute $u=t|\xi|$ and use the Gaussian tail and $\beta\ge\beta_0>0$. Suppose $q_\theta$ is transported by a smooth velocity field $U_\theta$. If after rescaling to the unit torus
\[
          \|B^{-1}U_\theta(B\,\cdot)\|_{C^k}\le\delta\le1
\]
then for sufficiently large fixed $k=k(d,I)$,
\begin{equation}\label{sip:flow}
     \left|\frac{\dd}{\dd\theta}\mathcal{E}_p(q_\theta)\right|
                               \le C\delta\,\mathcal{E}_w(q_\theta).
\end{equation}
Indeed $\partial_\theta q_\xi=-2\pi\ii\xi\cdot\sum_\eta U_{\xi-\eta}q_\eta$. Pairing and symmetrizing the real part bounds the absolute value by
\[
 C \sum_{\xi,\eta\ne0}|q_\xi q_\eta|\,|U_{\xi-\eta}|
                                  |\xi p(\xi)-\eta p(\eta)|.
\]
If the frequency difference is at most half the shorter length, the last factor is at most $C|\xi-\eta|\sqrt{w_0(\xi)w_0(\eta)}$ by the derivative bound. Otherwise both frequencies have length at most three times the difference and at least $B^{-1}$. Thus for some fixed $k_1$ the last factor is at most
\[
 C |\xi-\eta|(1+B|\xi-\eta|)^{k_1}\sqrt{w_0(\xi)w_0(\eta)} .
\]
One may take $k_1=\lceil\max_I\beta+2k_0\rceil+1$ by direct comparison of weight ratios. Apply Cauchy--Schwarz for each difference variable and use $|U_\zeta|\le C_k B\delta(1+B|\zeta|)^{-k}$ with $k>k_1+d+2$. For fixed torus and finite measures our choice of $k_0$ permits termwise differentiation, including atoms. Integrating first for $p=w_0$, then for $p=m$ over $0\le\theta\le1$, gives
\begin{equation}\label{sip:flow2}
              \mathcal{E}_m(q_1)\le \mathcal{E}_m(q_0)+C\delta\mathcal{E}_w(q_0).
\end{equation}
The auxiliary weight has a polynomial tail to avoid direct comparison of two exponentially small high-frequency weights.

\subsection{Removing low frequencies and normalizing}
Let $b'_\xi$ be the coefficients of the selected $Y'$. Put $A=\log(2T)$ and take the real function
\[
        f(x)=\sum_{0<|\xi|\le A/T} b'_\xi e^{2\pi\ii \xi\cdot x}.
\]
The part of $E_T(Y')\le C$ on $[T/(2A),T/A]$ gives $\sum_{0<|\xi|\le A/T}|b'_\xi|^2\le C(A/T)^\beta$. There are at most $C(BA/T)^d$ frequencies. On the unit torus,
\[
     \| f(B\,\cdot)\|_{C^{k+d+3}}\le
                    C(BA/T)^{k+2d+3}(A/T)^{\beta/2}.
\]
Fix $k$ as above and then choose $0<a<\beta_0/(8(k+2d+4))$ so the right side is $O(T^{-\beta_0/4})$.

On the original torus take
\[
   m_\theta=\lambda'+(1-\theta) f,\qquad
           U_\theta=(\nabla\Delta^{-1} f)/m_\theta,\qquad 0\le\theta\le1 ,
\]
with $\Delta=\operatorname{div}\nabla$ and mean-zero inverse. Since $\lambda'\to1$, the density is uniformly positive. On the unit torus Fourier summation or elliptic estimates bound the $C^k$ norm of $B^{-1}U_\theta(B\,\cdot)$ by $\delta=O(T^{-\beta_0/4})$. As $\partial_\theta m_\theta+\operatorname{div}(m_\theta U_\theta)=0$, the endpoint map $F$ sends $(\lambda'+f)\dd x$ to $\lambda'\dd x$. Lift this flow to all space for a bi-Lipschitz map commuting with period translations, with both Lipschitz constants $1+O(\delta)$ by the first variation equation.

Take $q_0=Y'-(\lambda'+f)\dd x$, identifying $Y'$ with its point measure. Then $q_1=F_*Y'-\lambda'\dd x$. The initial quadratic forms satisfy
\begin{equation}\label{sip:en0}
  \mathcal{E}_w(q_0)\le C,\qquad
  \mathcal{E}_m(q_0)\le
       \int_1^T t^{\beta-1}(G_t(Y')-(\lambda')^2)\,\dd t
                                                   +O(e^{-c A^2}) .
\end{equation}
For the first inequality use $\int_1^T t^{\beta-1}e^{-\pi t^2|\xi|^2}\dd t\ge c_I|\xi|^{-\beta}$ on $A/T<|\xi|\le1/2$ by restricting to $[1/(2|\xi|),1/|\xi|]$. At higher frequencies use $G_1(Y')\le C$ and the frequency count argument of \eqref{per:local}. For the second inequality the integral over $t>T$ at $|\xi|>A/T$ is bounded by $Ce^{-cA^2} w_0(\xi)$ by substituting $u=t|\xi|$ and splitting the Gaussian into three factors. Thus \eqref{sip:flow2} controls the entire final integral from one to infinity with a power-saving cost.

For $0<t<1$ distances under $F$ are at least the original ones times $b=1-C\delta$. Hence $g_t(F(x)-F(y))\le b^{-d}g_{t/b}(x-y)$ for each off-diagonal term. Substitution in the integral against $t^{\beta-1}$ costs at most $O(\delta)$ by $b^{\beta-d}=1+O(\delta)$, $E_T(Y')\le C$ and $G_t(Y')\le G_1(Y')\le C$ for $1\le t\le1/b$. In total
\[
              E_\infty(F_*Y')\le m_s(T)+C T^{-p}
\]
for some $p>0$. Dilate the sites of $F_*Y'$ by $(\lambda')^{1/d}$. By \eqref{per:scale}, whose integral form holds for all real $s$, and $|\lambda'-1|\le T^{-\beta_0/4}$, the resulting density-one configuration retains this bound after decreasing $p$ if needed. Since $m_s(T)\le b_s$ this proves Theorem~\ref{thm:signedperiod}.\hfill$\square$

\section{Uniform energy asymptotics on the integrable interval}\label{sec:negper}
For fixed $s$ with $-2<s<0$, Eriksson \cite[Theorem~1]{ErikssonNegative} gives a two-term expansion with a power-saving remainder for the maximum sum of $(-s)$th powers of distances on $S^d$. The second coefficient there is a periodic variational constant. In Theorem~\ref{thm:negper} we fix $d\ge2$ and a compact interval $K\subset(-2,d)$. All powers and bounds in this section are uniform for $s\in K$, which may cross zero. To keep constant terms continuous use
\[
 \Psi_s(r)=\frac{r^{-s}-1}{s},\qquad \Psi_0(r)=-\log r,\qquad
           a_s=\frac{\pi^{s/2}}{\Gamma(1+s/2)},\qquad \beta=d-s .
\]
Write $r_{ij}=|x_i-x_j|$. For $s\ne0$, $\Psi_s$ differs from $\Phi_s$ by a constant. Denote by $b_s$ the infinite-scale infimum in \eqref{per:E} and set
\begin{equation}\label{np:constant}
 C_{s,d}=a_s\left(b_s-\frac1{d-s}\right)+\frac{1-a_s}s,
 \qquad C_{0,d}=b_0-\frac1d-\frac{\log\pi+\gamma}{2},
\end{equation}
where $\gamma$ is Euler's constant and the second formula uses $a'_0=(\log\pi+\gamma)/2$.

\begin{thm}\label{thm:negper}
For some $p=p(d,K)>0$ on the enlarged sphere of area $N=\Omega_dR^d$,
\begin{equation}\label{np:main}
 \frac1N\min_X\sum_{i\ne j}\Psi_s(r_{ij})=
        \int_{S_R^d}\Psi_s(r(x,y))\,\dd A(y)+C_{s,d}+O_K(R^{-p}).
\end{equation}
In particular, writing $I_s=\iint_{S^d\times S^d}\Psi_s(|u-v|)\dd\sigma(u)\dd\sigma(v)$, on the unit sphere
\begin{equation}\label{np:unit}
 \begin{aligned}
 \min_X\sum_{i\ne j}\Psi_s(|u_i-u_j|)
     &= N^2 I_s-N\frac{R^s-1}s+N R^s C_{s,d}
                                      +O_K(NR^{s-p}),
 \end{aligned}
\end{equation}
with the middle quotient interpreted as $\log R$ at zero. For $s<0$, minimizing $\Psi_s$ is equivalent to maximizing the ordered-pair sum of $|u_i-u_j|^{-s}$.
\end{thm}
Here $b_s$ is variational over periodic configurations, with no assumption on optimal period shape in general dimension. Formula \eqref{np:unit} follows from $\Psi_s(r/R)=R^s\Psi_s(r)+(R^s-1)/s$.

\subsection{Required periodic bounds}
By Theorem~\ref{thm:signedperiod} there exist $p_0,C>0$ such that uniformly over $s\in K$, $t\ge2$,
\[
 m_s(t)\ge b_s-C t^{-p_0},\qquad
 \inf_{\substack{Y:\,\lambda=1\\\text{cubic period}\ \le C t^C}}
               E_\infty(Y)\le b_s+C t^{-p_0},
\]
using only the polynomial upper bound on period side in the second assertion. Testing $\Z^d$ in \eqref{per:E} gives a uniform upper bound on $b_s$. Write $O_{\rm pow}(1)$ for $O_K(R^{-c})$, $c=c(d,K)>0$, decreasing the exponent through finitely many estimates as needed.

\subsection{Centering through the logarithmic case}
Retain $G_t^R(X)$, $I(t/R)$ and $F^R(X)$, keeping the diagonal together with the continuous background for $t\ge1$,
\[
 F^R(X)=\int_0^1 t^\beta(G_t^R(X)-t^{-d})\frac{\dd t}t
          +\int_1^\infty t^\beta(G_t^R(X)-I(t/R))\frac{\dd t}t .
\]
For a fixed distinct configuration this is holomorphic on $-2<\Re s<d$. At infinity equal total masses and $|1-e^{-u}|\le u$ for $u\ge0$ imply
\begin{equation}\label{np:far}
      |G_t^R(X)-I(t/R)|\le C N R^2 t^{-d-2}.
\end{equation}
At zero there is exponential decay after diagonal removal. For positive exponents direct calculation using \eqref{sp:cen} and \eqref{per:mell} gives
\begin{equation}\label{np:identity}
 \begin{aligned}
 &\frac1N\sum_{i\ne j}\Psi_s(r_{ij})
                  -\int_{S_R^d}\Psi_s(r(x,y))\dd A(y)\\
 &\qquad=a_s\left(F^R(X)-\int_0^1t^\beta I(t/R)\frac{\dd t}t\right)
                                                  +\frac{1-a_s}s .
 \end{aligned}
\end{equation}
Taking the removable limit and continuing analytically proves this throughout the interval. For $s<0$ continuity extends the identity to coincidences as $t^{-s}\dd t/t$ is integrable at zero. The continuous integral $\int_0^1 t^\beta I(t/R)\dd t/t=1/\beta+O_K(R^{-2})$ and $a_s$ is uniformly positive and bounded, so we need only prove
\begin{equation}\label{np:aim}
                            \min_X F^R(X)=b_s+O_{\rm pow}(1).
\end{equation}

\subsection{Lower bound without parameter-uniform separation}
Now take
\[
 A=R^{1/(2(d+4))},\qquad W=A^{1/2},\qquad
                     T=A^{1/(8(d+4))},
\]
and use the parallelepipeds and charts of \eqref{sp:charts}. For any distinct configuration use the periodic extension before \eqref{sp:slo}, keeping $a_i=V_i/N$, $\lambda_i=n_i/V_i$. No density bounds are assumed, but both sum identities of \eqref{sp:mass} remain valid. Intercopy interactions per site are still smaller than every power since each cell contains at most $N$ sites, the closest gap is at least $cT^2$, and one sums a Gaussian tail over the remaining cell lattice distances. Explicitly for $t\le T$ the per-site bound $CNt^{-d}\exp(-cT^4/t^2)$ remains negligible upon integration against $t^\beta\dd t/t$. Thus \eqref{sp:slo} holds for the current parameters.

Keep the exact coefficient of $\lambda_i^2 L(T/a)$ to avoid multiplying it by a geometric error before controlling density. Write $q_s=1+s/d>0$. For $1/2\le\lambda\le2$, \eqref{per:scale} and the uniform periodic lower bound give
\[
 E_{T/a}(Y)\ge b_s\big(1+q_s(\lambda-1)\big)
                      -C(\lambda-1)^2-C T^{-p_0},
\]
by uniform second derivative bounds for $\lambda^{q_s}$ there. Outside this interval enlarge $C$ until the right side is nonpositive and use $E_{T/a}\ge0$. Thus for all $\lambda\ge0$, since $L(T/a)$ diverges uniformly,
\[
 \begin{aligned}
 E_{T/a}(Y)+L(T/a)\lambda^2
  &\ge b_s(1+q_s(\lambda-1))\\
  &\quad+ L(T/a)(1+2(\lambda-1))-C T^{-p_0}.
 \end{aligned}
\]
Return to \eqref{sp:slo} and sum in $i$. Using $\sum_i a_i\lambda_i=1$ and $\sum_i a_i=1+O(A/R+T^2/A)$ gives
\[
                  S_T^R(X)\ge b_s+L(T)-J(T)-O_{\rm pow}(1).
\]
Indeed $L(T)+J(T)\le C_K T^{d+2}$ and $|a-1|\le CA/R$, leaving power savings in every error. Gaussian positive definiteness makes the $t>T$ part nonnegative. Using $\int_1^T t^\beta I(t/R)\dd t/t=L(T)+O_K(T^{d+4}/R^2)$ gives the lower bound in \eqref{np:aim}, with coincidences for negative exponents handled by continuity.

\subsection{Smooth chart cutoffs and a finite far-field limit}
Use the smooth partition in the integrable upper bound of Section~\ref{sec:sphereper}. The functions $f_i,w_i,A_i$ still satisfy \eqref{sp:weights}. By Theorem~\ref{thm:signedperiod} choose a density-one periodic near-minimizer with cubic period $P\le T^{1/2}$ and $E_\infty\le b_s+O_{\rm pow}(1)$. Indeed take $t=T^{1/(4(C+1))}$ in the preceding periodic upper bound. Compress to $\lambda=1+C_1 A/R$ for fixed $C_1$ large enough to ensure $\lambda-\sup_i\|w_i\|_\infty\ge A/R$. Call the result $Y$ with period $P$. By \eqref{per:scale} still $E_\infty(Y)\le b_s+O_{\rm pow}(1)$ since $\lambda^{q_s}=1+O_K(A/R)$ and $B_s(\lambda)=O_K((\lambda-1)^2)$ uniformly near one by its integral formula.

In each chart take an independent uniform translation of $Y$, assigning weight $w_i(v)/\lambda$ to sites $v$ and mapping to the sphere via $\phi_i$. Write $\mu_0$ for this measure and $n_*$ for its mass. By the proof of \eqref{sp:count}, $n_*/N=1+O_m(R^{-m})$ for every $m>0$ uniformly in translations. Only $O(N)$ candidates have positive weight since each parameter support is in radius $CA$ and each period cell has exactly $\lambda P^d$ sites. Multiplication by $N/n_*$ keeps weights in $[0,1]$ with total $N$. Denote this measure by $\mu_1$.

Choose $U=R^M$ for fixed $M$ large enough that $M(2+\min K)>d+3$. For any nonnegative measure $\mu$ of total mass $N$, \eqref{np:far} holds with $G_t^R(X)$ replaced by $N^{-1}\iint g_t(x-y)\dd\mu(x)\dd\mu(y)$. Thus for the final sites the tail $t>U$ is $O_K(NR^2U^{-2-s})=O_{\rm pow}(1)$. On the finite interval write
\[
 \begin{aligned}
 G_t^R(\mu)&=N^{-1}\iint g_t(x-y)\dd\mu(x)\dd\mu(y),\\
 F_U(\mu)&=\int_0^1t^\beta G_t^{R,\ne}(\mu)\frac{\dd t}t
              +\int_1^U t^\beta(G_t^R(\mu)-I(t/R))\frac{\dd t}t ,
 \end{aligned}
\]
where superscript $\ne$ counts distinct candidates only with weights multiplied. Interchart coincidences almost surely do not occur. We first prove
\begin{equation}\label{np:w}
           \mathbb E F_U(\mu_0)\le b_s+O_{\rm pow}(1),\qquad
           \mathbb E F_U(\mu_1)\le b_s+O_{\rm pow}(1).
\end{equation}
Here $U$ need only be a fixed power. This avoids integrating to infinity separately in single charts with small mass errors.

The interchart expectations are continuous integrals by independence of translations and expected chart densities $f_i$. Subtracting $I(t/R)$ also for $0<t<1$ leaves only within-chart differences of discrete expectations and continuous integrals. We must then add back $\int_0^1t^\beta I(t/R)\dd t/t=1/\beta+O_K(R^{-2})$. First use Euclidean parameter distances within each chart. Put
\[
 \begin{aligned}
 \mathcal D_i(t)
   &=\lambda^{-2}\int g_t(z) A_i(z)
          \dd\big(\Gamma_Y-{\bf1}_{t<1}\lambda\delta_0\big)(z)
                          -\int g_t(z)A_i(z)\dd z ,
 \end{aligned}
\]
for the difference in chart $i$ before division by $N$. In contrast to \eqref{sp:cov}, keep the diagonal for $t\ge1$. For $t\le T$ use $0\le A_i(z)\le A_i(0)$ and $A_i(z)\ge A_i(0)-CA^d|z|/W$ to get
\[
  \int_0^T t^\beta\mathcal D_i(t)\frac{\dd t}t
    \le \frac{A_i(0)}{\lambda^2}\big(E_T(Y)-\lambda^2/\beta\big)
                      +C_K A^d T^{\beta+1}/W .
\]
Indeed split at one and apply \eqref{per:E}. The continuous integral subtracted in the first part gives $-\lambda^2/\beta$ in parentheses. The final error gives a power saving after summing by \eqref{sp:weights} and dividing by $N$.

For $T<t\le U$ the difference $\mathcal D_i(t)$ equals \eqref{sp:covfar}, so is bounded by $C_k A^{2d}t^{-d}R^{-k}$ for arbitrary $k$ since $\min(T/P,W/P)$ exceeds a positive power of $R$ and the dual sum still runs over $P^{-1}\Z^d$. For $s\le0$ one cannot integrate $t^{-s}\dd t/t$ up to infinity here. Integrating to $U$ costs only $O_K(U^2)$, absorbed by increasing $k$.

Check the error of restoring spherical chord lengths within each chart. By \eqref{sp:charts} and Gaussian derivative bounds the kernel difference for $0<t<1$ is at most $C(A/R)g_{2t}(z)$. The discrete part then counts distinct points only. By the small-time integral in \eqref{per:E} and $G_1(Y)\le C$, the integrated error per chart is at most $C_K(A/R)A^d$. The bound on $G_1$ again follows from integration over $1/2\le t\le1$ since $\lambda$ is bounded. The continuous part satisfies the same bound. For $t\ge1$ use
\[
 \big|g_t(\phi_i(v)-\phi_i(w))-g_t(v-w)\big|
                    \le C(A/R) A^2 t^{-d-2} ,
\]
by direct comparison of squared distances, which differ by at most $C(A/R)A^2$. Both candidate count and volume per chart are $O(A^d)$ and $\int_1^\infty t^{-s-2}\dd t/t$ is uniformly bounded. Thus total geometric error divided by $N$ is at most $C_K(A/R)(1+A^{d+2})=O_{\rm pow}(1)$. These estimates justify interchanging expectation and integration separately for the small-time terms, applying Tonelli first to each nonnegative term. Use $\sum_i A_i(0)=N(1+O(W/A+A/R))$ and add back $1/\beta$ to prove the first estimate of \eqref{np:w}. The expected integral of positive terms in $F_U$ before background subtraction is at most $C_K(1+U^{d+2})$ since $I$ is bounded. By \eqref{sp:count} replacing $\mu_0$ by $\mu_1$ multiplies these terms by $1+O_m(R^{-m})$. Take $m$ large to get the second estimate.

\subsection{Local pairwise rounding with fixed total count}
We must round the weights of $\mu_1$ to zero or one. Controlling distinct pairs by nonpositive correlations alone would still allow a diagonal increase in the far field. We control this by pairing distance. For initial weights $p_j$ before rounding, every translation satisfies
\begin{equation}\label{np:var}
                    \sum_j p_j(1-p_j)\le C N W/A .
\end{equation}
Indeed farther than $CW$ from block boundaries the positive weights are $1+O(A/R)+O_m(R^{-m})$. The other candidates number $O(NW/A)$ by boundary strip volume, enlarging the strips by $CP$ and using exact counts in period cells.

Enclose the dilated sphere in an ambient cube. Work from fine to coarse in nested dyadic cubes of sides one through $O(R)$, ending with a single cube. Assign candidates by a half-open convention. Within each cell pair fractional weights until at most one remains. For a pair $(p_i,p_j)$ use random increments $(z,-z)$ from the endpoints of the segment allowed by $[0,1]$, with probabilities giving conditional mean zero. Write $v=\mathbb E(z^2\mid\text{previous steps})$. Each step makes at least one more weight integral, and the integer total ensures completion at the top level. The conditional expectation of $\sum_jp_j(1-p_j)$ decreases by $2v$, bounding the sum of expected variances by \eqref{np:var}.

At side $u\ge2$ the total number of steps is at most $CNu^{-d}$ since each child contributes at most one fractional weight. Indeed $O((R/u)^d)$ cubes meet the sphere, by covering it with that many balls of radius $u$ each meeting boundedly many ambient cubes at this level. At side one there are $O(N)$ steps. Thus at each level $\mathbb E\sum v\le CN\min(W/A,u^{-d})$.

For $t<1$ the off-diagonal part has nonincreasing conditional expectation since only the active pair product decreases in expectation, by $v$. For $t\ge1$ with chord distance $r$ between active sites, the conditional expected sum including the diagonal increases by exactly
\[
       \frac{2v}{N}\left(g_t(0)-g_t(r)\right)
                  \le \frac{C v}{N}t^{-d}\min(1,r^2/t^2).
\]
In the same cell $r\le Cu$. Fix $\max(0,-\min K)<\rho<2$. Then
\[
       \int_1^U t^{-s}\min(1,r^2/t^2)\frac{\dd t}t
                         \le C_K u^\rho ,
\]
since $\min(1,r^2/t^2)\le(r/t)^\rho$. Thus the expected increase in $F_U$ for the final unweighted configuration $X$ is bounded by
\[
     C_K\sum_{u\ \text{dyadic}} u^\rho\min(W/A,u^{-d})
       \le C_K (W/A)^{1-\rho/d}=O_{\rm pow}(1),
\]
splitting at $u=(A/W)^{1/d}$ and using $\rho<2\le d$. By \eqref{np:w} and \eqref{np:far}, $\mathbb E F^R(X)\le b_s+O_{\rm pow}(1)$. Choose a realization no larger than this upper bound to prove \eqref{np:aim} and Theorem~\ref{thm:negper}.\hfill$\square$

Uniformity implies continuity of $s\mapsto b_s$ on $(-2,d)$. Indeed at fixed $N$ the shifted minimum $\min_X\sum_{i\ne j}\Psi_s(r_{ij})$ is continuous. For the upper limit use a fixed distinct near-minimizer and for the lower limit compactness and lower limits for each pair. As distance tends to zero the kernel diverges to positive infinity at nonnegative exponents, including the joint limit $s\to0$ by first truncating $\Psi_s(r)=\int_r^1 u^{-s-1}\dd u$ at a fixed positive lower endpoint. At negative exponents use the continuous diagonal extension. The single-source area integral is continuous by local uniform integrability. By \eqref{np:main} the constant $C_{s,d}$ is a uniform limit of continuous differences on compact sets. Apply \eqref{np:constant}.

\section{Variation of the constants and the critical transition}\label{sec:reg}
We connect the coefficients across the three regimes. Count ordered pairs for the original power energies, maximizing at $s<0$ and minimizing at $s>0$. First study $b_s$ of \eqref{per:E} without its gamma factor.

\begin{thm}\label{thm:reg}
On $-2<s<\infty$ the function $s\mapsto b_s$ is locally semiconcave. More precisely, on any compact subinterval there exist uniform $r,C>0$ such that for each $s$ some $H_s(z)$ holomorphic and bounded by $C$ on $|z-s|<r$ satisfies
\[
                   b_s=H_s(s),\qquad b_v\le H_s(v)
                           \quad(v\in\R,\ |v-s|<r).
\]
In particular $b_s$ is locally Lipschitz, has both one-sided derivatives and is differentiable except at most countably many points.
\end{thm}
We first prove uniform estimates and then explain why the holomorphic majorants retain equality at the center.

\subsection{Large-time tails of periodic near-minimizers}
On any compact subinterval there is a uniform $p>0$ such that $b_s-m_s(T)\le CT^{-p}$ and $b_s$ can be approached by configurations of cubic period side tending to infinity. Below $d$ use Theorem~\ref{thm:signedperiod}. On compact subintervals above $d$ use uniformity of \eqref{per:hyp}. For $|s-d|\le1/4$ use on both sides the argument without a gap, $P=B$. In the proof of Lemma~\ref{lem:percross} we still have $w_B(z)\le |z-BOk|/B$. With $P=B$ we keep the error $Ct/T$ for both signs of $\beta$, dropping the exponential factor in \eqref{per:cross}. Its integral against $t^{\beta-1}$ over $(0,1)$ is at most $4C/(3T)$ since $\beta\ge-1/4$. The spectral estimate \eqref{per:spec} is independent of the sign of $\beta$, and from \eqref{per:total} to \eqref{per:gron} one needs only a positive lower bound for $s$, bounded $\beta$ and $1+s/d\ge1$. Thus the same proof applies uniformly and we may choose a cubic period of side $\asymp T$ and energy at most $b_s+CT^{-p}$.

Fix $s$ and let $Y_n$ be these density-one cubic periodic near-minimizers with side $P_n\to\infty$. When using the separation argument below on a compact subinterval of $(d-2,\infty)$, minimize $E_\infty$ at each fixed $P_n$ and site count before extracting the subsequence. This can only decrease the excess over $b_s$. Set $G_{n,t}=G_t(Y_n)$ and $\delta_n=E_\infty(Y_n)-b_s\to0$. Then
\begin{equation}\label{reg:large}
           \int_T^\infty t^{\beta-1}(G_{n,t}-1)\,\dd t
                              \le C T^{-p}+\delta_n.
\end{equation}
For $0<c\le t\le C'$ the $G_{n,t}$ are uniformly bounded and equicontinuous by \eqref{per:local} and Gaussian derivative bounds. Pass to a subsequence converging locally uniformly to $G(t)$. Write $D_-(t)=G(t)-t^{-d}$ and $D_+(t)=G(t)-1$, both nonnegative.

\subsection{Small-time tails by independent perturbations}
First work on any compact interval $I\subset(-2,d)$. Put
\[
       S_n(u)=\int_0^u t^{\beta-1}(G_{n,t}-t^{-d})\,\dd t,\qquad 0<u\le1 .
\]
Translate each representative in the period cell independently by a Gaussian displacement so the difference of any two distinct representatives' displacements has density $g_h$, and copy periodically. Denote the result by $Y'_n$. Let $v=(t^2+h^2)^{1/2}$, $0<h<1/16$. For $t\le1$,
\begin{equation}\label{reg:jitter}
 \E\big(G_t(Y'_n)-t^{-d}\big)
       \le G_{n,v}-v^{-d}+C h^2 .
\end{equation}
Different representatives give Gaussian convolution. Only nonzero periodic copies of the same representative require adding $\sum_{k\ne0}(g_t(P_n k)-g_v(P_n k))$. Differentiating in squared time up to two and taking $P_n\ge1$ bounds this in absolute value by $Ch^2$ by exponential decay. For $t\ge1$ periodic Fourier expansion and independence give
\begin{align*}
 \E(G_t(Y'_n)-1)
   &=G_{n,v}-1+P_n^{-d}\sum_{k\ne0}
      \big(1-e^{-\pi h^2|k/P_n|^2}\big)e^{-\pi t^2|k/P_n|^2}\\
   &\le G_{n,t}-1+C h^2 t^{-d-2}.
\end{align*}
using lattice annuli for $t\le P_n$ and exponential decay for $t>P_n$. The additional term is integrable against $t^{\beta-1}$ precisely because $s>-2$.

Since $E_\infty(Y'_n)\ge b_s$, substituting gives
\begin{equation}\label{reg:short}
  S_n(h)\le\delta_n+C h^2+
          C\int_h^1 (h/v)^2\,\dd S_n(v).
\end{equation}
To detail the substitution, for $t\le h$ we have $h\le v\le\sqrt2 h$ and pointwise Gaussian comparison gives $G_{n,v}-v^{-d}\le C(G_{n,w}-w^{-d})$ for every $2h\le w\le3h$. Thus this part contributes at most $C(S_n(3h)-S_n(2h))$, absorbed on the right. On the rest $t\ge h$ substitute $v$, with $t^{\beta-1}\dd t=v^{\beta-1}(1-h^2/v^2)^{(\beta-2)/2}\dd v$ and parenthetical factor at most $1+Ch^2/v^2$. The part beyond one is $O(h^2)$ by $G_{n,1}\le C$. Cancel $S_n(1)$ and retain $S_n(h)$ from the lower limit $\sqrt2 h$ to get \eqref{reg:short}.

Integrate by parts on the right of \eqref{reg:short}, enlarging $C$ if needed, to obtain
\[
        (1+C)S_n(h)\le \delta_n+C' h^2+
                             2C h^2\int_h^1 S_n(v)v^{-3}\,\dd v .
\]
Thus for some fixed $p'>0$, $S_n(h)\le C''(\delta_n+h^{p'})$. Indeed choose $0<p'<2/(1+C)$. Substituting $A(\delta_n+h^{p'})$ on the right gives coefficients at most $AC$ and $2AC/(2-p')$, both strictly below $A(1+C)$. Take $A$ large to absorb the remaining terms. Formally insert the maximum of $S_n(h)/(\delta_n+h^{p'})$ on any $[h_0,1]$, using bounded total integral first for $h\ge1/16$. The bound is independent of $n$.

\subsection{Small-time tails by uniform separation across criticality}
On compact positive exponent intervals with $s>d-2$ use the fixed-period minimizers chosen above. These exist because the small-time off-diagonal integral diverges on collisions and the remaining terms are lower semicontinuous. We prove uniform positive separation for these density-one minimizers. Write $P=P_n$ and put
\[
 W(x,t)=c_s\int_0^\infty
 u^{\beta-1}\left[e^{-\pi t^2/u^2}
                  \sum_{y\in Y_n}g_u(x-y)-{\bf1}_{u\ge1}\right]\dd u,
\]
with $c_s=2\pi^{s/2}/\Gamma(s/2)$, $t>0$. Convergence at infinity follows from periodic Fourier expansion and $\beta<2$, at zero from exponential decay. Away from sites $W(x,0)$ is defined. At a site remove its own singular term before taking $t\downarrow0$. For $x\notin Y_n$ single-point comparison gives
\begin{equation}\label{reg:move}
                 W(x,0)\ge p_*-C,\qquad
    p_*=\max_{z\in Y_n}\lim_{t\downarrow0}(W(z,t)-t^{-s}) .
\end{equation}
Indeed moving one representative requires deleting its entire family of periodic copies, whose mutual interactions are independent of position. Renormalize the deleted-family potential at all positions with the same constant background, subtracting density $1-P^{-d}$ at large times. The potential of the removed family at $x$ minus its value at the original representative after self removal is at least $-CP^{-s}$. Dividing lengths by $P$ writes this difference as $P^{-s}$ times the corresponding difference for a unit cubic period. In unit period use nonnegativity and the exponential tail of other copies at the origin for $u\le1$, and Fourier exponential decay for $u\ge1$. This proves \eqref{reg:move}. The comparison follows from $E_\infty$ by isolating the two sets of ordered interactions involving this representative, or by first comparing on a finite time interval and taking limits.

For $t>0$,
\[
 (\Delta_x+\partial_t^2+(1-\beta)t^{-1}\partial_t)W=0,\qquad
    -\partial_t W=s t\sum_{y\in Y_n}(|x-y|^2+t^2)^{-s/2-1}.
\]
The second sum converges absolutely since $s+2>d$. For the first identity differentiate the Gaussian integral. With $A(u)=e^{-\pi t^2/u^2}\sum_y g_u(x-y)$,
\[
 u^{\beta-1}(\Delta_x+\partial_t^2+(1-\beta)t^{-1}\partial_t) A(u)
                        =2\pi\partial_u(u^{\beta-2} A(u)).
\]
Both boundary terms vanish. For $m(t)=\min_x W(x,t)$ we have $(t^{1-\beta}m')'\le0$ in the sense of distributions. Indeed change variables by $\dd z/\dd t=t^{\beta-1}$. The affine interpolant in $z$ of the minima on two positive-height sections solves the same cylinder equation, hence by the minimum principle lies below $W$ throughout. This is concavity of $m$ in $z$.

As $t\to\infty$, for each fixed period $-t^{1-\beta}\partial_t W$ converges uniformly to the finite positive constant from the constant mode alone,
\[
        2\pi c_s\int_0^\infty v^{\beta-3}e^{-\pi/v^2}\dd v ,
\]
by $u=tv$, periodic Fourier expansion and dominated convergence with bound $C_n(1+u^{-d})$ for the fixed periodic set. In the coordinate $z$ the derivative $\partial_z W$ is therefore bounded below by $-C$ for all sufficiently large $t$, uniformly in $x$. The threshold may depend on $n$, but $C$ is uniform on the compact exponent interval. The same lower bound holds for the slopes of secants of $m$ between two such heights, and concavity gives $m'_+(z)\ge-C$ at every earlier height. At a minimizer $x$, the function $W(x,\cdot)$ touches $m$ from above, so $\partial_z W(x,t)\ge m'_+(z)$. Thus $st^2\sum_y(|x-y|^2+t^2)^{-s/2-1}\le Ct^\beta$ with $C$ uniform on the compact exponent interval. For sufficiently small fixed $t=t_0$ this excludes sources at distance $\le t_0$. Thus $W(x,0)-W(x,t_0)\le Ct_0^\beta$ by the termwise difference bound and absolute convergence. By \eqref{reg:move}, $W(z,t_0)\ge p_*-C'$ at every node $z$. Hence
\[
  \sum_{y\ne z}\big(|z-y|^{-s}-(|z-y|^2+t_0^2)^{-s/2}\big)
                          \le t_0^{-s}+C' .
\]
Each term is nonnegative, proving the required uniform separation. The small-time tail $S_n(h)$ is therefore exponentially small.

\subsection{Analytic majorants}
By the two small-time arguments and \eqref{reg:large}, for some $p>0$ uniform on each fixed compact interval the limiting profile satisfies
\[
 \int_0^h t^{d-s-1}D_-(t)\dd t\le Ch^p,\qquad
 \int_T^\infty t^{d-s-1}D_+(t)\dd t\le C T^{-p},
\]
for $0<h\le1\le T$. Indeed use one compact interval below $d$ and one above $d-2$ to cover the given interval. Thus
\[
 H_s(z)=\int_0^1 t^{d-z-1}D_-(t)\dd t+
                          \int_1^\infty t^{d-z-1}D_+(t)\dd t
\]
is holomorphic and uniformly bounded in $|z-s|<p/2$ by dyadic summation. Before taking limits the tail estimates have only an additional $O(\delta_n)$ term, so neither end loses mass and $H_s(s)=b_s$.

To prove $H_s(v)\ge b_v$ fix $v$ in a sufficiently small real neighborhood. If we used uniformly separated periodic configurations, for any fixed $T$ pass directly to the limit on $(0,T)$ using separation. Thus $H_s(v)\ge m_v(T)$, and let $T\to\infty$. If instead we used small-time perturbations, keep $v<d$ in the neighborhood. For each $T>1$ use $Y'_n$ above at exponent $v$, so $m_v(T)\le\E E_T^{(v)}(Y'_n)$. Letting $n\to\infty$ at fixed $h>0$ in \eqref{reg:jitter} and the following display yields
\[
  m_v(T)\le \int_0^1 t^{d-v-1}D_-\big(\sqrt{t^2+h^2}\big)\dd t
                 +\int_1^T t^{d-v-1}D_+(t)\dd t+C h^2 .
\]
The uniform bound on $G_{n,u}$ for $u\in[h,2]$ justifies this limit. As $h\to0$ the first integral tends to $\int_0^1t^{d-v-1}D_-(t)\dd t$. For $t\le h$ use the average comparison over $[2h,3h]$ before \eqref{reg:short} to get a vanishing contribution. Elsewhere substitute and apply dominated convergence since $t/\sqrt{t^2+h^2}\ge1/\sqrt2$. The Gaussian comparison passes pointwise to the limiting profile. Letting $T\to\infty$ proves the claim.

Cauchy estimates give uniform bounds on first and second derivatives of the real analytic majorants on smaller neighborhoods. Comparing at two points in both orders gives the Lipschitz bound, and $b_{s+h}+b_{s-h}-2b_s\le Ch^2$. Subtracting an appropriate quadratic gives a continuous midpoint-concave function, hence a concave function. Its one-sided derivatives exist and by monotonicity differ at most at countably many points. This proves Theorem~\ref{thm:reg}.\hfill$\square$

\subsection{The pole and two-sided coefficient limits}
Write $\mathcal C(s)$ for the coefficient of the original power kernel in the normalization of Brauchart, Hardin and Saff \cite[Conjecture~3]{BHS}. We reserve $C_{s,d}$ in \eqref{np:constant} for the shifted kernel $\Psi_s$. By \eqref{sp:asym} and \eqref{np:unit},
\begin{equation}\label{reg:C}
      \mathcal C(s)=c_s\left(b_s+\frac1{s-d}-\frac1s\right),
      \qquad c_s=\frac{s\pi^{s/2}}{\Gamma(1+s/2)}
                           \qquad (s\ne 0,d) .
\end{equation}
For $-2<s<d$, $s\ne0$, the term following $V_s(S^d)N^2$ is $\mathcal C(s)NR^s$. For $s>d$, the leading term is $\mathcal C(s)NR^s$. For $d<s<d+2$, the leading term alone implies \cite[(25)]{BHS} because $N^2=o(NR^s)$. An $o(NR^s)$ error leaves the coefficient of $N^2$ undetermined.

At zero, by Theorem~\ref{thm:reg},
\[
 \mathcal C(s)=-1+s\left(b_0-\frac1d-\frac{\log\pi+\gamma}{2}\right)+O(s^2).
\]
Thus $\mathcal C$ extends differentiably to zero with $\mathcal C(0)=-1$. The coefficient of the linear term for logarithmic energy is $\mathcal C'(0)+d^{-1}\log\Omega_d$. This proves the derivative relation anticipated in \cite[p.~14, after Conjecture 4]{BHS} for the periodic variational coefficient in every dimension $d\ge2$.

Near $s=d$ put $\omega=\Omega_{d-1}=c_d$. Then
\begin{equation}\label{reg:finite}
 \mathcal C(s)=\frac{\omega}{s-d}
         +\omega(b_d-1/d)+c_d'+O(|s-d|),
\end{equation}
where $c_d'$ is the derivative in $s$ at $s=d$. With the Gaussian integral $I$ of Section~\ref{sec:sphereper}, set
\[
      B(\beta)=\int_0^\infty u^{\beta-1}
                     \big(I(u)-{\bf1}_{u\le1}\big)\dd u .
\]
By its endpoint estimates this is holomorphic on $-2<\Re\beta<d$ with $B(0)=C_d^0$. For $0<s<d$,
\[
      \Omega_d V_s(S^d)= c_s\big(1/(d-s)+B(d-s)\big)
\]
where $V_s$ denotes the continuous energy of uniform probability on the unit sphere. This also gives meromorphic continuation through $s=d$. Thus both one-sided limits give
\begin{equation}\label{reg:BHS}
 \lim_{s\to d}\left(V_s(S^d)+\frac{\mathcal C(s)}{\Omega_d^{s/d}}\right)
      =\frac{\omega}{\Omega_d}
          \left(C_d^0+b_d-\frac{1+\log\Omega_d}{d}\right).
\end{equation}
The right side is precisely the critical $N^2$ coefficient of Theorem~\ref{thm:sphereper}. This proves the coefficient limit in \cite[Conjecture~5]{BHS}. Theorem~\ref{thm:sphereper} bounds the remainder on the unit sphere by $O(N^{2-p/d})$. The conjecture asks for $O(1)$.

\subsection{An exponent varying with the point count}
For $s_N\to d$, Eriksson \cite[equation~(2) and Theorem~2]{ErikssonCritical} obtains the leading transition on a class of rectifiable sets including the unit sphere. On the unit sphere the critical leading term is multiplied by $F(t)=(e^t-1)/t$ with $t=(s_N-d)\log N/d$ and $F(0)=1$. In the window $s=d-z/\log R$ with $z$ bounded we have $t=-z+o(1)$. Rescaling to $S_R^d$ contributes $R^{d-s}=e^z$ relative to the critical case, so the multiplier becomes $e^z F(-z)=F(z)$ in the limit. Theorem~\ref{thm:crosscrit} keeps the constant term on the dilated sphere and gives a uniform power-saving remainder in \eqref{reg:window}.

\begin{thm}\label{thm:crosscrit}
Fix $d\ge2$. There exist $\epsilon,p>0$ such that uniformly for $|s-d|\le\epsilon$ and $\beta=d-s$ we have the ordered-pair formula
\begin{equation}\label{reg:window}
 \frac{M_s(R)}{c_s N}
       =b_s-\frac1s+\frac{R^\beta-1}{\beta}
                           +R^\beta B(\beta)+O(R^{-p}),
\end{equation}
with the middle quotient taken as $\log R$ at zero. In particular for $s=d-z/\log R$ with bounded real $z$, the right side equals
\[
        (\log R)\frac{e^z-1}{z}+ b_d-\frac1d+e^z C_d^0
                                     +O((\log R)^{-1}) .
\]
Here $(e^z-1)/z$ has value $1$ at $z=0$ by continuity. For some $\epsilon'>0$ and $d<s\le d+\epsilon'$ the unit-sphere energy has expansion
\[
           \min_X\sum_{i\ne j}|u_i-u_j|^{-s}
           =\mathcal C(s)N R^s + V_s(S^d)N^2+o(N^2)
\]
where $V_s$ denotes meromorphic continuation. The error is uniform on this half-open interval, with the first two terms combined near $d$.
\end{thm}
\begin{proof}
Use \eqref{sp:scales} with $\epsilon\le1/4$ initially. Uniform periodic approximation was proved at the start of this section. Use the lower bound argument without separation after \eqref{np:aim}, which up to \eqref{sp:slo} uses only bounded $s$ and applies on both sides. For each local density $\lambda$, writing $q=1+s/d>1$,
\[
      E_{T/a}(Y)\ge (b_s-C T^{-p_0})_+
                                   \big(1+q(\lambda-1)\big).
\]
If the parenthesis is nonpositive use nonnegativity. Otherwise $\lambda\ge1-1/q$ has a uniform positive lower bound and we use \eqref{per:scale}, the uniform periodic lower bound and convexity of $\lambda^q$. Also use $\lambda^2\ge1+2(\lambda-1)$ and retain $L(T/a)$ before summing in $i$, so no divergence of that factor is needed. By the two sum identities of \eqref{sp:mass} and $L(T)+J(T)\le CT^d$ we obtain $\min F^R\ge b_s-O_{\rm pow}(1)$.

For the upper bound use the construction with gaps in Section~\ref{sec:sphereper} on both sides, $P_0=T^{1/2}$, with period $\asymp P_0$. Since $s>0$, deleting points does not increase the original energy. Up to $T$ replace $L(T)=O(1+\log T)$ by $O(T^{1/4}(1+\log T))$ in the earlier proof. The short-range interblock error is at most $CT^{5/4}/A$. For $t\ge T$ the earlier far-field error is at most
\[
     C(P_0/T+P_0/A+A/R) R^\epsilon(1+\log R),
\]
by integrating $t^\beta\min(1,(R/t)^d)\dd t/t$. By \eqref{sp:scales} take $\epsilon>0$ below both $(\log T)/(4\log R)$ and $1/4$ for a uniform power saving. Thus $\min F^R=b_s+O(R^{-p})$.

Finally in \eqref{sp:cen} use $I(u)-1=O(u^2)$ to get
\[
 \int_1^\infty t^\beta I(t/R)\frac{\dd t}t
      =\frac{R^\beta-1}{\beta}+R^\beta B(\beta)+O(R^{-2}).
\]
This gives \eqref{reg:window}. The second formula uses Theorem~\ref{thm:reg} and analyticity of $B$. Multiply \eqref{reg:window} by $c_sNR^s$. For $0<s-d\le\epsilon'<\min(p,\epsilon)$ the error divided by $N^2$ is at most $CR^{\epsilon'-p}$, proving the last assertion.
\end{proof}

\section*{Acknowledgements}

This work was partially supported by the Fundamental and Interdisciplinary Disciplines Breakthrough Plan of the Ministry of Education of China (No.\ JYB2025XDXM118) and the National Natural Science Foundation of China under Grant Nos.\ 92464301 and U25A6023.

The authors used AI tools for exploratory discussions and assistance with the Lean~4 formalization. They used OpenAI Codex to edit the English manuscript, search the literature, compare theorem statements, organize the Lean sources and run the verification checks.

\clearpage
\appendix
\section{The formal development}\label{app:lean}

\subsection*{From single-point comparison to the two radii}
In \path{C27Core.lean} a configuration is a map from the $N$ labels to $\R^{d+1}$. The predicate \path{C27.Admissible} requires norm $R$ and, when $s\ge0$, injectivity. The predicate \path{C27.Stable} adds $D\ge0$ and \eqref{eq:one} at all positions with finite comparison potential. For $s<0$ this includes positions occupied by other labels. For $s\ge0$ the omitted comparisons hold automatically in the extended reals. The formulation in \path{Riesz.lean} makes this explicit by using $\R\cup\{+\infty\}$ for the comparison value.

The theorem \path{C27.sharp_unit} chooses $c,C>0$ before quantifying over $N$ and $X$. With $a=N^{-1/d}$ it proves four assertions. Every pair of distinct labels is at distance at least $ca$, some such pair is at distance at most $Ca$, every point of the sphere is within $Ca$ of a site, and some point is farther than $ca$ from all sites. The area normalization in \path{C27.all_area} allows any fixed $\omega>0$ with $N=\omega R^d$. Taking $\omega=\Omega_d$ gives the normalization of Section~\ref{sec:all}.

\subsection*{Correspondence of statements}
The table links to the principal declarations in the namespace \path{C27}. Several statements combine multiple estimates. In Theorem~\ref{thm:sharpD}, for example, the upper bound holds for each configuration and the lower bound is witnessed by a configuration for each sufficiently large size. The witness may depend on the quantity being tested. The cap construction also allows the witness to depend on the scale. The repository provides a more detailed \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/statements.md}{index of the estimates}.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.12\linewidth}>{\raggedright\arraybackslash}p{0.47\linewidth}>{\raggedright\arraybackslash}p{0.35\linewidth}@{}}
\toprule
Statement & Lean declarations & Relation to the paper\\
\midrule
\endhead
\bottomrule
\endfoot
Thm.~\ref{thm:all} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27all_area}{\texttt{all\_area}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27all_unit}{\texttt{all\_unit}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27all_global_unit}{\texttt{all\_global\_unit}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27sharp_unit}{\texttt{sharp\_unit}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27optimal_exists}{\texttt{optimal\_exists}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27optimalstable}{\texttt{Optimal.stable}} & Both orders on the unit sphere. Global optimality implies exact comparison.\\[3pt]
Thm.~\ref{thm:sub} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27low_approx_area}{\texttt{low\_approx\_area}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27low_unit_error}{\texttt{low\_unit\_error}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27low_delete_lower}{\texttt{low\_delete\_lower}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27low_fixed_radius}{\texttt{low\_fixed\_radius}} & Local potential and deletion estimates. For $s<0$, separation holds for $0\le D\le D_*(d,s)$.\\[3pt]
Lem.~\ref{lem:positive} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/C27AuxLiou.lean\#L3956}{\texttt{Aux.Liou.lemma3\_weighted\_positive}} & The weight in \eqref{eq:weighted}, with $H>0$ and $\tau>1$.\\[3pt]
Cor.~\ref{cor:obst} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/C27AuxLiou.lean\#L4038}{\texttt{Aux.Liou.corollary4\_contact\_rigidity}} & The continuous representative vanishes everywhere and the measure is Lebesgue measure.\\[3pt]
Thm.~\ref{thm:scritical} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27local_epsilon}{\texttt{local\_epsilon}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27local_area}{\texttt{local\_area}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27log_two}{\texttt{log\_two}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27critical_discrepancy}{\texttt{critical\_discrepancy}} & The critical cap bound includes all centers. For $s>d$, Theorem~\ref{thm:scritical} assumes $\epsilon=0$.\\[3pt]
Thm.~\ref{thm:highq} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27high_deleted}{\texttt{high\_deleted}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27high_log_deleted}{\texttt{high\_log\_deleted}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27high_transport}{\texttt{high\_transport}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27high_discrepancy}{\texttt{high\_discrepancy}} & Nearest-site deletion, the displacement bound $C\mathcal E_\alpha(R)$ and cap discrepancy.\\[3pt]
Thm.~\ref{thm:hqqmc} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27universal_lower}{\texttt{universal\_lower}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27positive_quadrature}{\texttt{positive\_quadrature}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27log_below}{\texttt{log\_below}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27log_above}{\texttt{log\_above}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27liftgreenlog_stationary_two}{\texttt{Lift.Green.log\_stationary\_two}} & The stationary logarithmic case in dimension two has its own estimate.\\[3pt]
Thm.~\ref{thm:lowq} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27jetssphere_derivatives}{\texttt{Jets.sphere\_derivatives}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27low_transport}{\texttt{low\_transport}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27jetsestimate}{\texttt{Jets.estimate}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27jetsestimate_exact}{\texttt{Jets.estimate\_exact}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27jetsestimate_stationary}{\texttt{Jets.estimate\_stationary}} & The deleted set stays fixed under differentiation. Exact and stationary tests are separate.\\[3pt]
Thm.~\ref{thm:lowend} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27positive_node_exp_all}{\texttt{positive\_node\_exp\_all}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27positive_square_all}{\texttt{positive\_square\_all}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27liftgreenstationary_low_all}{\texttt{Lift.Green.stationary\_low\_all}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27liftgreenstationary_quadrature}{\texttt{Lift.Green.stationary\_quadrature}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27liftgreenexact_quadrature}{\texttt{Lift.Green.exact\_quadrature}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27liftgreenexact_low_all}{\texttt{Lift.Green.exact\_low\_all}} & Exponential moments, mean square estimates and the endpoint quadrature rate.\\[3pt]
Thm.~\ref{thm:sharpD} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27critical_transport_floor}{\texttt{critical\_transport\_floor}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27thin_cap_floor}{\texttt{thin\_cap\_floor}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27short_critical_floor}{\texttt{short\_critical\_floor}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27log_floor}{\texttt{log\_floor}} & The sharp examples depend on the regime. At $s=0$ and $\tau\ge d$ the lower bound is proved for large $D$.\\[3pt]
Thm.~\ref{thm:period} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodperiod_quantitative}{\texttt{Period.period\_quantitative}} & The truncation error and a cubic period of order $T$.\\[3pt]
Lem.~\ref{lem:percross} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/C27AuxPeriod.lean\#L746}{\texttt{Aux.Period.lemma12\_percross}} & The average over random cubes for $0<t\le T$.\\[3pt]
Lem.~\ref{lem:perspec} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/C27AuxPeriod.lean\#L807}{\texttt{Aux.Period.lemma13\_perspec}} & The two time ranges meet at $t=T$.\\[3pt]
Thm.~\ref{thm:sphereper} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfersubcritical}{\texttt{Transfer.subcritical}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfercritical}{\texttt{Transfer.critical}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfersupercritical}{\texttt{Transfer.supercritical}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfercritical_unit}{\texttt{Transfer.critical\_unit}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transferconvergence}{\texttt{Transfer.convergence}} & Three exponent ranges, the two critical coefficients and rates for minimizers.\\[3pt]
Thm.~\ref{thm:signedperiod} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodperiod_signed_uniform}{\texttt{Period.period\_signed\_uniform}} & A common exponent on each compact subinterval of $(-2,d)$.\\[3pt]
Thm.~\ref{thm:negper} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfersigned_sphere}{\texttt{Transfer.signed\_sphere}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfersigned_unit}{\texttt{Transfer.signed\_unit}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfersigned_minimum}{\texttt{Transfer.signed\_minimum}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfernegative_max}{\texttt{Transfer.negative\_max}} & Expansions on $S_R^d$ and $S^d$, the logarithmic case and maximization for $s<0$.\\[3pt]
Thm.~\ref{thm:reg} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodground_support}{\texttt{Period.ground\_support}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodground_semiconcave}{\texttt{Period.ground\_semiconcave}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodground_lipschitz}{\texttt{Period.ground\_lipschitz}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodground_sides}{\texttt{Period.ground\_sides}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27periodground_countable}{\texttt{Period.ground\_countable}} & Holomorphic upper supports, semiconcavity and one-sided derivatives.\\[3pt]
Thm.~\ref{thm:crosscrit} & \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfercritical_window}{\texttt{Transfer.critical\_window}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfercritical_bridge}{\texttt{Transfer.critical\_bridge}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transferwindow_unit_sup}{\texttt{Transfer.window\_unit\_sup}}, \href{https://github.com/intern233/spherical-riesz-separation-and-covering/blob/main/docs/core.md\#c27transfercoefficient_limit}{\texttt{Transfer.coefficient\_limit}} & Uniform expansion through $s=d$ and the associated coefficient limit \eqref{reg:BHS}.\\[3pt]
\end{longtable}
\endgroup

\subsection*{Proofs and representations}
For $s<d-2$ the argument in Sections~\ref{sec:blow} and~\ref{sec:liou} passes to a Euclidean limit. The core Lean proof instead estimates the oscillation directly on the sphere. The weighted inequality and the contact rigidity statement are proved independently in \path{C27AuxLiou.lean}. Likewise, \path{C27AuxPeriodBase.lean} and \path{C27AuxPeriod.lean} establish the random cube estimates of Lemmas~\ref{lem:percross} and~\ref{lem:perspec} separately from the periodic approximation in the core proof. The two developments describe periodic sets by a lattice basis and cell representatives, using different data structures.

For quadrature the formal statements use the squared norm of each orthogonal projection onto a space of spherical harmonics. Parseval's identity in that space gives the sum over a basis used in Section~\ref{sec:highq}. Smooth tests are expressed by ambient functions with tangential derivatives on the sphere. The table records the correspondence at the level of numbered statements.

\subsection*{Verification}
The project uses Lean~4.33.1 and Mathlib with dependencies fixed by the Lake manifest. The command \texttt{python3 tools/verify.py} builds the project, checks the axiom reports and replays the project declarations in a fresh Lean environment initialized with Mathlib. The transitive dependencies of the proofs use only \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\clearpage
\raggedright

\AddToHook{cmd/addresses/before}{\setlength{\bigskipamount}{4pt plus 1pt minus 1pt}}


\begin{thebibliography}{Goe26b}
\enlargethispage{1\baselineskip}
\bibitem[BDS]{BDS} J. S. Brauchart, P. D. Dragnev and E. B. Saff,
\emph{Riesz external field problems on the hypersphere and optimal point separation}. \arx{1310.2765}.

\bibitem[BGHM]{BGHM} C. Beltrán, C. Giannitsi, D. P. Hardin and R. W. Matzke,
\emph{Asymptotics for Riesz and logarithmic energy on compact submanifolds}. \arx{2612.00172}.

\bibitem[Bi26]{Bi} S. Bi, \emph{The square-root remainder in spherical logarithmic energy}. \href{https://hexagonmath.org/2612.09942v1}{Hexagon 2612.09942v1}, 2026.

\bibitem[BKMS]{BKMS} D. Bilyk, L. Kryvonos, R. W. Matzke and E. Saff,
\emph{Energy, polarization, and separation of greedy sequences for Riesz and Green kernels}. \arx{2604.14326}.

\bibitem[BHS12]{BHS} J. S. Brauchart, D. P. Hardin and E. B. Saff,
\emph{The next-order term for optimal Riesz and logarithmic energy asymptotics on the sphere}.
Contemp. Math. 578 (2012), 31--61. \arx{1202.4037}, Conjectures 3--5.

\bibitem[BSSW]{BSSW} J. S. Brauchart, E. B. Saff, I. H. Sloan and R. S. Womersley,
\emph{QMC designs: optimal order quasi Monte Carlo integration schemes on the sphere}. \arx{1208.3267}.

\bibitem[DM05]{DM} S. B. Damelin and V. Maymeskul,
\emph{On point energies, separation radius and mesh norm for $s$-extremal configurations on compact sets in $\R^n$}.
\href{https://www.sciencedirect.com/science/article/pii/S0885064X05000294}{J. Complexity 21 (2005), 845--863}.
\href{https://www.stevendamelin.com/uploads/1/2/5/0/125031832/dm.pdf\#page=7}{Preprint}.

\bibitem[DS07]{DS} P. D. Dragnev and E. B. Saff,
\emph{Riesz spherical potentials with external fields and minimal energy points separation}.
\href{https://doi.org/10.1007/s11118-006-9032-2}{Potential Anal. 26 (2007), 139--162}.

\bibitem[Eri26a]{ErikssonCritical} L. Eriksson, \emph{Riesz energy and polarization at the dimension}.
AIRR working paper \href{https://airr.science/papers/ARR-2026-0NH6SJB09595HA99/}{ARR-2026-0NH6SJB09595HA99}, v1, 17 December 2026.

\bibitem[Eri26b]{ErikssonNegative} L. Eriksson, \emph{The negative Riesz second term on spheres and spherical cap discrepancy}.
AIRR working paper \href{https://airr.science/papers/ARR-2026-6S2H145PVK8QN98Y/}{ARR-2026-6S2H145PVK8QN98Y}, v1, 24 December 2026.

\bibitem[Eta26]{Etayo} U. Etayo, \emph{Elliptic Fekete points: separation, Riesz energies, and polynomial conditioning}.
\arx{2610.41660}.

\bibitem[Gal26]{Galant} D. Galant, J. G\'omez-Serrano, A. Kaneko, L. Kryvonos, L. Liehr and M. A. Taylor,
\href{https://github.com/lkryvono/RieszEnergy-2d-term/pull/2}{\emph{The next-order term of the Riesz energy on the sphere}}.
\href{https://github.com/lkryvono/RieszEnergy-2d-term/blob/4fb647d11edabc796cdc163019f7753ef7531c72/Paper.pdf}{Power-law manuscript} and \href{https://github.com/lkryvono/RieszEnergy-2d-term/blob/60dcb4a773442a81401b824a044716021fa6bf4b/Showcase.lean\#L19-L35}{Lean proof}, 2026.

\bibitem[Goe26a]{GoelCritical} D. Goel, \emph{Gruber's hexagonal conjecture holds on spheres and fails on disks}. \href{https://hexagonmath.org/2612.02883v2}{Hexagon 2612.02883v2}, 2026.

\bibitem[Goe26b]{Goel} D. Goel, \emph{Repelling points' energy correction solved beyond spheres in dimensions 2, 8 and 24}. \href{https://hexagonmath.org/2612.02884v3}{Hexagon 2612.02884v3}, 2026.

\bibitem[HSW]{HSS} D. P. Hardin, E. B. Saff and J. T. Whitehouse,
\emph{Quasi-uniformity of minimal weighted energy points on compact metric spaces}. \arx{1104.2911}.

\bibitem[Kit26]{Kitamura} K. Kitamura, \emph{Next-order Riesz and logarithmic energy on spheres of dimensions 2, 8 and 24}. \href{https://github.com/KitaKen1/riesz-energy-spheres}{Manuscript and Lean sources}, 2026.

\bibitem[KSS07]{KSS} A. B. J. Kuijlaars, E. B. Saff and X. Sun,
\emph{On separation of minimal Riesz energy points on spheres in Euclidean spaces}.
J. Comput. Appl. Math. 199 (2007), 172--180. \arx{math-ph/0503063}.

\bibitem[LO]{LO} N. Lev and J. Ortega-Cerd\`a, \emph{Equidistribution estimates for Fekete points on complex manifolds}. \arx{1210.8059}.

\bibitem[MM]{MM} J. Marzo and A. Mas, \emph{Discrepancy of minimal Riesz energy points}. \arx{1907.04814}.

\bibitem[SW26]{SW} I. H. Sloan and R. S. Womersley, \emph{QMC designs -- cubature on the sphere without polynomial exactness}. \href{https://doi.org/10.1007/s00365-026-09760-9}{Constr. Approx. (2026)}.

\bibitem[Ste26]{Steinerberger} S. Steinerberger, \emph{A set of points on the sphere with small Riesz energy}. \arx{2607.08049}.

\bibitem[Sto75]{Stolarsky} K. B. Stolarsky, \emph{Spherical distributions of $N$ points with maximal distance sums are well spaced}. \href{https://doi.org/10.1090/S0002-9939-1975-0365363-X}{Proc. Amer. Math. Soc. 48 (1975), 203--206}.
\end{thebibliography}
\end{document}